%% file: covering.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=155mm,height=232mm,headsep=6mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs}
\usepackage{microtype}
\usepackage{flafter}
\DisableLigatures{encoding=T1,family=lmtt}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{xurl}
\usepackage[pdfencoding=auto,psdextra,bookmarksnumbered,hidelinks]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={Edge rings and the density of ball coverings in three dimensions},
  pdfauthor={Lan Light},
  pdfsubject={Metric and discrete geometry},
  pdfkeywords={covering density, equal balls, Delaunay tetrahedra, interval arithmetic}
}
\definecolor{axisink}{HTML}{224962}
\definecolor{cueink}{HTML}{983D20}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\hypersetup{bookmarksdepth=2}
\bookmarksetup{depth=2}

\newcommand{\runcommand}[1]{\par\smallskip
  \noindent\makebox[\linewidth][c]{\small\ttfamily #1}\par\smallskip\noindent\ignorespaces}
\title[Edge rings and ball coverings in three dimensions]{Edge rings and the density of\\ ball coverings in three dimensions}
\author{Lan Light}
\thanks{\copyright\ 2026 Lan Light. This work is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International}.}
\date{29 December 2026}
\subjclass[2020]{Primary 52C17. Secondary 65G30}
\keywords{Covering density, equal balls, Delaunay triangulation, dihedral angle, interval arithmetic}
\pdftrailerid{}
\begin{document}
\begin{abstract}
We prove that every covering of Euclidean three-space by equal balls
has lower density greater than \(1.45477676\), uniformly over
translations and rotations of the observation cube. This closes more
than \(72\%\) of the gap between the simplex bound of Coxeter, Few and
Rogers and the density of the body-centred cubic covering. The same
lower bound holds for \(4\pi N/(3H^3)\) whenever \(N\) closed unit
balls cover a cube of side \(H>0\), with no restriction on their centres.
We assign signed charges to the wedges of Delaunay tetrahedra. Their
sum around each edge is nonnegative and is positive when an incident
face passes a geometric test. At a given edge the two wedges meeting
at such a face share a mark. Convexity in the squared edge
lengths and computer-assisted interval estimates control the total
charge on a single tetrahedron. A second argument, formalized in
Lean, gives a lower bound of \(1.43350368\) without subdivision
and a correction for each labelled centre with a close neighbour.
\end{abstract}
\maketitle
\tableofcontents

\input{parts/introduction}
\input{parts/reduction}
\input{parts/bare}
\input{parts/faces}
\input{parts/rings}
\input{parts/transfer}
\input{parts/computation}
\input{parts/gap}
\input{parts/edge}

\appendix
\input{parts/mixed}
\input{parts/local}

\clearpage
\section*{Acknowledgements}
Comments on an earlier draft led to the deduction for close neighbours
in Corollary~\ref{tr:close} and to the symmetrization argument
in the accompanying note on dihedral angles.

The author used OpenAI Codex extensively to develop mathematical arguments,
write formal proofs, carry out and verify computations, and draft both
manuscripts. OpenAI's Astra model assisted with several rounds of mathematical
review and with the formal proofs. The author used Google's Gemini models
Neon and Carbon to work through and understand selected arguments.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}

%% file: parts/introduction.tex
\section{Introduction}\label{main:intro}

How much overlap is forced when equal balls cover three-space?
A local comparison with a regular tetrahedron gives the classical
simplex bound of Coxeter, Few and Rogers~\cite{CFR}. But the
dihedral angle \(\arccos(1/3)\) of that tetrahedron does not divide
a full turn. We use the whole cyclic sequence of angles around
each edge to quantify the resulting loss of efficiency. The main
difficulty is to do this without assuming that the centres are
separated, or that the tetrahedra have bounded aspect ratio.

\subsection{Result}
Balls are closed. A family of centres \(X=(x_i)_{i\in I}\) may have
an arbitrary index set and repeated positions. Write
\(N_X(W)=\#\{i\in I:x_i\in W\}\) and \(\#X=N_X(\mathbb R^3)\).
An infinite count has value \(+\infty\), also after any deduction
below. Unless stated otherwise, \(N\) and \(n\) are finite counts.
In periodic sums we count site orbits under the specified lattice.
Window counts always count the labels themselves. Define
\begin{equation}\label{main:constants}
 b=\sqrt{8/3},\qquad \theta_B=\frac{5\sqrt5\,\pi}{24},\qquad
 g_B=\frac{b^3\theta_B}{2},\qquad
 \Theta(d)=\theta_B-\frac{2d}{b^3}.
\end{equation}
Here \(b\) is the edge length of a regular tetrahedron of
circumradius one.
Set \(d_* = 19/1000\) and \(\Theta_*=\Theta(d_*)\).

\begin{theorem}\label{main:theorem}
If \(N\) unit balls cover a cube of side \(H>0\) in
\(\mathbb R^3\), with no restriction on the centres, then
\begin{equation}\label{main:finite}
             \frac{4\pi}{3}N\ \ge\ \Theta_* H^3,\qquad
 \Theta_*=\frac{5\sqrt5\,\pi}{24}-\frac{57}{4000}\sqrt{\frac38}
                    >1.45477676 .
\end{equation}
If the unit balls centred at \(X\) cover \(\mathbb R^3\), then
for every cube \(W_L\) of side \(L>2\),
\begin{equation}\label{main:window}
        \frac{4\pi}{3}N_X(W_L)\ \ge\ \Theta_* (L-2)^3 .
\end{equation}
The cube may be open, half-open or closed. Consequently
\[
 \liminf_{L\to\infty}\ \inf_{W_L}
        \frac{4\pi N_X(W_L)}{3L^3}\ \ge\ \Theta_* ,
\]
where the position and the orientation can be chosen anew at each
\(L\). For a common radius \(r>0\), use \(4\pi r^3/3\) for the
ball volume and replace \(L-2\) in~\eqref{main:window} by
\(L-2r\) for \(L>2r\). The density bound is unchanged.
\end{theorem}

\subsection{Comparison with earlier bounds}
In dimension three the classical simplex bound~\cite{CFR} is
\[
 \theta_{\rm s}=\frac{3\sqrt3}{2}\bigl(3\arccos(1/3)-\pi\bigr)
             =1.4322819989\ldots .
\]
The body-centred cubic covering has density
\(\theta_B=1.4635030689\ldots\) and is optimal among lattice
coverings by Bambah's theorem~\cite[Theorem~1]{Bambah}.
For the unit-ball normalization see also Few~\cite[p.~136]{Few}.
Theorem~\ref{main:theorem} closes more than \(72\%\) of the gap
between those two values, in the sense that
\[
       \frac{\Theta_*-\theta_{\rm s}}{\theta_B-\theta_{\rm s}}>.72 .
\]
The optimum among arbitrary coverings remains undetermined.
Keeping the full margin certified in Table~\ref{tr:supports} at our
chosen parameters gives the slightly stronger bound of
Corollary~\ref{tr:refined}. Corollary~\ref{tr:close} also accounts for
centres that have a neighbour within distance \(\sqrt{98/75}\).

For the simplex bound one can sum the solid angles of Delaunay
tetrahedra using Corollary~\ref{bare:simplex}. Chen~\cite[Theorem~1.1]{Chen}
gives an approach via interpolation on Delaunay triangulations.
Two recent preprints exploit the fact that the solid angle of a
regular tetrahedron fits a nonintegral number of times around a
vertex. Eriksson~\cite{Eriksson} reports a lower bound of
\(1.433001\) and Aquila~\cite{Aquila} one of \(1.43271779978\).
Section~\ref{comp:gap} compares their vertex arguments with our
own. The main bound uses the cyclic order of the faces around
each \emph{edge}. Our proofs do not require either preprint's
numerical estimates.

\subsection{Proofs and verification}
The main proof uses a finite calculation on boxes of squared edge
lengths. The Lean development proves that acceptance by a specified
checker implies the covering inequalities. For this calculation
we rely on executable checks of the individual boxes.
Table~\ref{main:scope} distinguishes the results. Section~\ref{comp:section}
gives the programs and the exact scope of the verification.

\par\medskip\noindent\begin{minipage}{\linewidth}
\makeatletter\def\@captype{table}\makeatother
\centering
\caption{Verification of the density bounds. Each decimal is
rounded down.}\label{main:scope}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lower bound & Verification in Lean\\
\midrule
Theorem~\ref{main:theorem}, Corollaries~\ref{tr:refined} and~\ref{tr:close}
 & \(1.45477676\) & Assumes \(\mathtt{confirm}(f)=\mathtt{true}\)\\
Theorem~\ref{comp:secondary} (vertex stars)
 & \(1.43305358821\) & Complete proof\\
Theorem~\ref{edge:thm} (edge rings)
 & \(1.43350368195\) & Complete proof\\
\bottomrule
\end{tabular}
\end{minipage}\par\medskip

For proofs without subdivision one can go directly from
Sections~\ref{red:section} and~\ref{bare:section} to
Sections~\ref{comp:gap} and~\ref{edge:section}. The first of these
arguments uses a piecewise linear function of the solid angle
and two supporting planes. The second combines complete turns about
edges with a cap estimate at marked sites. It uses
Lemma~\ref{q:volume}, inequality~\eqref{q:tilt} and the rounding
argument in Lemma~\ref{q:support}. It also gives a deduction for each
label with another label within distance \(\sqrt{26/75}\).
Neither proof needs the price table.

\subsection{How the local inequalities combine}
After periodization and a small perturbation, we use a Delaunay
triangulation~\cite{Delaunay}. The solid angles around a site sum to
\(4\pi\), so their total over a period counts the \(N\) sites.
A spherical cap at each site with a close neighbour allows us to
correct the sum of the four solid angles of each tetrahedron \(T\)
to a quantity \(U_T\), while keeping the total at most \(4\pi N\).
Write \(v_T=6\operatorname{vol}(T)/b^3\).

The main step is to assign a signed charge \(p_{T,e}\) to the
wedge of \(T\) at its edge \(e\). With sums over orbits, the two
orders of summation give
\[
 4\pi N\ \ge\ \sum_T U_T
 \ \ge\ (g_B-d)\sum_T v_T
       +\sum_e\sum_{T\supset e}p_{T,e}
 \ \ge\ (g_B-d)\sum_T v_T .
\]
The middle inequality is local to a tetrahedron. Its proof in
Appendices~\ref{mix:section} and~\ref{loc:section} allows a deficit
on one tetrahedron. The last inequality makes its neighbours
compensate for that deficit. A geometric test on each incident face
restricts the entire ring about an edge (Section~\ref{face:section}).
For each incidence of an edge with a face that passes the test,
the adjacent tetrahedra share a mark. This prevents them from
choosing their most favourable charges independently. Section~\ref{ring:section} reduces the ring inequality
to 57 finite shortest-path problems with angles in integer degrees.

The original charges give \(d=.019010\). On every ring with a
face that passes the test we have a strict surplus. We scale
the charges on these rings and subtract a fixed amount per
degree. On all other rings we set the adjusted charges to zero. By Proposition~\ref{bare:convex}, each solid or
dihedral angle divided by volume is convex in the squared edge
lengths. This allows twelve affine bounds to control the effect of
the adjustment over the entire shape domain. The resulting charges
give \(d=.019000\) in the same summation (Section~\ref{tr:section}).

\input{parts/windows}

For a translational tile one can dispense with the boundary loss.
Suppose a bounded Lebesgue measurable set \(P\) tiles space up to a
null set by translations from a lattice of covolume \(|P|\).
If \(N\) balls of radius \(r\) cover its closure, then
\[
              N\,\frac{4\pi r^3}{3}\ge\Theta_* |P| .
\]
Indeed, repeat the covering under the translations. The repeated
family is locally finite and its closed union contains a dense set.
It therefore covers space. Counting each lattice coset in a large
cube introduces only a boundary error of order \(L^2\), by enclosing
the affected fundamental cells in a layer of fixed width. In particular
\(N\) centres covering the unit cube require radius at least
\((3\Theta_*/(4\pi N))^{1/3}\).

%% file: parts/windows.tex
\subsection{Observation windows}
The cube estimate gives a bound for sets of any shape. Write
\(B^\circ(y,r)\) for an open ball and \(|K|\) for Lebesgue outer
measure, which agrees with volume on measurable sets.

\begin{proposition}\label{main:inner}
Let \(K\subset\mathbb R^3\). If \(N\) unit balls cover
\(\bigcup_{y\in K} B^\circ(y,1)\), then
\begin{equation}\label{main:replacement}
                   \frac{4\pi}3 N\ge\Theta_* |K| .
\end{equation}
If the unit balls centred at \(X\) cover a set \(W\) containing
\(\bigcup_{y\in K} B^\circ(y,2)\), then
\(\frac{4\pi}3 N_X(W)\ge\Theta_* |K|\).
\end{proposition}

\begin{proof}
For any \(s>0\),
\[
 \bigcup_{y\in K} B^\circ(y,s)
 = \bigcup_{y\in\overline K} B^\circ(y,s),
\]
since a strict distance inequality persists for all nearby centres.
Replacing \(K\) by its closure can only increase the right-hand side
of the desired inequality, so we may assume that \(K\) is closed.
In the first assertion the union of the \(N\) balls is closed, so it
contains the closed unit ball about each \(y\in K\). Since the union
is bounded and contains \(K\), choose \(r\) with \(K\subset B^\circ(0,r)\).

Take a covering of the closed
cube of side \(H\) centred at zero by the fewest possible unit balls,
and let \(S\) be its set of centres. Such a covering exists since a
finite covering exists and the count is integral. Every ball meets
the cube.

For each \(t\in\mathbb R^3\), the balls with centres \(p\in S\)
satisfying \(p+t\in K\) can be replaced by the given \(N\) balls
translated by \(-t\). Minimality therefore gives
\(\sum_{p\in S}\mathbf 1_K(p+t)\le N\). The summands vanish outside
the concentric cube of side \(H+2+2r\) in the translation variable.
Integrating and applying~\eqref{main:finite} gives
\[
 \Theta_* H^3 |K|
 \le \frac{4\pi}3\,\#S\,|K|
 \le \frac{4\pi}3 N(H+2+2r)^3 .
\]
Divide by \(H^3\) and let \(H\to\infty\).
The second assertion is immediate if \(N_X(W)=+\infty\). Otherwise
a ball covering
a point of \(B^\circ(y,1)\) has its centre in \(B^\circ(y,2)\).
Thus the balls counted in \(W\) suffice in the first assertion.
\end{proof}

\begin{corollary}\label{main:convex}
Let \(W\subset\mathbb R^3\) be bounded and convex, with
\(B^\circ(o,R)\subset W\). If the unit balls centred at \(X\) cover
\(W\), then
\begin{align*}
 \frac{4\pi}3\,\#X   &\ge\Theta_* (1-1/R)^3 |W| && (R>1),\\
 \frac{4\pi}3 N_X(W) &\ge\Theta_* (1-2/R)^3 |W| && (R>2).
\end{align*}
In particular the lower density bound is uniform over convex windows
as their inradii tend to infinity.
\end{corollary}

\begin{proof}
For \(s=1,2\) and \(R>s\), take \(K\) to be the image of \(W\)
under the homothety of ratio \(1-s/R\) about \(o\).
If \(y=(1-s/R)x+(s/R)o\) with \(x\in W\), then
\(B^\circ(y,s)=(1-s/R)x+(s/R)B^\circ(o,R)\subset W\)
by convexity. Apply Proposition~\ref{main:inner} and use
\(|K|=(1-s/R)^3|W|\).
\end{proof}

%% file: parts/reduction.tex
\section{From cube coverings to a sum over tetrahedra}\label{red:section}

We first isolate the geometric reduction. Lengths in space are measured
in units of the covering radius. For a pair of distinct sites set
\[
 b=\sqrt{8/3},\qquad s_{ij}=\frac{|i-j|^2}{b^2},
 \qquad S=\frac{49}{100}.
\]
The parameter $q=479/1000$ will enter the face test later.
A site is a point of the set of centres. By a periodic covering we
mean one with finitely many site orbits under a specified full-rank
lattice of periods. The lattice need not include all periods.
We write $N$ for the number of site orbits and $\mathcal V$ for the
volume of a fundamental domain. No local finiteness assumption is
imposed on the original covering in the window estimate.

\subsection{Periodization with slack}

\begin{lemma}\label{red:periodization}
Suppose that $n$ closed unit balls cover a closed cube of side $H>0$.
The centres may be anywhere in space. For every positive integer $m$
there is a periodic covering with cubic period $mH$ given by $m^3 n$
labelled sites per period, possibly with coincidences.
If $0<c<1$, contracting all sites and periods by $c$ and then moving
the representatives independently by less than $1-c$, with the moves
repeated periodically, still gives a unit-ball covering.
\end{lemma}

\begin{proof}
Use orthonormal coordinates parallel to the cube edges. Translate the
given family by $H\mathbb Z^3$. The translated cubes cover space, so
the translated balls do too. Splitting the integer triples into their
residue classes modulo $m$ gives the asserted list of representatives.
This works also when a representative lies outside its assigned cube.
After contraction every point has a site within distance $c$. Moving
that site adds less than $1-c$ to the distance.
\end{proof}

For the local computations take the specified lattice of periods
to be $P\mathbb Z^3$ in orthonormal coordinates, with $P>10$.
We can impose the following conditions.
\begin{enumerate}
\item[(i)] All normalized squared distances of distinct sites are
irrational.
\item[(ii)] In any set of sites of diameter at most $4$, different
unordered pairs have different lengths, every subset of at most four
sites is affinely independent, and no five sites lie on a sphere.
\end{enumerate}
An \emph{admissible periodic covering} is a unit-ball covering
with the specified lattice $P\mathbb Z^3$, $P>10$, satisfying both
(i) and (ii). The locality in (ii) permits repeated lengths under
period translations.

\begin{lemma}\label{red:generic}
In Lemma~\ref{red:periodization} choose $m$ with $mH>20$. For values
of $c$ arbitrarily close to $1$ from below, the moves can be chosen to
give an admissible periodic covering with $P=cmH$ and exactly
$m^3 n$ distinct site orbits.
\end{lemma}

\begin{proof}
Take $1/2<c<1$. For each $k\in\mathbb Z^3\setminus\{0\}$ exclude the
countably many values making $c^2m^2H^2|k|^2/b^2$ rational. This deals
with distinct translates of the same label and leaves choices in every
interval ending at $1$.

Fix one such $c$. The new representative positions range independently
over a product of open balls. A site with label $i$ and period index
$k$ has position $x_i+Pk$. For any tuple of distinct labels with fixed
indices, these positions can be prescribed arbitrarily if the open-ball
restrictions are momentarily dropped. The following are therefore proper
polynomial zero sets in the representative coordinates.
\begin{itemize}
\item a prescribed rational normalized squared distance, including zero,
between two different labels,
\item equality of the squared lengths of two distinct unordered pairs
on three or four different labels,
\item affine dependence of up to four positions, tested by a Gram
determinant of differences,
\item vanishing of the determinant with rows $(1,x^{\mathsf T},|x|^2)$
for five positions $x$.
\end{itemize}
For the last assertion one may test the origin, the three standard
basis vectors and twice the first basis vector. Five cospherical
positions make this determinant vanish. A nonzero real polynomial has
zero set of empty interior, as follows by induction on the number of
variables from the univariate root bound. The exceptional sets are
closed and countably many. By the Baire category theorem their union
cannot contain the product of open balls. Thus there are no
coincidences, even modulo the period. Since distinct translates of one
label are at least $P$ apart, every set in (ii) uses distinct labels.
\end{proof}

Only the count and the period volume enter the limiting argument.
The triangulation and all local choices may change under perturbation.
The proof also permits the moves to be smaller than any prescribed
positive tolerance, a fact we will use in Corollary~\ref{tr:close}.

\subsection{A compatible Delaunay subdivision}

We give the construction for a locally finite periodic unit-ball
covering $X$ by distinct sites, allowing ties and cospherical sites.
Related periodic reductions and vertex sums appear in
Eriksson~\cite[Lemma~2]{Eriksson} and Aquila~\cite[\S2]{Aquila}.
Here we need a full turn about each edge even in the presence of
cospherical sites. We also need every chosen nearest-neighbour
pair to be an edge.

\begin{lemma}\label{red:delaunay}
There is a locally finite, face-to-face, translation-periodic
triangulation of space with vertex set $X$. Each tetrahedron has
positive volume and an open circumball free of sites, of radius at
most $1$. If the nearest sites to some point are exactly $i,j$, the
segment $ij$ is an edge of the triangulation.
\end{lemma}

\begin{proof}
Write $D(y)=\operatorname{dist}(y,X)$ and $M(y)=\{p\in X:|p-y|=D(y)\}$.
These nearest sets are finite and nonempty. Consider
\begin{align*}
 F(x)&=\max_y F_y(x),\\
 F_y(x)&=2y\cdot x-|y|^2+D(y)^2
       =\min_{p\in X}\bigl(|p|^2+2y\cdot(x-p)\bigr).
\end{align*}
The maximum exists because $F_x(x)\ge |x|^2$ and
$F_y(x)\le |x|^2+1-|y-x|^2$, with continuous dependence on $y$.
We claim
\begin{equation}\label{red:contact}
 F_y(x)=F(x)\quad\Longleftrightarrow\quad x\in P_y :=
                    \operatorname{conv} M(y).
\end{equation}
If $x$ is a convex combination of the active sites at $y$, use the
same weights on their expressions in the minimum at any $y'$. The
weighted sum is independent of $y'$ and equals $F_y(x)$ at $y$.
Conversely, if $x\notin P_y$, project $x$ onto $P_y$ and let $w$ be
the vector from the projection to $x$. Then
$w\cdot(x-p)\ge |w|^2>0$ for $p\in M(y)$, by minimality along each
segment from the projection to $p$. For $y'$ within distance $1$ of
$y$, all nearest sites lie in the finite set $X\cap\overline B(y,2)$.
The inactive candidates in this set have a strict gap at $y$. Hence
$F_{y+\varepsilon w}(x)>F_y(x)$ for sufficiently small
$\varepsilon>0$. This proves \eqref{red:contact}.

The polytopes $P_y$ cover space. Their distinct members form a locally
finite family, since $P_y\subset\overline B(y,1)$ and a bounded set
can meet only cells on finitely many candidate sites. On $P_y$ the
affine difference $F_y-F_{y'}$ is nonnegative and vanishes precisely
on $P_y\cap P_{y'}$. Nonempty intersections are therefore common
faces. Every nonempty proper face of $P_y$ arises by moving $y$
slightly in a direction exposing it. Indeed, among the old nearest sites this favours exactly
those with maximal projection in the chosen direction, and the same
local finiteness preserves the gap to all other candidates. The union
of the full-dimensional cells is closed by local finiteness and dense
because only finitely many lower-dimensional cells meet any bounded
ball, and their union has empty interior. Thus the full-dimensional
cells cover space.

Every site in $M(y)$ is a vertex of $P_y$ by strict convexity of the
ball, with a singleton interpreted separately. Conversely, $P_p=\{p\}$
for each $p\in X$, and a full-dimensional cell containing $p$ has this
singleton as a face. The same intersection argument makes a segment
$P_y=[i,j]$ an edge of each full-dimensional cell meeting the relative
interior of the segment.

For an admissible periodic covering, $M(y)$ has diameter at most
$2$ and at most four members. Each full-dimensional cell is already
a tetrahedron. We give the subdivision in the general case as well.

Order vertices by coordinate lexicographic order. Triangulate each
polygonal facet by the fan at its least vertex. In each three-cell,
cone the least vertex to all triangles in facets missing that vertex.
Each such cone is a positive-volume tetrahedron. To see that they
tile the cell, follow each ray from the vertex to its last point in
the cell. At that point a facet missing the vertex must be tight,
since inequalities already tight at the vertex cannot bound the
positive length of the ray. A point on any such facet is the last
point on its ray. Thus intersections of the cones agree along the
cones over common boundary faces, with only the apex in common if
the bases are disjoint. In a facet through the apex the construction
restricts to the fan from that apex over the opposite boundary edges.
The apex is also the least vertex of this facet. Consequently the
triangulations on shared facets agree, and the order is unchanged by
translation. The cell sphere passes through every vertex of each
resulting tetrahedron. Its open ball is empty and its radius is
$D(y)\le1$.
\end{proof}

\subsection{Complete stars and nearest-neighbour arrows}

For a tetrahedron $T$ write $o_T$ for its circumcentre, $R_T$ for
its physical circumradius, and
\[
 v=v_T=\frac{6\operatorname{vol}(T)}{b^3},\qquad
 \Omega=\Omega_T=\sum_{j\in T}\Omega_j .
\]
Here $j\in T$ in a sum refers to a vertex, $\Omega_j=\Omega_{T,j}$
is its interior solid angle, and $\alpha_{T,e}$ is the interior
dihedral angle at an edge $e$. We use surface area on the unit sphere
for solid angles and radians for dihedral angles. Degrees will be
indicated explicitly. With $T$ closed, put
\[
 C_{T,j}=\{\xi\in\mathbb S^2:j+r\xi\in T\text{ for some } r>0\}.
\]
Thus $\Omega_j=\operatorname{area}(C_{T,j})$, including the boundary
of the spherical triangle.

The spherical triangles at a vertex partition its unit sphere up to
arcs of area zero. Indeed a sufficiently small sphere about the vertex
meets only incident tetrahedra, in scaled copies of these triangles.
Similarly a small disk perpendicular to an edge at an interior point
meets its incident tetrahedra in a cyclic partition into sectors.
For either construction, local finiteness lets us shrink past all
cells missing the point and all facets of incident cells missing it.
Assigning shared arcs or endpoints to the first incident tetrahedron
in any fixed order leaves the areas and lengths unchanged, even after
intersecting with a measurable set. Consequently
\begin{equation}\label{red:stars}
 \sum_{T\ni j}\Omega_{T,j}=4\pi,\qquad
 \sum_{T\supset e}\alpha_{T,e}=2\pi .
\end{equation}
Each tetrahedron has diameter at most $2$. All sites occurring in a
single vertex star have mutual distances at most $4$. Thus the period
in Lemma~\ref{red:generic} permits these stars to be read in ordinary
Euclidean coordinates with no identifications. In particular a
tetrahedron orbit contributes at most one lift at a given vertex.
Two such lifts would have circumcentres at distance at most $2$.

We also record the geometric range of the six variables. If
$x_j=(j-o_T)/b$, then $|x_j|^2=R_T^2/b^2\le3/8$ and
\begin{equation}\label{red:range}
 0<s_{ij}\le 3/2,\qquad
 \sum_{i<j}s_{ij}
 =4\sum_j |x_j|^2-\Big|\sum_j x_j\Big|^2\le6 .
\end{equation}
The identity follows by expanding the squares. In particular the
shortest squared length is at most $1$. In an admissible periodic
covering it is strictly less than $1$ and no squared length lies on
a dyadic cut, even when the search uses a different cut at each node.

Mark $j$ by $\mathrm B$ if $s_{jk}<S$ for some other site $k$, and by
$\mathrm G$ otherwise. A $\mathrm B$ site draws exactly one arrow to a
nearest neighbour. Order the unordered pairs first by length, then
lexicographically by the coordinates of their two endpoints written
in increasing lexicographic order. Use the first available pair at
each source. This rule is invariant under translations and applies
also in ties. For a fixed source, the tie rule amounts to ordering the
targets lexicographically. A $\mathrm G$ site draws no arrow. We call
a pair short if $s_{jk}<S$.

\begin{lemma}\label{red:arrows}
Every arrow $j\to k$ has two $\mathrm B$ endpoints and is an edge of
the triangulation. In a tetrahedron containing both endpoints it is
the first short pair at its source in the restricted order.
\end{lemma}
\begin{proof}
The nearest distance is attained by local finiteness, and
$s_{jk}<S$. A third site $p$ in the closed ball of diameter $jk$
would satisfy
\[
 |p-j|^2+|p-k|^2\le |j-k|^2,
\]
contradicting nearestness since $p\ne k$. The midpoint thus has
exactly $j,k$ as its nearest sites. Apply Lemma~\ref{red:delaunay}.
Restricting the order to a subset containing its minimum preserves
that minimum.
\end{proof}

For the low-support area define
\begin{equation}\label{red:low}
 t=b/2=\sqrt{2/3},\qquad
 A_j=A_{T,j}=\operatorname{area}
 \{\xi\in C_{T,j}:(o_T-j)\cdot\xi\le t\}.
\end{equation}
The vector $o_T-j$ here is in physical units. Put
\begin{align}
 \gamma&=\frac{63}{1000},\qquad \mu=\frac{32}{100},\qquad
 \tau=1+\gamma-\mu=\frac{743}{1000},\notag\\
 \sigma(s)&=\frac12\left(1-\frac{2\sqrt{s}}3
                    -\sqrt{\frac{1-2s/3}{3}}\right),\notag\\
 \lambda(s)&=2\max\{0,\gamma-\mu\sigma(s)\}\qquad(0<s<S).
 \label{red:rates}
\end{align}
Only arrows whose two endpoints are in $T$ are registered in $T$.
The quantity passed to the local estimate is
\begin{equation}\label{red:U}
 U_T=\Omega_T+
   \sum_{\substack{j\in T\\j\ {\rm marked}\ \mathrm B}}
        (\gamma\Omega_{T,j}-\mu A_{T,j})
   -\sum_{\substack{j\to k\\j,k\in T}}
        \lambda(s_{jk})\,\alpha_{T,jk}.
\end{equation}
Mutual arrows give two terms. For a local lower bound one may supply
an absent arrow to the first incident short edge at a source, when
such an edge exists in $T$. Lemma~\ref{red:arrows} ensures consistency
with all registered arrows, and this extra deduction can only
decrease $U_T$. It is used only in local estimates. The global sum
below uses the actual arrows.

\begin{lemma}\label{red:cap}
If $j\to k$ and $s=s_{jk}$, then
$\sum_{T\ni j} A_{T,j}\ge 4\pi\sigma(s)$.
\end{lemma}
\begin{proof}
Put $e=(k-j)/|k-j|$ and $a=|k-j|/2=\sqrt{2s/3}<t$.
For every tetrahedron at $j$, even one missing $k$, its empty
circumball gives, with $z=o_T-j$,
\[
 |z|\le1,\qquad |z|^2\le|z-(k-j)|^2,\qquad e\cdot z\le a.
\]
Set $r=\sqrt{1-a^2}$, $h=\sqrt{1-t^2}$ and $C=at+rh$.
We have $0<C\le1$ by Cauchy--Schwarz and $rt>ah$ since
$r^2t^2-a^2h^2=t^2-a^2>0$. Every unit direction $\xi$ with
$\xi\cdot e\ge C$ satisfies
\[
 |r\xi-he|^2\le r^2+h^2-2rhC=(rt-ah)^2.
\]
Hence $r\xi\cdot z=(r\xi-he)\cdot z+h e\cdot z\le rt$.
All portions of this same cap in the incident cones count towards
their low-support areas. In coordinates given by axial projection
$u=\xi\cdot e$ and azimuth $\phi$, the surface element is
$du\,d\phi$. Indeed, in an orthonormal frame with first axis $e$,
the parametrization
\[
  (u,\phi)\longmapsto
   (u,\sqrt{1-u^2}\cos\phi,\sqrt{1-u^2}\sin\phi)
\]
has orthogonal partial derivatives of lengths
$1/\sqrt{1-u^2}$ and $\sqrt{1-u^2}$ for $|u|<1$.
The two poles and the azimuth seam have area zero. The cap therefore
has area $2\pi(1-C)=4\pi\sigma(s)$.
\end{proof}

\begin{lemma}\label{red:budget}
With sums over tetrahedron orbits one has
\begin{equation}\label{red:sums}
 \sum_T v_T=\frac{6\mathcal V}{b^3},\qquad
 \sum_T U_T\le 4\pi N .
\end{equation}
\end{lemma}
\begin{proof}
The orbits are finite in number by local finiteness and periodicity.
Choose one lift of each tetrahedron orbit by placing its circumcentre
in a half-open fundamental parallelepiped $D$. For each such lift
the period lattice $\Lambda$ gives
\[
  \sum_{\ell\in\Lambda}\operatorname{vol}\bigl(D\cap(T+\ell)\bigr)
   =\sum_{\ell\in\Lambda}\operatorname{vol}\bigl((D-\ell)\cap T\bigr)
   =\operatorname{vol}(T).
\]
The tetrahedra tile space up to boundaries of volume zero. Summing
over orbits and using the definition of $v_T$ gives the first equality.

All sums of incidences can be taken by first fixing either member of
the incidence up to translation and then ranging over its full star.
Indeed, each bounded nonempty simplex has trivial translation
stabilizer. In particular \eqref{red:stars} gives
$\sum_T\Omega_T=4\pi N$. At a $\mathrm B$ site with outgoing arrow of
normalized squared length $s$, its total correction is at most
\[
 4\pi\gamma-4\pi\mu\sigma(s)-2\pi\lambda(s)
   =4\pi\bigl(\gamma-\mu\sigma(s)-\lambda(s)/2\bigr)\le0
\]
by Lemma~\ref{red:cap} and the full edge ring in \eqref{red:stars}.
Summing over the sources gives the second assertion.
\end{proof}

\subsection{The reduction criterion}

\begin{proposition}\label{red:reduction}
Fix a real $d$. Suppose that for every admissible periodic covering
the triangulation above satisfies
\begin{equation}\label{red:criterion}
 \sum_T U_T\ \ge\ (g_B-d)\sum_T v_T .
\end{equation}
Then any $n$ closed unit balls covering a closed cube of side $H>0$
satisfy
\begin{equation}\label{red:cube}
 \frac{4\pi}{3}n\ge\Theta(d)H^3 .
\end{equation}
In any covering of space by closed unit balls centred at $X$, for a cube
$W_L$ of side $L>2$, in arbitrary position and orientation, one has
\begin{equation}\label{red:window}
 \frac{4\pi}{3}N_X(W_L)\ge\Theta(d)(L-2)^3
\end{equation}
for open, half-open or closed boundary conventions. In particular
\[
 \liminf_{L\to\infty}\ \inf_{W_L}
 \frac{4\pi N_X(W_L)}{3L^3}\ge\Theta(d).
\]
\end{proposition}

\begin{proof}
For the coverings from Lemma~\ref{red:generic}, combine
\eqref{red:criterion} with Lemma~\ref{red:budget} to obtain
\[
 4\pi m^3n\ \ge\ (g_B-d)\frac{6(cmH)^3}{b^3}.
\]
Divide by $3m^3$ and use $2(g_B-d)/b^3=\Theta(d)$. Let $c$ tend to
$1$ along the allowed values. This proves \eqref{red:cube}.
A finite union of closed balls covering an open or half-open cube
also covers its closure.

For \eqref{red:window} the case of an infinite count is immediate.
Otherwise keep only the finitely many sites in $W_L$. They cover
the concentric \emph{open} cube of side $L-2$ with the same axes,
since the closed unit ball about each point of that smaller open cube
lies in the interior of $W_L$. Their union of closed balls is closed,
so it also covers the closure of the smaller cube. Apply
\eqref{red:cube} with $H=L-2$. Repeated sites can only increase the
count. Finally the lower bound after division by $L^3$ is uniform in
the window and tends to $\Theta(d)$.
\end{proof}

%% file: parts/bare.tex
\section{Angles as functions of squared lengths}\label{bare:section}

Two different angle sums enter the proof. Vertex angles count the sites,
whereas dihedral angles keep track of the amount charged to a tetrahedron
at its edges. The same change of variables gives a useful convexity
property for both.

\subsection{A convexity principle}\label{bare:geometry}
We first work in dimension \(n\). Let \(x\) be the list of squared edge
lengths of a nondegenerate Euclidean \(n\)-simplex. At a chosen vertex let
\(V\) have the \(n\) outgoing vectors as columns. Put
\(D=V^{\mathsf T}V\), \(v=|\det V|\).
The entries of \(D\) are linear in \(x\), by polarization, and this
linear map is invertible. The condition \(D>0\) (positive definite)
therefore describes an open convex cone of squared lengths.

For a proper nonempty face \(F\) of codimension \(k\), take the tangent
cone at a relative interior point of \(F\) and project orthogonally to
the \(k\)-plane normal to \(F\). Denote the spherical \((k-1)\)-measure
of this cone in the normal space by \(\omega_F\), with no normalization
by the area of the sphere. In three dimensions this gives the solid
angle at a vertex and the interior dihedral angle at an edge.

\begin{proposition}\label{bare:convex}
The function \(\omega_F/v\) is smooth and strictly log-convex in the
squared edge lengths. In particular each nonnegative linear combination
of these functions is convex.
\end{proposition}

\begin{proof}
Choose the origin vertex in \(F\), and list its \(n-k\) directions in
\(F\) first. The tangent cone, translated to the origin, is
\(V\mathcal C\) for \(\mathcal C=\mathbb R^{n-k}\times[0,\infty)^k\).
Integrate \(\exp(-|z|^2)\) over this cone. Splitting off the entire
linear space parallel to \(F\) and using polar coordinates in its
orthogonal complement gives
\begin{equation}\label{bare:gaussian}
 \frac{\omega_F}{v}=
 \frac{2}{\pi^{(n-k)/2}\Gamma(k/2)}
 \int_{\mathcal C} \exp(-u^{\mathsf T}D u)\,du .
\end{equation}
For a simplicial cone, Kabluchko and
Zaporozhets~\cite[Proposition~5.1]{KZ} give the Gaussian integral
for the angle as a fraction of the full sphere. In
\eqref{bare:gaussian} the angle is unnormalized and the factor
\(\mathbb R^{n-k}\) accounts for the directions parallel to the face.
On compact subsets of the positive definite cone all derivatives of
the integrand are dominated by polynomials times a fixed decaying
Gaussian. Along a line \(D+tE\) the second derivative of the log of
the integral is the variance of \(u^{\mathsf T}Eu\) for the probability
density proportional to that integrand. It is positive for a nonzero
symmetric \(E\), since a nonconstant quadratic form cannot be constant
on an open set.
\end{proof}

We now specialize to the normalized tetrahedron. In the remainder
\(v=6\operatorname{vol}(T)/b^3\). With the subscript \(T\) suppressed, put
\[
 G_j=\frac{\Omega_j}{v},\qquad G=\sum_{j=0}^3 G_j,\qquad
 h_e=\frac{\alpha_e}{2\pi v}.
\]
In particular \(U_T/v=G\) when all vertices have type \(G\).
Spherical excess at each vertex, summed over the four vertices, gives
\begin{equation}\label{bare:excess}
 G=4\pi\left(\sum_e h_e-\frac1v\right).
\end{equation}
It is useful that Proposition~\ref{bare:convex} applies to \(G\)
directly. Convexity does not follow by subtracting the two terms
in~\eqref{bare:excess}.

Here are elementary integral forms for the two special cases.
Let \(Y_1,Y_2,Y_3\) be the normalized outgoing vectors at \(j\), and
put \(Y(t)=\sum t_iY_i\), for \(t_i\ge0,\ \sum t_i=1\).
Radial projection onto the unit sphere is one-to-one on that triangle,
with area factor
\(\lvert\det(Y,\partial_1Y,\partial_2Y)\rvert/|Y|^3=v/|Y|^3\)
in coordinates \(t_1,t_2\), where \(t_3=1-t_1-t_2\). Thus
\begin{equation}\label{bare:bary}
 G_j=\int_{\Delta}|Y(t)|^{-3}\,dt_1\,dt_2,\qquad
 |Y(t)|^2=\sum_i t_i|Y_i|^2-\sum_{i<l}t_it_l|Y_i-Y_l|^2.
\end{equation}
The triangle \(\Delta\) has coordinate area \(1/2\).
The same area element occurs in Aquila~\cite[\S4, before (9)]{Aquila}.
For the corresponding change of variables on a regular spherical
triangle see Eriksson~\cite[\S3, (8)]{Eriksson}.

For an edge with vector \(d\), \(s=|d|^2\), project the two other
outgoing vectors \(Y,Z\) orthogonally to \(d^\perp\).
The segment between the projections sweeps the angle \(\alpha_e\).
Its area determinant is \(v/\sqrt{s}\), so its angular speed
gives
\begin{equation}\label{bare:segment}
 h_e=\frac{1}{2\pi}\int_0^1
 \frac{dt}{\sqrt{s}\,R(t)},\qquad
 R(t)=\min_{\ell\in\mathbb R}|(1-t)Y+tZ-\ell d|^2 .
\end{equation}
The squared norm in the minimum is linear in the squared lengths for
fixed \(t,\ell\). Thus \(R(t)\) is concave, and it is positive by
independence. This gives a second proof of the convexities needed
here. The function \(f(s,r)=1/(\sqrt s\,r)\) is decreasing in both
variables and convex on the positive quadrant, since its logarithm is
convex. The integrand in~\eqref{bare:bary} is \(f(Q,Q)\) with
\(Q=|Y(t)|^2\). The integrand in~\eqref{bare:segment} is \(f(s,R(t))\)
up to a constant.

\begin{corollary}[Symmetrization]\label{bare:simplex}
In any dimension, for each fixed codimension \(k\), the sum of
the \(\omega_F/v\) over all such faces is uniquely minimized at the
regular simplex when the sum of the squared edge lengths is fixed.
In particular a tetrahedron with mean squared length \(m\) satisfies
\begin{equation}\label{bare:regular}
 G\ \ge\ g_0\,m^{-3/2},\qquad
 g_0=4\sqrt2\,(3\arccos(1/3)-\pi).
\end{equation}
For the tetrahedra of the reduction, \(m\le1\).
\end{corollary}

\begin{proof}
Average the squared length vector over all vertex permutations.
The average has every entry equal to \(m\), and the objective is
permutation invariant and strictly convex by
Proposition~\ref{bare:convex}. At the regular tetrahedron of side one,
\(v=1/\sqrt2\) and each dihedral angle is \(\arccos(1/3)\). Scaling
and~\eqref{red:range} finish the proof.
\end{proof}

\input{parts/primitive}

\subsection{Supports and angle evaluation}
For any real \(w_0,\ldots,w_3\) summing to one and any normalized
tetrahedron with vertices \(y_i\) on a sphere of centre \(o\) and squared
radius at most \(M=3/8\), we have
\begin{equation}\label{bare:plane}
 P_w(x):=\sum_{i<j}w_iw_jx_{ij}-M
 =\sum_i w_i|y_i-o|^2-M-\Big|\sum_i w_i(y_i-o)\Big|^2\le0 .
\end{equation}
Here \(x_{ij}=|y_i-y_j|^2\). No positivity of the weights is needed,
since all four norms in the first sum are the same. For a differentiable
convex function \(J\) of squared lengths and a positive definite test
point \(t\), it follows that
\begin{equation}\label{bare:affine}
 J(x)\ge J(t)+\nabla J(t)\cdot(x-t)+\beta P_w(x)
 \qquad(\beta\ge0).
\end{equation}
We can choose \(w\) to be the barycentric coordinates of the
circumcentre at \(t\), even when \(t\) violates the radius constraint.
With the first vertex as origin, the three other coordinates solve
\(2D(t)(w_1,w_2,w_3)^{\mathsf T}=\operatorname{diag}D(t)\).

For evaluation at an edge \(ij\) put \(s=x_{ij}\),
\(u=x_{ik},\,w=x_{jk},\,r=x_{il},\,m=x_{jl}\), with \(kl\) the
opposite edge. A dot product in the plane of~\eqref{bare:segment}
gives
\begin{equation}\label{bare:angle}
 \begin{split}
 N_e&=\tfrac12\{s(u+w+r+m-s-2x_{kl})-(u-w)(r-m)\},\\
 \alpha_e&=\frac{\pi}{2}-\arctan\frac{N_e}{2\sqrt{s}\,v}.
 \end{split}
\end{equation}
Indeed, the projected dot product is \(N_e/(2s)\) and the absolute
area determinant is \(v/\sqrt s\). This formula includes obtuse angles.

The corresponding formula at a vertex, in the notation
of~\eqref{bare:bary}, is the solid-angle formula
of van Oosterom and Strackee~\cite{vanOosteromStrackee},
\begin{equation}\label{bare:solid}
 Z=|Y_1||Y_2||Y_3|+\sum_{\rm cyc}|Y_1|(Y_2\cdot Y_3),\qquad
 \Omega_j=2\arg(Z+\mathrm i v).
\end{equation}
For clarity we verify the branch. Normalize the vectors to unit length
and let \(a,b',c\) denote the three pairwise dot products, \(d'\) the
absolute determinant and \(z=1+a+b'+c\). The spherical angles have
unit complex representatives proportional to
\(a-b'c+\mathrm i d'\) and its cyclic companions. By spherical excess,
\[
 e^{\mathrm i\Omega_j}=
 -\frac{\prod_{\rm cyc}(a-b'c+\mathrm i d')}
 {(1-a^2)(1-(b')^2)(1-c^2)}
 =\frac{(z+\mathrm i d')^2}{z^2+(d')^2}.
\]
The second equality follows on expanding
\((d')^2=1+2ab'c-a^2-(b')^2-c^2\). The three directions are in an
open hemisphere, so \(0<\Omega_j<2\pi\), fixing the argument as
in~\eqref{bare:solid}. The quotient \(2\arg(Z+\mathrm i v)/v\) is
decreasing in \(Z\) and in \(v>0\). For the latter assertion the
derivative has the sign of \(\sin\theta\cos\theta-\theta\), with
\(\theta=\arg(Z+\mathrm i v)\in(0,\pi)\).

%% file: parts/primitive.tex
\subsection{A one-dimensional formula for spherical excess}
The following variant of~\eqref{bare:bary} connects the elementary
convexity argument directly to the inverse trigonometric functions
used in the finite calculations. It also makes it possible to check
this connection using only one-variable calculus in Lean.

\begin{lemma}\label{bare:primitive}
Use outgoing vectors \(d,Y,Z\) at a vertex. Let the three interior
dihedral angles along them be \(\alpha_d,\alpha_Y,\alpha_Z\).
With \(s=|d|^2\), put
\[
 T(t)=(1-t)Y+tZ,\qquad Q=|T(t)|^2,\quad L=d\cdot T(t).
\]
Then
\begin{equation}\label{bare:oneD}
 \frac{\alpha_d+\alpha_Y+\alpha_Z-\pi}{v}
       =\int_0^1\frac{dt}{\sqrt Q\,(\sqrt{sQ}+L)} .
\end{equation}
The integrand is convex as a function of the squared lengths.
\end{lemma}

\begin{proof}
Here \(R=Q-L^2/s\) is the projected square in~\eqref{bare:segment}.
Put \(B=Q'/2\), \(N=QL'-LB\) and
\(A=|Y|^2|Z|^2-(Y\cdot Z)^2\). Expansion gives
\[
 N^2+v^2 Q=AsR,\qquad QN'-BN=-LA .
\]
In fact \(Q|Z-Y|^2-B^2=A\), and the first identity follows by
expanding the Gram determinant of \(d,T,Z-Y\). Hence
\[
 F(t)=\arctan\frac{N}{v\sqrt Q},
 \qquad F'(t)=-\frac{vL}{sR\sqrt Q}.
\]
At \(t=0\), \(N=|Y|^2(d\cdot Z)-(d\cdot Y)(Y\cdot Z)\).
Projecting orthogonally to \(Y\) shows that \(N/(v|Y|)=\cot\alpha_Y\).
At \(t=1\) the analogous expression has the opposite sign. Thus
\(F(0)=\pi/2-\alpha_Y\) and \(F(1)=\alpha_Z-\pi/2\).
Add \(F'(t)\) to \(v/(\sqrt s\,R)\) and cancel the factor
\(\sqrt{sQ}-L\) in \(sR\) to obtain the integrand
of~\eqref{bare:oneD} multiplied by \(v\). Equation~\eqref{bare:segment}
now gives the identity. Finally \(Q,s,L\) are linear in the squared
lengths, and \(\sqrt{sQ}+L\) is positive and concave by the concavity
of the geometric mean. Apply the function \(f\) above.
\end{proof}

%% file: parts/faces.tex
\section{Strong faces and angular restrictions}\label{face:section}

\subsection{Face and edge labels}\label{face:def}
Throughout this section lengths are divided by \(b=\sqrt{8/3}\).
Thus every tetrahedron under consideration has circumradius at most
\(\sqrt M\), where \(M=3/8\), and \(v\) is six times its volume in
these coordinates. We use
\[
 S=\frac{49}{100},\qquad q=\frac{479}{1000},\qquad A_0=\frac34.
\]
The lower bound \(A_0\) on squared side lengths will apply to
strong faces. Each finite decimal denotes a rational number.
A vertex of type \(G\) has squared distance at least \(S\) from
\emph{every} other site. For a triangular face \(F\) with squared
side lengths \(x,y,z\), circumradius \(R\), and largest angle \(\omega\), put
\begin{equation}\label{face:clearance}
 H(F)=\max_{\rm cyc}\frac{z}{2+(x+y-z)/\sqrt{xy}}
     =2R^2(1-\cos\omega).
\end{equation}
Indeed, for the angle \(\beta\) opposite the side of squared length \(z\),
the corresponding term is
\(4R^2\sin^2\beta/(2+2\cos\beta)\).
Equivalently, \(H(F)\) is the largest squared distance from a point
of the circumcircle to the nearest of the three vertices.
The three arcs between successive vertices subtend twice the three
angles, and the midpoint of a longest arc attains this maximum.

A face is \emph{strong}, with label \(A\), if its vertices are all
of type \(G\), its three squared side lengths belong to
\([24/32,42/32]\), and \(H(F)\le q\). All other faces are
\emph{weak}, with label \(I\).
An edge is \emph{active} if it is incident to at least one \(A\) face.
In particular it is a \(GG\) edge. A face has the same label in its
two incident tetrahedra, since the vertex types refer to the full
set of sites.

Cut the ring by a plane perpendicular to the edge at its midpoint
(Figure~\ref{face:sections}, left). Near the midpoint each face
gives a ray and each tetrahedron a sector between two consecutive
rays. We call the corresponding wedge \(AA,AI\) or \(II\) according
to the two labels, counting either orientation of a mixed pair as
\(AI\). Its interior dihedral angle is \(\alpha\in(0,\pi)\), and
we write \(a=180\alpha/\pi\) for its measure in degrees.

A run from a strong face to the next strong face with at least one
intervening weak face is a \emph{\(W\) segment}. In cyclic order it
consists of \(AI\), zero or more \(II\) wedges and \(IA\).
With just one strong face the segment returns to that face.

\subsection{Axial coordinates and phase}

For an edge with squared length \(S\le s<3/2\), place its
midpoint at the origin and its ends at axial coordinates \(\pm d\),
where \(d=\sqrt{s}/2\). Set \(p=\sqrt{M-d^2}>0\).
In a face \(F\) through the edge let \(z\) be the absolute axial
coordinate of its third vertex, \(r\) the distance of this vertex
from the axis, and \(e\) its radial unit direction
(Figure~\ref{face:sections}, right). If \(x,y\) are
its squared distances to the two ends, then
\begin{equation}\label{face:radial}
 r^2=\frac{x+y}{2}-\frac{s}{4}-\frac{(x-y)^2}{4s},
 \qquad h=\frac{r^2+z^2-d^2}{2r}.
\end{equation}
Here \(he\) is the face circumcentre, as follows by equating its
distances to an endpoint and to the third vertex.

\input{figures/edge-sections}

For two successive faces the angle between their radial directions
is the interior dihedral \(\alpha\). With \(r'\) the second radial
distance, the determinant formula gives \(v=\sqrt s\,rr'\sin\alpha\).
Each incident tetrahedron has a circumcentre \(o\) in the perpendicular
bisector plane with \(\|o\|\le p\). Equidistance gives \(o\cdot e=h\),
so in particular \(|h|\le p\). We have \(z\le\sqrt M<2d\).
Consequently, on a \(GG\) edge,
\begin{equation}\label{face:radial-floor}
 r^2\ge S-(d-z)^2\ge S-s/4>0.
\end{equation}
For a strong face the same inequalities hold with \(A_0\) in place
of \(S\). The radial estimate also holds for \(s=3/2\), where
\(p=0\) and the phase defined below is unnecessary.

\begin{lemma}[Phase about an edge]\label{face:phase}
Define the phase \(\theta\in[0,180]\), in degrees, by
\[
 \cos(\pi\theta/180)=\frac hp
  =\frac{(x+y-s)\sqrt{s}}
   {\sqrt{[4xy-(x+y-s)^2](3/2-s)}} .
\]
It depends only on the face and the choice of its edge.
For two successive faces with phases \(\theta,\theta'\),
\[
 |\theta-\theta'|\le a\le180-|180-\theta-\theta'|\le\theta+\theta'.
\]
On a \(GG\) edge with \(25/32\le s\le36/32\), every phase is
strictly less than \(110\).
\end{lemma}

\begin{proof}
The formula follows from \(x+y-s=4rh\) and
\(4xy-(x+y-s)^2=4sr^2\).
For the tetrahedron between the faces, lift \(o/p\) to a unit
vector by adjoining the coordinate
\(\sqrt{1-\|o\|^2/p^2}\). Adjoin a zero coordinate to each radial
unit vector. The three spherical distances in degrees are now
\(\theta,\theta',a\). The triangle inequality gives the lower
bound and \(a\le\theta+\theta'\). Replacing the lifted centre by
its antipode gives \(a\le360-\theta-\theta'\) as well. This
argument includes a lift whose last coordinate is zero.

For the phase bound we may assume \(x+y<s\). Then \(s>2S\).
The numerator is smallest at \(x=y=S\). The factor
\(4xy-(x+y-s)^2\) is increasing in each variable in this region,
so the denominator is also smallest there. Thus
\[
 \cos(\pi\theta/180)\ge
 \frac{2S-s}{\sqrt{(4S-s)(3/2-s)}}>-\frac{3}{10}.
\]
The last inequality follows by squaring at \(s=36/32\), since the
magnitude increases up to that endpoint. Finally
\(\sin(\pi/9)>\sin(1/3)>3/10\).
\end{proof}

For the length nodes \(s_j=(24+j)/32\), \(0\le j\le18\), the
price table used below permits nonzero phase coefficients only
at \(2\le j\le11\).
Linear interpolation therefore confines their support to
\([s_1,s_{12}]=[25/32,36/32]\), with zero values at both ends.
Both endpoint evaluations in a length cell use the phase at the
actual length.

\begin{lemma}\label{face:lipschitz}
Suppose \(\theta,\theta'\le110\) are the phases of a wedge and
\(B\) is a \(1\)-Lipschitz function with
\(0\le B(t)\le\max(0,70-t)\). Then
\[
 |B(\theta)-B(\theta')|
 \le\min\{a,B(\theta)+B(\theta')\}\le\min\{a,180-a\}.
\]
\end{lemma}

\begin{proof}
The first inequality follows from nonnegativity and
Lemma~\ref{face:phase}. If both phases are at most \(70\), their
function values sum to at most \(140-\theta-\theta'\).
If \(\theta\le70<\theta'\), the sum is at most
\(70-\theta\le180-\theta-\theta'\), and the reversed case is the
same. If both exceed \(70\), the sum vanishes. This proves the upper
bound.
\end{proof}

\subsection{Widths and separations}

\begin{proposition}[Angular domains]\label{face:angles}
Every edge of a strong face satisfies
\[
 \frac34\le s\le4q-\frac83q^2
       =\frac{489059}{375000}<\frac{42}{32}.
\]
A tetrahedron incident to a strong face satisfies \(v>1/100\).
In degrees, the wedge angles satisfy
\[
 34<a<132\quad(AA),\qquad
 1<a<179\quad(AI),\qquad
 0<a<180\quad(II).
\]
The smaller azimuthal angle between any two distinct strong faces
through the same edge exceeds \(34\) degrees. Thus a \(W\) segment
with distinct endpoints has total turn in \((34,326)\) degrees.
When there is only one strong face,
the unique \(W\) segment turns through \(360\) degrees.
\end{proposition}

\begin{proof}
For a strong face write \(H=H(F)\). The face circumradius satisfies
\(R^2\le M\), by orthogonal projection of a tetrahedral circumcentre.
For the individual term \(H_s=2R^2(1-\cos\beta)\) opposite the edge
of squared length \(s\),
\[
 s=4H_s-H_s^2/R^2\le4H_s-H_s^2/M\le4q-q^2/M ,
\]
using \(H_s\le q<2M\).
All angles of a strong face are acute since
\(42/32<2A_0\). The bound \(\omega\ge\pi/3\) gives \(H\ge R^2\).
The smallest angle is at most \((\pi-\omega)/2\), whence
\[
 A_0\le4R^2\cos^2(\omega/2)=4R^2-H.
\]

\emph{Height and a single strong face.}
Let \(w>0\) be the height of the fourth vertex over this face,
and \(u\) the signed height of the circumcentre, positive towards
that vertex. The preceding inequality gives
\(4u^2\le4M-4R^2\le A_0-H\).
Write \(\rho\) for the distance of the projected fourth vertex
from the face circumcentre. In its radial direction some face vertex
makes an angle at most \(\omega\) at the face circumcentre. If
\(\rho=0\), any radial direction suffices.
When \(\rho\le R\), squared distance along the radius to that vertex
is bounded by \(H\) at both ends and hence throughout.
The \(G\) condition therefore yields \(w^2\ge S-H\).
When \(\rho>R\), the squared planar distance to the same vertex is
at most \(H+\rho^2-R^2\), since \(\cos\omega\ge0\).
The sphere equation \(\rho^2-R^2+w^2=2uw\) now yields
\(S-H\le2uw\).
Both cases imply
\[
 w^2\ge\frac{(S-H)^2}{A_0-H}
       \ge\frac{(S-q)^2}{A_0-q}>\frac1{50^2},
\]
where the fraction decreases with \(H\) on \([0,q]\).
Twice the face area is at least \(A_0^{3/2}/(2\sqrt M)\), by the
circumradius formula. Multiplication by \(w\) gives \(v>1/100\).
The fourth vertex is within
\(\sqrt M+\sqrt{M-A_0/4}<1.05\) of each base edge line. Hence
\(\sin\alpha>w/1.05>\pi/180\) along each such edge. This proves
the mixed wedge bound.

\emph{The upper angle for adjacent strong faces.}
By~\eqref{face:radial} and \(r^2\ge A_0-d^2\),
\[
 h\ge\frac{A_0-2d^2}{2\sqrt{A_0-d^2}}>0,\qquad
 \frac{h^2}{p^2}\ge\frac{3/2-s}{3-s}.
\]
Here \(r-d^2/r\) increases with \(r\). The circumcentre of the
face lies at \(he\), so \(\cos\beta=h/\sqrt{d^2+h^2}\).
The condition \(H_s\le q\) gives \(\cos\beta\ge c_s=s/(2q)-1\),
and for \(c_s>0\) it follows that
\[
 \frac{h^2}{p^2}\ge
       \frac{s c_s^2}{(1-c_s^2)(3/2-s)} .
\]
Use the first bound for \(s\le1.17\) and the second for
\(s\ge1.17\). They are respectively decreasing and increasing
on these ranges and both exceed \(.42^2\) at the split.
As \(\sin(24\pi/180)<.42\), each strong face has phase below
\(66\). Lemma~\ref{face:phase} gives the upper bound for \(AA\)
even outside the support of the phase coefficients.

\emph{Separation without a common circumcentre.}
For this step alone rescale lengths once more by \(K=\sqrt{A_0}\).
Put \(t=d/K\), \(u=z/K\), \(\rho=r/K\), \(L=u^2+\rho^2\), and let
\(m=\rho^2+(t-u)^2\ge1\) be the smaller squared distance to an
endpoint in the new units. We have \(1/2\le t\le .66\) by the
edge bound. With \(\lambda=2q/A_0\), the term
in~\eqref{face:clearance} for the longer of these two sides gives
\[
 m+4tu\le\lambda\big(1+(t-u)/\sqrt m\big).
\]
If \(u\ge t\) the left side is at least \(2\) while the right side
is at most \(\lambda<2\). Thus \(u<t\) and we may replace
\(\sqrt m\) by \(1\) on the right. Since \(L=m-t^2+2tu\),
the point \((u,L)\) belongs to the triangle with vertices
\[
 (0,1-t^2),\qquad (0,\lambda(1+t)-t^2),\qquad
 (Z,1-t^2+2tZ),\qquad
 Z=\frac{\lambda(1+t)-1}{4t+\lambda}.
\]
Call the first two vertices the base and the last one the tip.

Take two distinct strong faces, using primes for the data of the
second. If their smaller azimuth is at most \(34\) degrees,
their third vertices have squared distance in the rescaled units
at most
\begin{equation}\label{face:pair}
 L+L'+2uu'-2c\sqrt{L-u^2}\sqrt{L'-u'^2},\qquad c=.828 .
\end{equation}
Indeed the axial separation is at most \(u+u'\), and
\(\cos(34\pi/180)>c\), as follows by using
\(1-y^2/2+y^4/24-y^6/720\) at \(y=34(22/7)/180\).
At the three vertices \(L-u^2\) is positive, as the radius bounds
below show. It is concave and so is its square root on the triangle.
Thus~\eqref{face:pair} is convex in each argument separately,
so it suffices to bound it on vertex pairs.

Since \(Z'(t)=(\lambda-2)^2/(4t+\lambda)^2\), the function
\(Z(t)\) is increasing, with
\(.27<Z(.5)\), \(Z(.60)<.284\), and \(Z(.66)<.287\).
The base radii lie in \([.75,1.30]\), since
\(1-.66^2>.75^2\) and \(\lambda+\lambda^2/4<1.30^2\).
At the tip \(\rho^2=1-(t-Z)^2\), so \(.92\le\rho\le1\).
For pairs involving the base, maximize
\((u+u')^2+\rho^2+\rho'^2-2c\rho\rho'\) over the two radius
intervals at their endpoints. When both vertices are the tip
the radii agree. The resulting rational checks are
\[
\begin{array}{llr}
\toprule
\text{Pair} &\text{Upper estimate} &\text{Value}\\
\midrule
\text{base, base} &
 \max_{\rho,\rho'\in\{.75,1.30\}}(\rho^2+\rho'^2-2c\rho\rho') & .6379\\
\text{base, tip} &
 .287^2+1.30^2+.92^2-2c(1.30)(.92)& .638193\\
\text{tip, tip},\ t\le .60 &
 4(.284)^2+2(1-c)(1-(.50-.284)^2)&.650574336\\
\text{tip, tip},\ t\ge .60 &
 4(.287)^2+2(1-c)(1-(.60-.287)^2)&.639774664\\
\bottomrule
\end{array}
\]
All four bounds are below \(S/A_0=49/75\), contradicting the
\(G\) condition on the third vertices. This proves separation.
For adjacent faces the wedge is the smaller angle since
\(0<\alpha<\pi\). For distinct endpoints of a \(W\) segment
both complementary turns must exceed \(34\) degrees. A single
strong face instead gives a full turn to itself.
\end{proof}

\begin{remark}[Length ranges]\label{face:limits}
Two local configurations illustrate the endpoints. An isosceles
triangle with squared side lengths \(x,x,s\) has \(R^2=x^2/(4x-s)\).
For \(x=4M-q\) and \(s=4q-q^2/M\) one gets \(R^2=M\) and,
since \(s>x\), \(H=s/(4-s/x)=q\). Thus the strong-face
length bound is attained under the local hypotheses, at \(s>1.30\).
For \(x=S\) and \(s=39/32\) the face is weak and \(R^2<M\).
Its phase about the side of squared length \(s\) exceeds \(120\), since
\((2S-s)/\sqrt{(4S-s)(3/2-s)}<-1/2\).
The phase bound of Lemma~\ref{face:phase} thus requires a restriction
on length even for a \(GG\) edge. In both examples a fourth vertex
at height \(R\) above the circumcentre gives a tetrahedron of
circumradius \(R\) whose three new squared distances are \(2R^2>S\).
\end{remark}

%% file: figures/edge-sections.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
  % Local diagram, with d=2 in these drawing coordinates. All axial
  % offsets are towards Q. For example take s=sqrt(.99) in the text units.
  % At the midpoint the radius in each face is dr/(d+z). The left
  % diagram is reduced by .6125. The right diagram uses the face at 234.
  \begin{scope}[shift={(-3.33,0)}]
    \foreach \dir/\axial/\radial in
      {18/.03/3.20,90/.05/3.25,162/.07/3.22,234/.60/3.00,306/.63/2.96}
      \coordinate (ray\dir) at (\dir:{.6125*2*\radial/(2+\axial)});
    \fill[axisink!7] (0,0) -- (ray18) -- (ray90) -- (ray162) -- cycle;
    \fill[cueink!8] (0,0) -- (ray162) -- (ray234) -- (ray306) -- (ray18) -- cycle;
    \draw[black!65,line width=.46pt] (ray18) -- (ray90) -- (ray162)
      -- (ray234) -- (ray306) -- cycle;
    \foreach \dir in {18,90,162}{
      \draw[axisink,line width=1pt] (0,0) -- (ray\dir);
      \fill[axisink] (ray\dir) circle (1.4pt);
      \node[text=axisink] at ($(ray\dir)+(\dir:.26)$) {\(A\)};
    }
    \foreach \dir in {234,306}{
      \draw[dashed,line width=.65pt] (0,0) -- (ray\dir);
      \draw[fill=white] (ray\dir) circle (1.4pt);
      \node at ($(ray\dir)+(\dir:.30)$) {\(I\)};
    }
    \foreach \dir/\labeltext in {54/AA,126/AA,198/AI,342/IA}
      \node at (\dir:.94) {\(\labeltext\)};
    \node at (270:.83) {\(II\)};
    \fill (0,0) circle (1.5pt);
    \node at (.27,.34) {\(O\)};
    \draw[cueink,line width=.9pt,-{Stealth[length=2mm]}]
      (165:2.40) arc (165:375:2.40);
    \node[fill=white,inner sep=2.2pt,text=cueink] at (270:2.40) {\(W\)};
  \end{scope}
  % In the plane of a single face, C_F is its circumcentre.
  \begin{scope}[shift={(3.33,-1.02)}]
    \coordinate (P) at (-2,0);
    \coordinate (Q) at (2,0);
    \coordinate (O) at (0,0);
    \coordinate (V) at (.6,3);
    \coordinate (D) at (.6,0);
    \coordinate (C) at (0,{(3^2+.6^2-2^2)/6});
    \fill[axisink!7] (P) -- (Q) -- (V) -- cycle;
    \draw[line width=.76pt] (P) -- (Q) -- (V) -- cycle;
    \draw[black!55,densely dashed] (P) -- (C) -- (Q) (C) -- (V);
    \draw[axisink,line width=.8pt] (O) -- node[left] {\(h\)} (C);
    \draw[axisink,line width=.8pt] (D) -- node[right] {\(r\)} (V);
    \draw (O) ++(0,.16) -- ++(-.16,0) -- ++(0,-.16);
    \draw (D) ++(0,.16) -- ++(.16,0) -- ++(0,-.16);
    \foreach \x in {-2,0,.6} \draw[black!50] (\x,-.08) -- (\x,-.76);
    \draw[<->,>=Stealth] (-2,-.67) -- node[below] {\(d\)} (0,-.67);
    \draw[<->,>=Stealth] (0,-.67) -- node[below] {\(z\)} (.6,-.67);
    \foreach \pt in {P,Q,O,V,C} \fill (\pt) circle (1.5pt);
    \node[left] at (P) {\(P\)};
    \node[right] at (Q) {\(Q\)};
    \node[below left,inner sep=1.3pt] at (O) {\(O\)};
    \node[above] at (V) {\(V\)};
    \node[above left,inner sep=2pt] at (C) {\(C_F\)};
  \end{scope}
\end{tikzpicture}
\caption{Two sections through the midpoint \(O\) of an edge \(PQ\).
Left, in the plane perpendicular to \(PQ\), strong faces give solid
rays and weak faces dashed rays. The sector angles sum to \(360^\circ\).
The indicated \(W\) segment traverses \(AI,II,IA\).
Right, in the plane of a weak face \(F=PQV\), the signed distance
from \(O\) to its circumcentre \(C_F\) is \(h\), positive here.}
\label{face:sections}
\end{figure}

%% file: parts/rings.tex
\section{Charging a complete edge ring}\label{ring:section}

A tetrahedron with a small sum of solid angles may need a negative
charge on some of its wedges. We recover the deficit by adding the
charges around an edge. We use two constraints. The wedges
meeting at a strong face share a mark. Along a chain of weak faces
the phases at successive faces cannot vary arbitrarily. This gives
a lower bound in terms of the total interior turn of the chain,
regardless of the number of weak faces.

\subsection{Grades and marks}\label{ring:grade}

Use the face labels of Section~\ref{face:section} with
\(S=49/100\) and \(q=479/1000\).  Write \(s\) for the squared length
of \(e\) after dividing lengths by \(b\), and
\(a=180\alpha_{T,e}/\pi\) for the angle of its wedge in \(T\).
The cyclic list of wedges has total angle \(360\) by
\eqref{red:stars}.  We use the 19 \emph{length nodes} \(s_j\)
and charge only \(GG\) edges with
\[
 s\in[s_0,s_{18}],\qquad s_j=(24+j)/32,\quad 0\le j\le18.
\]
For these edges fix one cell \(s_i\le s\le s_{i+1}\),
\(0\le i\le17\), for the whole ring.  Either choice works at a
shared endpoint. We resolve all ties once per translation orbit.

Suppose first that at least two faces of the ring are strong.  Each
segment from a strong face to the next consists of one \(AA\) wedge
or has the form \(W=AI\,(II)^*\,IA\).  Assign count \(1\) to each \(AA\) wedge. To
give \(W\) a count in \(\{1,\ldots,6\}\), put its total angle into
one of the six successive intervals separated by
\begin{equation}\label{ring:cuts}
 L_\nu+i-8,\qquad (L_1,\ldots,L_5)=(94,160,227,290,353).
\end{equation}
At a threshold allow either adjacent count. The \emph{grade}
\(K_e=\max(4,\min(6,l))\) is the sum \(l\) of the counts clipped to
\([4,6]\). It can differ from the number of wedges. For example,
the six wedges of Figure~\ref{ring:figure} have grade five.
With just one strong face, the whole ring is one \(W\) returning
to that face and we set \(K_e=4\) without applying \eqref{ring:cuts}.
With no strong face set \(K_e=4\) as well.

Once all these grades are fixed, mark each incidence of a strong
face \(F\) and an edge \(e\) of \(F\).  Write \(n\) for the number of grade-six
edges among the other two edges of \(F\).  Use the bit
\[
 t(F,e)=
 \begin{cases}
 \mathbf 1_{\{n=2\}},& K_e=4,\\
 \mathbf 1_{\{n\ge1\}},& K_e\in\{5,6\}.
 \end{cases}
\]
In particular both wedges incident with \(F\) along \(e\) read
the same bit.  This last property is the only constraint on the
bits used for a lower bound on the complete ring.

\subsection{The two charges}\label{ring:charges}

At a length node \(s_j\) the wedge type, marks and grade select a
row of \emph{base prices}. Each row \(P_{j,r}(a)\) is piecewise
affine in the angle \(a\), with the same 60 integer knots from \(0\)
to \(180\) degrees. A second term uses the phases at weak faces.
The price table gives all knot values and phase weights with common
denominator \(2^{30}\) (see the \hyperref[comp:prices]{file format}
in Section~\ref{comp:section}).

Put \(k=K_e-4\). Numbering the 18 rows from zero, take
\begin{equation}\label{ring:rows}
 r=
 \begin{cases}
  3(t+t')+k  & AA,\\
  9+3t+k     & AI\text{ with strong-face mark }t,\\
  15+k       & II .
 \end{cases}
\end{equation}
The marks \(t,t'\) in the first line are the bits of the two
strong faces at the given edge.
Rows \(15,16,17\) are nonnegative and vanish at both endpoints.
Each phase channel \(\ell\) has integer parameters
\(H_\ell>0,\ r_\ell\ge0,\ H_\ell+r_\ell\le70\) and nonnegative
weights \(w_{jk\ell}\), which vanish unless \(2\le j\le11\).
We check these conditions on the table. Use the phase \(\theta\)
of Lemma~\ref{face:phase} at the \emph{actual} squared length \(s\)
for both node evaluations. Put
\[
 B_\ell(\theta)=\max\{0,\min(H_\ell,\theta-r_\ell,70-\theta)\}.
\]
At node \(j\) the unscaled charge of a wedge is
\begin{equation}\label{ring:node}
 \begin{split}
 p^{(j)}_{T,e}&=P_{j,r}(a)+
  \sum_{\ell=1}^{27}\frac{w_{jk\ell}}{2H_\ell}\,b_\ell,\\
 b_\ell&=
 \begin{cases}
   0 & AA,\\
   H_\ell-B_\ell(\theta_I)& AI,\\
   \min\{a,B_\ell(\theta)+B_\ell(\theta')\}& II .
 \end{cases}
 \end{split}
\end{equation}
Here \(\theta_I\) is the phase at the weak end, and
\(\theta,\theta'\) in the last line are the two weak phases.
Before interpolating in length, multiply the entire charge at each
node by the factor \(\kappa_j=c_j/4096\), where
\begin{equation}\label{ring:factors}
 c_j=\begin{cases}
  4072 & j\in\{1,3,4,5,9,10,14,15,16\},\\
  4084 & j\in\{6,7\},\\
  4096 & \text{otherwise}.
 \end{cases}
\end{equation}
At a given node the factor is common to all wedges of the ring.
We can therefore vary the factors in a local inequality without
recomputing any minimum for an unscaled ring. The interpolant
is the \emph{original charge}
\begin{equation}\label{ring:price}
 p_{T,e}=(1-\lambda_e)\kappa_i p^{(i)}_{T,e}
                +\lambda_e\kappa_{i+1} p^{(i+1)}_{T,e},
 \qquad \lambda_e=32(s-s_i).
\end{equation}
It is zero outside the edge domain specified above.  In particular
on an inactive edge every original charge is nonnegative, since the
only possible row is an \(II\) row and the additions are nonnegative.

For use in the local inequalities fix
\begin{equation}\label{ring:parameters}
 \eta=\frac{65}{10^6},\qquad \rho=\frac{794}{10^8},\qquad
 \varepsilon=\frac{10}{10^6},\qquad \delta=\frac{1901}{10^5}.
\end{equation}
The \emph{adjusted charge} is
\begin{equation}\label{ring:reprice}
 p'_{T,e}=
 \begin{cases}
 (1-\eta)p_{T,e}-\rho\,a/360&\text{if \(e\) is active},\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
Here \(a/360=\alpha_{T,e}/(2\pi)\). The same angle rate applies
to every wedge on the active edge. Thus the angle deduction around
the edge is exactly \(\rho\), independent of the wedge types.

\begin{theorem}[Complete rings]\label{ring:main}
For every active edge \(e\),
\begin{equation}\label{ring:bound}
 \sum_{T\supset e} p_{T,e}\ \ge\ \frac{509}{512}\frac{8587}{2^{30}}
       >\frac{7949}{10^9},\qquad
 \sum_{T\supset e} p'_{T,e}>0 .
\end{equation}
For an inactive edge both sums are nonnegative.
\end{theorem}

\subsection{Reading the charges}\label{ring:examples}

\paragraph{\textbf{A negative base price.}}
Consider a regular tetrahedron of unit side in the rescaled
coordinates, with four \(G\) vertices. Since \(1\) is dyadic,
take the limit of \eqref{loc:claim} along squared side lengths
\(1-3^{-n}\), \(n\ge2\). All faces stay strong, with
\(H(F)\to1/3\). Give all six edges grade five. Every mark is zero,
and \eqref{ring:rows} selects
\(P=P_{8,1}\) at \(s_8=1\). Here \(\kappa_8=1\) and \(AA\) wedges
have no phase term. Four entries suffice for the calculation.
\[
\begin{array}{@{}lrrrr@{}}
\toprule
 a & 70 & 71 & 76 & 78\\
\midrule
 2^{30}P(a)&-8\,062\,335&-4\,644\,537&19\,099\,262&25\,650\,942\\
\bottomrule
\end{array}
\]
We round decimal approximations down to eight places in this subsection.
For \(a_*=(180/\pi)\arccos(1/3)\simeq70.52877936\), interpolation
between \(70\) and \(71\) gives \(P(a_*)\simeq-.00582550\).
The two sides of the local inequality satisfy
\[
 6P(a_*)\simeq-.03495295
   <\frac{g_0-g_B+.019010}{\sqrt2}\simeq-.03462589 .
\]
Thus the local bound would fail with nonnegative charges alone.
In the angular relaxation, take five \(AA\) wedges with four
angles equal to \(a_*\). The remaining angle \(360-4a_*\) lies
between \(76\) and \(78\). Using the same row gives a positive sum,
\[
            4P(a_*)+P(360-4a_*)\simeq .00023612 .
\]
This calculation with angles and marks makes no claim of geometric
realizability.

\paragraph{\textbf{Why the grade and marks matter.}}
Keep node \(8\) and use angles \(70,70,70,70,80\) for five \(AA\)
wedges. Of the \(2^5\) choices of shared marks, all zeros give
a minimum cost of
\(4(-8\,062\,335)+32\,408\,183=158\,843\) in units of \(2^{-30}\).
Using the marks \(1,1\) on the last wedge alone, in conflict with
its neighbours, would give \(-9\,017\,828\). Allowing grade four
instead of five while keeping all marks zero would give
\(-33\,239\,063\).

\paragraph{\textbf{The length factors.}}
For the all-\(G\) example \texttt{R26} in
\texttt{audit/review/trees/stations.py}, changing only \(c_7\) from
\(4084\) to \(4096\) raises \(g_B+(\sum_e p_{T,e}-U_T)/v\) from
about \(.01885162\) to \(.01905071\), above the allowance
\(.019010\) in \eqref{loc:claim}.

For fixed factors, tetrahedra, rings and discrete choices, the local
upper bounds and ring lower bounds on the charges are linear constraints
on the table entries. This suggests searching for violated ring
constraints by shortest paths and testing the resulting prices against
local configurations. We need only a feasible table. To verify the
ring constraints we first eliminate the weak phases, then reduce to
integer angles at each length node.

\subsection{A lower bound for a weak segment}\label{ring:weak}

\begin{lemma}\label{ring:phase}
Fix a node \(j\) of the chosen cell and a grade \(K=k+4\). In a \(W\) segment put
\(z=\sum_{II}a\), the total turn in the interior wedges.
The sum of the additions to the base prices
in \eqref{ring:node}, including both mixed wedges, is at least
\begin{equation}\label{ring:phi}
 \Phi_{jk}(z)=\sum_{\ell=1}^{27} w_{jk\ell}
                  \min\{1,z/(2H_\ell)\}.
\end{equation}
This also holds for a segment returning to the only strong face.
\end{lemma}

\begin{proof}
Fix a channel of nonzero weight and put \(H=H_\ell\). Since
\(2\le j\le11\), the actual squared length belongs to
\([s_1,s_{12}]\). Write \(\beta_0,\ldots,\beta_N\) for the
values of \(B_\ell\) at the successive weak faces, and \(a_i\) for
the angle from weak face \(i\) to weak face \(i+1\).
The cap is \(1\)-Lipschitz with \(0\le B_\ell(\theta)\le
\max(0,70-\theta)\). Lemmas~\ref{face:phase} and~\ref{face:lipschitz}
give
\[
 |\beta_i-\beta_{i+1}|\le d_i:=\min\{a_i,\beta_i+\beta_{i+1}\}
                   \le\min\{a_i,180-a_i\}.
\]
In units of \(w_{jk\ell}/(2H)\), the tail cost \(D_i\) and its
interior turn \(z_i\) are
\[
 D_i=H-\beta_N+\sum_{h=i}^{N-1}d_h,\qquad
 z_i=\sum_{h=i}^{N-1}a_h .
\]
For every \(i\) we have
\[
 D_i\ge H-\beta_i,\qquad D_i\ge\min\{z_i,H+\beta_i\}.
\]
Indeed, both hold for \(i=N\), and the first propagates by
\(d_i\ge \beta_{i+1}-\beta_i\). If \(d_i=\beta_i+\beta_{i+1}\), the first
bound at \(i+1\) gives \(D_i\ge H+\beta_i\). Otherwise \(d_i=a_i\),
and adding it to the second bound at \(i+1\) suffices since
\(a_i+\beta_{i+1}\ge \beta_i\). Adding the left endpoint cost \(H-\beta_0\)
now gives at least \(\min\{z,2H\}\), also when \(N=0\).
Restoring the factors and summing proves \eqref{ring:phi}.
\end{proof}

At node \(j\), abbreviate the rows of \eqref{ring:rows} as follows.
Write \(P^{AA}_{uv}(a)\) for the row with
strong marks \(u,v\), \(P^{AI}_{u}(a)\) for the mixed row with
strong mark \(u\), and \(P^{II}(a)\) for the remaining row.
The node and grade are suppressed. Denote by \(\mathcal L\) the
\emph{reduced cost} of the ring at this node,
\[
 \mathcal L=\sum_{T\supset e}P_{j,r(T,e)}(a_{T,e})
            +\sum_{W}\Phi_{jk}(z_W) .
\]
Here \(r(T,e)\) and \(a_{T,e}\) are the row and angle of the wedge
and \(z_W\) is the interior turn of \(W\).
Lemma~\ref{ring:phase} gives \(\sum_{T\supset e}p^{(j)}_{T,e}
\ge\mathcal L\). The reduced cost no longer depends on the
individual phases.

\subsection{A common shift to integer degrees}\label{ring:shift}

At node \(j\), allow \emph{each} \(W\) segment between distinct
strong faces its own choice of shift \(j-9\) or \(j-8\) in the
thresholds \eqref{ring:cuts}. This includes the actual shift in
either incident cell. We allow both shifts even at the two extreme
nodes. With total angle \(m\) and count \(c\) this amounts to
\begin{equation}\label{ring:relaxed}
 34\le m\le326,\qquad
 L_{c-1}+j-9\le m\le L_c+j-8 ,
\end{equation}
omitting the lower threshold for \(c=1\) and the upper for \(c=6\).
Indeed, the two shifted intervals overlap. These bounds and the closed
wedge intervals
\[
 [34,132]\ (AA),\qquad [1,179]\ (AI),\qquad [0,180]\ (II)
\]
contain all actual angles by Proposition~\ref{face:angles}. A
single strong face still calls for one \(W\) of angle \(360\)
without thresholds.

Fix the cyclic word, the marks, the counts and the grade. For each
wedge choose a closed interval between consecutive angle knots that
contains its angle. Open the cycle at a strong face and write
\(x_0=0,x_1,\ldots,x_n=360\) for the cumulative angles. Each wedge
and each segment is a consecutive interval, so all the bounds take
the form
\[
       l\le x_h-x_i\le r,\qquad l,r\in\mathbb Z .
\]
Let \(\xi\) be uniformly distributed on \([0,1)\). Use the
\emph{same} \(\xi\) for all cumulative angles, setting
\[
 y_i=\lfloor x_i+\xi\rfloor .
\]
Monotonicity of the floor and its commutation with integer
translations preserve every difference bound and both anchors.
Splitting the unit interval at \(1-\{x_i\}\) gives
\(\mathbb E y_i=x_i\).

On this cell the base prices are affine and each \(\Phi_{jk}\) is
concave in a sum of angle differences. Thus \(\mathcal L\) is
concave in the cumulative angles. Jensen's inequality gives
\[
 \sum_{T\supset e}p^{(j)}_{T,e}
   \ \ge\ \mathcal L(x)
   \ \ge\ \mathbb E\mathcal L(y).
\]
The rounded words retain their marks and counts and need no
geometric realization. A zero-degree \(II\) wedge has zero base
price and can be erased without changing \(z\). We retain
\(180\)-degree wedges, which do contribute to \(z\). A lower
bound on all integer words therefore covers every finite real
ring, without a prior bound on the number of weak faces.

\subsection{Integer paths and lower certificates}\label{ring:dp}

Fix \(j,K\). The least interior base cost
for a turn \(z\) is given by \(Y(0)=0\) and
\[
 Y(z)=\min_{1\le a\le\min(180,z)}\{P^{II}(a)+Y(z-a)\},
 \qquad 1\le z\le358 .
\]
This follows by removing the first positive part. For endpoint
marks \(u,v\) and \(2\le m\le360\), the least \(W\) cost is
\begin{equation}\label{ring:W}
 F_{uv}(m)=
 \min_{\substack{1\le a,b\le179\\ z=m-a-b\ge0}}
 \big\{P^{AI}_u(a)+Y(z)+\Phi_{jk}(z)+P^{AI}_v(b)\big\}.
\end{equation}
All variables in these minima are integers. At this stage every
\(m\) from \(2\) to \(360\) is possible, using two mixed angles
of one degree and \(m-2\) unit interior angles. With a single strong
face we use \(K=4\) and compare \(F_{00}(360)\) and \(F_{11}(360)\).

For multiple strong faces use the following arcs \(u\to v\)
with count \(c\) and angle \(m\).
\begin{itemize}
\item Use \(P^{AA}_{uv}(m)\) for \(c=1,\ 34\le m\le132\).
\item Use \(F_{uv}(m)\) for each \(c,m\) satisfying
      \eqref{ring:relaxed}.
\end{itemize}
The angle of every such arc satisfies \(34c\le m\le132c\), as is
seen by substituting \(0\le j\le18\) in the thresholds. In
particular a full turn contains at most ten arcs. Count six is empty
since \(353-9>326\), but several arcs can have total count six
or more. Let
\(\chi(l)=\max(4,\min(6,l))\). We seek the least cost
\(M_{jK}\) of a closed walk of angle \(360\) with total count
\(l\) satisfying \(\chi(l)=K\), including the separate
single-face options when \(K=4\). For instance, \(K\) consecutive
\(AA\) arcs of \(360/K\) degrees give a feasible integer walk
in each grade.

For nonempty proper prefixes store the accumulated angle \(n\),
the count \(h\) truncated at six, and the starting and current marks.
The allowed states satisfy
\begin{equation}\label{ring:states}
 \begin{gathered}
 1\le h\le K-1\quad(K=4,5),\qquad 1\le h\le6\quad(K=6),\\
 34h\le n\le\min(326,132h).
 \end{gathered}
\end{equation}
At least one arc remains. This explains the bound \(326=360-34\)
and why for \(K<6\) the prefix count must be less than \(K\).
Truncating a larger count at six preserves the bounds because
\(132\cdot6>326\).

A lower certificate for a proposed value \(M_{jK}\) assigns a potential
\(V_{uv}(h,n)\) at every state in \eqref{ring:states}. For every arc
\(v\to w\) of cost \(p\), count \(c\) and angle \(m\), check
\begin{align}
 V_{vw}(c,m)&\le p,
     &&\text{if \((c,m)\) is a state},\label{ring:init}\\
 V_{uw}(\min(6,h+c),n+m)&\le V_{uv}(h,n)+p,
     &&\text{for valid states},\label{ring:extend}\\
 M_{jK}&\le V_{uv}(h,n)+p,
     &&\text{if the arc closes the ring}.\label{ring:close}
\end{align}
Closure means \(w=u,\ n+m=360,\ \chi(h+c)=K\).
By induction \eqref{ring:init} and \eqref{ring:extend} bound the
cost of every proper prefix from below by its potential. Applying
\eqref{ring:close} then proves the lower bound. At \(K=4\) also
check \(M_{jK}\le F_{uu}(360)\) for both marks.
All costs are unchanged by reversing a path and interchanging its
endpoints. We store the three entries \(00,01=10,11\) and check
both directions.

\subsection{Finding the minima}\label{ring:optimization}

The lower certificate uses all integer angles. To find matching
cycles faster, the search uses the following observation, which
does not require convexity. For a function \(g\) on an integer
interval, call an endpoint or a point satisfying
\(2g(a)<g(a-1)+g(a+1)\) a \emph{corner}. At an interior corner
the forward difference increases strictly.

\begin{lemma}\label{ring:corner}
For a feasible sum constraint \(\sum_i a_i=n\) with the variables
in given finite integer intervals, \(\sum_i g_i(a_i)\) has a
minimizer in which at most one variable is away from a corner of
its function.
\end{lemma}

\begin{proof}
Choose a minimizer maximizing \(\sum_i a_i^2\). If two variables
are away from corners, move one unit from one to the other in
either direction. Both choices are feasible, and their costs
sum to at most twice the minimum. Both must therefore minimize.
The two new sums of squares add to \(2\sum_i a_i^2+4\), which is
impossible by maximality.
\end{proof}

For \(Y\) one can fix the number of parts in a minimizer, apply
the lemma and place the possible exceptional part first. Thus in
the recurrence it suffices to compare the cost of a single part,
when available, with the costs obtained by appending a corner part.
For \eqref{ring:W} first combine the two mixed costs, then combine
their minimum at each sum with the interior cost. In each of these
two convolutions one argument can be restricted to a corner, trying
both choices of argument.

Finally fix the cyclic sequence of marks and counts. For each arc
take the cheaper available type at each angle. The domain is an
integer interval, since for count one the weak option ends no later
than \(104\) and overlaps the \(AA\) interval. Apply
Lemma~\ref{ring:corner} to these arc functions and rotate the cycle
so that the possibly exceptional arc closes it. Hence a dynamic
program with only corner arcs in the prefix and an unrestricted
closing arc still attains the minimum. Reversal permits storing
only three mark pairs. The search also discards prefixes that
cannot fit the remaining turn. For \(K\le5\) one needs
\(360-n\le132(K-h)\), and for \(K\ge5\) one needs
\(360-n\ge34\max(1,K-h)\). These necessary bounds also apply
to every proper consecutive subpath of a feasible cycle, so they
retain the reversed prefixes used by the search.

For a turn of \(N\) units and count cap \(R\), with two marks,
the unrestricted computation for a fixed node and grade uses
\(O(R^2N^2)\) additions and comparisons and \(O(RN)\) working
storage after tabulating the costs. The prefix search takes
\(O(RNJ)\) trials when there are \(J\) corner arcs over all counts
and mark pairs. The independent lower check retains the unrestricted
ranges, so the validity of the bound does not depend on the search
optimizations.

\subsection{Numerical certificate}\label{ring:numerical}

\begin{table}[htbp]
\caption{The 57 minima \(M_{jK}\) in the integer relaxation before
multiplication by \(\kappa_j\), in units of \(1/D\) with
\(D=1440\cdot 2^{30}\). The unique smallest entry, in bold,
is \(12\,365\,280=1440\cdot8\,587\) (Figure~\ref{ring:figure}).}\label{ring:certificate}
\centering
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrr@{\qquad}rrrr@{}}
\toprule
\(j\)&\(K=4\)&\(K=5\)&\(K=6\)&\(j\)&\(K=4\)&\(K=5\)&\(K=6\)\\
\midrule
0 & 12366720 & 41997888 & 47524032 & 10 & 43282080 & 12366720 & 12368160 \\
1 & 12368448 & 12368520 & 43053120 & 11 & 43230960 & 12371040 & 12370560 \\
2 & 12368160 & 12368880 & 12369600 & 12 & 12371328 & 12371040 & 43139808 \\
3 & 41255280 & 12368160 & 12366720 & 13 & 12370752 & 42829920 & 43179840 \\
4 & 12371040 & 12369600 & 12366720 & 14 & 12370464 & 42246720 & 43238880 \\
5 & 43224480 & \textbf{12365280} & 12367296 & 15 & 12369120 & 12370320 & 43235712 \\
6 & 43275168 & 12366720 & 12366972 & 16 & 12369600 & 12369600 & 43100064 \\
7 & 43292448 & 12368160 & 12369600 & 17 & 43228800 & 43250400 & 43254720 \\
8 & 43248384 & 19630080 & 12371040 & 18 & 48375360 & 56078208 & 49959936 \\
9 & 43276608 & 12369600 & 12369600 &  & & &  \\
\bottomrule
\end{tabular}
\end{table}

\input{figures/ring}

\begin{proof}[Proof of Theorem~\ref{ring:main}]
The least common multiple of \(360\), all consecutive knot spacings
and all \(2H_\ell\) in \texttt{C8f.tab} is \(1440\).
Consequently \(D=1440\cdot2^{30}\) clears the denominators of
all integer costs. Table~\ref{ring:certificate} lists the exact
minima in these units.

For each of the \(19\cdot3=57\) pairs \((j,K)\), the program
\texttt{verify.py} in \texttt{computation/rings} computes
\eqref{ring:W} over the full ranges and checks
\eqref{ring:init}--\eqref{ring:close} using the potentials in
\texttt{potentials.json.gz}. Together with the single-face cases
these are \(45\,007\,274\) inequalities, counting both directions
of a pair of distinct marks. It also evaluates a matching cycle for
each entry from \texttt{cycles.json}. The separate \texttt{solve.py}
finds these cycles by the corner search.

In Figure~\ref{ring:figure} the weak segment takes count two at
the threshold \(160+5-8=157\). Its interior turn contributes
\(2^{30}\Phi_{5,1}(25)=15\,425\,426\) in the units of the figure.
Omitting this term would change the total from \(8\,587\) to
\(-15\,416\,839\). The matching cycles establish sharpness only
in the integer relaxation.

The least bound before multiplication by \(\kappa_j\) is
\(12365280/D=8587/2^{30}\). The common shift gives this bound at
both nodes of an actual ring, for the unscaled sums. Since
\(\kappa_j\ge 509/512\), multiplying each such sum by its node
factor gives the first inequality of~\eqref{ring:bound} after
linear interpolation. The same factor at every wedge is crucial
here because some of the summands are negative.
Summing \eqref{ring:reprice} and using \eqref{red:stars} gives
\[
 \sum_{T\supset e}p'_{T,e}
   =(1-\eta)\sum_{T\supset e}p_{T,e}-\rho
   >(1-\eta)\frac{7949}{10^9}-\rho
   =\frac{1696663}{2\cdot10^{14}}>0 .
\]
On inactive edges the original charge is nonnegative wedge by
wedge and the adjusted charge vanishes.
\end{proof}

\begin{remark}[Stability of the ring bound]\label{ring:stability}
For every active edge the same argument gives
\[
 \sum_{T\supset e}p_{T,e}\ \ge\
 \frac{509}{512}\frac{8587+d_e}{2^{30}},
 \qquad
 d_e=\begin{cases}
 \min\{1,|32s-29|\} & K_e=5,\\
 1 & K_e\ne5 .
 \end{cases}
\]
Indeed, every entry of Table~\ref{ring:certificate} except
\((j,K)=(5,5)\) is at least \(12366720=12365280+1440\).
The extra \(1440/D=2^{-30}\) at these nodes interpolates to
\(d_e/2^{30}\) in~\eqref{ring:price} before applying the common
lower factor. Thus equality with the first constant in
\eqref{ring:bound} requires \(K_e=5\) and \(s=29/32\).
The latter is excluded for admissible periodic coverings
by Lemma~\ref{red:generic}.
\end{remark}

%% file: figures/ring.tex
\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.36\textwidth}
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
  \fill[cueink!7] (0,0) -- (138:1.95) arc (138:295:1.95) -- cycle;
  \draw[line width=.48pt] (0,0) circle (1.95);
  \foreach \x/\lab in {0/A_0,69/A_1,138/A_2,295/A_3}{
    \draw[axisink,line width=1.0pt] (0,0) -- (\x:1.95);
    \fill[axisink] (\x:1.95) circle (1.5pt);
    \node at (\x:2.25) {\(\lab\)};
  }
  \foreach \x/\lab in {204/I_1,229/I_2}{
    \draw[dashed,line width=.6pt] (0,0) -- (\x:1.95);
    \draw[fill=white] (\x:1.95) circle (1.5pt);
    \node at (\x:2.25) {\(\lab\)};
  }
  \draw[cueink,line width=1.2pt] (139:1.95) arc (139:294:1.95);
  \foreach \x/\degval in {34.5/69,103.5/69,171/66,216.5/25,262/66,327.5/65}{
    \node at (\x:1.34) {\(\degval^\circ\)};
  }
  \fill (0,0) circle (1.35pt);
\end{tikzpicture}
\end{minipage}\hspace{.012\textwidth}%
\begin{minipage}[c]{.60\textwidth}
\centering
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrr@{}}
\toprule
Arc & Degrees & Count & Cost \(\times 2^{30}\)\\
\midrule
\(A_0 A_1\) & 69 & 1 & \(-15\,514\,698\)\\
\(A_1 A_2\) & 69 & 1 & \(-15\,514\,698\)\\
\(A_2 I_1 I_2 A_3\) & 157 & 2 & \(58\,208\,640\)\\
\(A_3 A_0\) & 65 & 1 & \(-27\,170\,657\)\\
\midrule
Total & 360 & 5 & \(8\,587\)\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{A minimizing cycle for \(j=K=5\) in the integer relaxation.
The entries precede multiplication by \(\kappa_5\).
Solid and dashed rays denote strong and weak faces. All marks are zero.
The highlighted segment includes the phase lower bound at \(z=25\).
This cycle need not be geometrically realizable.}
\label{ring:figure}
\end{figure}

%% file: parts/transfer.tex
\section{Recovering the margin in the local inequalities}\label{tr:section}

Fix an admissible periodic covering as in Lemma~\ref{red:generic}.
Call a tetrahedron \emph{mixed} if it has at least one \(B\) vertex,
including the case in which all four vertices are marked \(B\).
We first collect two estimates from the appendices. We use the
original charges \(p_{T,e}\) of~\eqref{ring:price}, including all six
edges, and the loss \(\delta=.019010\) of~\eqref{ring:parameters}.
\begin{enumerate}
\item For an all-\(G\) tetrahedron, Proposition~\ref{loc:local} gives
\[
     G-g_B+\delta\ \ge\ \sum_{e\subset T}p_{T,e}/v .
\]
\item For a mixed tetrahedron, Propositions~\ref{loc:local}
and~\ref{mix:main} give
\[
 \frac{U_T}{v}-g_B+\delta\ \ge\
 \max\left\{\delta-.01930,\quad
             \frac{11}{10^6}+\sum_{e\subset T}p_{T,e}/v\right\}.
\]
\end{enumerate}
Indeed, in the second case the loss in~\eqref{loc:claim} is
\(.018999\), and the remaining cases of the priced inequality are
covered by~\eqref{mix:priced} with zero loss.

\paragraph{\textbf{Direct summation.}}\label{tr:direct}
Even before the adjustment we have
\[
 U_T-(g_B-\delta)v_T\ \ge\ \sum_{e\subset T}p_{T,e}
\]
for every tetrahedron. Sum over a period and group the right-hand
side by edge orbits. Each ring contributes a nonnegative sum by
Theorem~\ref{ring:main}. Thus Proposition~\ref{red:reduction}
already gives the density bound
\[
             \Theta(.019010)>1.45477216 .
\]
We now exploit the strict surplus on active edges. The adjustment
in~\eqref{ring:reprice} will lower the loss to \(.019000\), increasing
the bound by \(2\cdot10^{-5}/b^3\), about \(4.59\cdot10^{-6}\).
This step requires no further subdivision or search over rings.

\subsection{The margin from an inactive middle edge}

Put \(I_0=[.751,1.218]\) and call an edge \emph{middle} when its
normalized squared length belongs to \(I_0\). This is a length
condition only. It is independent of the face labels.

\begin{lemma}\label{tr:inactive}
On an inactive middle edge of an all-\(G\) tetrahedron,
\(p_{T,e}/v>14\cdot10^{-6}\).
\end{lemma}

\begin{proof}
An inactive edge has grade four and the wedge has type \(II\).
Write \(b(a)=\min(a,180-a)\) in degrees. The grade-four row in
\eqref{ring:rows} satisfies
\[
 10^6 P_{j,15}(a)\ \ge\ m_j b(a),\qquad
 m_j=\begin{cases}
 16 & j=1,\\
 1 & 2\le j\le13,\\
 21 & j=14,\\
 0 &\text{otherwise}.
 \end{cases}
\]
These are 1,140 integer comparisons at the given knots. Between
successive knots both sides are affine because \(90\) is a knot.
On \(I_0\) the length index \(32s-24\) ranges from \(.032\) to
\(14.976\). Hence the interpolated coefficient is at least
\(\min\{.032\cdot16,1,.024\cdot21\}>1/2\).
The phase addition is nonnegative. The squared lengths are at most
\(3/2\), so the edge length times the distances of the two wing
vertices from its line is at most \((3/2)^{3/2}<2\). Thus
\[
 v<2\sin\alpha_e\le 2\frac{\pi}{180}\,b(a).
\]
Applying the factors in~\eqref{ring:factors} to the nonnegative
lower bounds at both endpoints, we obtain
\[
 10^6p_{T,e}/v > \frac{509}{512}\frac{45}{\pi} >14 .
\]
\end{proof}

\subsection{When every middle edge is active}

We require only the following purely geometric inequality. It makes no
reference to a face test or to a choice of grades.

\begin{lemma}[Joint estimate]\label{tr:joint}
For every nondegenerate tetrahedron of normalized squared circumradius
at most \(3/8\), let \(\mathcal M\) be the set of middle edges. Then
\begin{align}
 65(G-g_B+\delta)&>-13/4, \label{tr:uniform}\\
 65(G-g_B+\delta)+7.94\sum_{e\in\mathcal M}h_e&>10 .
 \label{tr:jointineq}
\end{align}
\end{lemma}

\begin{proof}
Write the squared lengths in the order
\[
                   01,\quad 23,\quad 02,\quad 13,\quad 03,\quad 12 .
\]
Classify an edge as \(\mathtt S,\mathtt M,\mathtt L\) according as
its normalized squared edge length is below, in, or above \(I_0\).
An asterisk denotes an unrestricted entry. An \(\mathtt S\)-edge
need not be short in the sense of Section~\ref{red:section}. For
example, \(.60\) is below \(.751\) but above \(S=.49\).
In a row with pattern \(P\) apply~\eqref{bare:affine} to
\[
 J_P(x)=65(G(x)-g_B+\delta)+7.94\sum_{i:P_i=\mathtt M} h_i(x).
\]
This function is convex by Proposition~\ref{bare:convex}. We use
\(w\) from the circumcentre at \(t\). For the right side of
\eqref{bare:affine} put
\[
 c=J_P(t)-\nabla J_P(t)\cdot t-3\beta/8,\qquad
 d_{ij}=\partial_{ij}J_P(t)+\beta w_iw_j,
\]
where \(\partial_{ij}\) denotes differentiation in the coordinate
\(x_{ij}\). For each of the six coordinates take the interval
\([l_i,u_i]\) from
\[
 \mathtt S:[0,.751],\qquad \mathtt L:[1.218,1.5],\qquad
 \mathtt M,\mathtt *:[0,1.5].
\]
For an \(\mathtt M\)-edge we have deliberately enlarged its
interval from \(I_0\) to \([0,1.5]\) when minimizing the affine
function. Consequently \(J_P\) is bounded below by
\begin{equation}\label{tr:row}
 c+\sum_{i=0}^5 \min\{d_i l_i,d_i u_i\}.
\end{equation}
Table~\ref{tr:supports} gives all inputs and strict lower bounds for
this expression. The first row proves~\eqref{tr:uniform}.
One may also obtain this estimate from~\eqref{bare:regular},
since \(65(g_0-g_B+\delta)>-3.183\).

\begin{table}[tb]
\centering
\caption{Affine supports for Lemma~\ref{tr:joint}. The first row
proves~\eqref{tr:uniform}. The remaining twelve prove~\eqref{tr:jointineq},
with the two smallest printed bounds in bold. The coordinates of
the test point are squared edge lengths.}
\label{tr:supports}
\setlength{\tabcolsep}{3.5pt}
\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
 & &\multicolumn{6}{c}{\(10^6 t\)} & Lower\\
\cmidrule(lr){3-8}
Pattern & \(10^3\beta\) & \(01\)& \(23\)& \(02\)& \(13\)& \(03\)& \(12\)& bound\\
\midrule
\input{parts/supports}
\end{tabular}
\end{table}

The next three rows cover two adjacent \(\mathtt S\)-edges, two
adjacent \(\mathtt L\)-edges, or an \(\mathtt S\)-edge opposite
an \(\mathtt L\)-edge. In all other cases the \(\mathtt S\)-edges
form a matching, and so do the \(\mathtt L\)-edges.
These matchings are disjoint as edge sets. An edge of one matching
cannot be opposite an edge of the other. Thus their cardinalities,
each in \(\{0,1,2\}\), specify the pattern up to a permutation of
the vertices. Indeed two disjoint edges use one opposite pair, and
the stabilizer of that pair acts transitively on the other four
edges and on the two remaining opposite pairs. For two singletons
the edges are adjacent. These give the last nine rows. In each case
the edges marked \(\mathtt M\) form a subset of \(\mathcal M\), and
the omitted weights are nonnegative. This proves~\eqref{tr:jointineq}
once the displayed bounds have been checked.

For reproducibility we give the full evaluation rule. Take the Gram
matrix \(D\) at vertex zero. Check its three leading principal minors
for strict positivity. Use \(v=\sqrt{\det D}\),~\eqref{bare:angle}
and~\eqref{bare:excess}, propagating first derivatives by the sum,
product and chain rules. For the two nonrational elementary functions
use \(1/(2\sqrt{x})\) and \(1/(1+x^2)\) as the respective derivatives.
Enclose \(\pi\) by evaluating \(4\arctan(1)\). For any arctangent
argument apply \(z\mapsto z/(1+\sqrt{1+z^2})\) four times. Each step
halves the arctangent. Check \(|z|<1/10\) at the end and use
\(\sum_{r=0}^{17}(-1)^rz^{2r+1}/(2r+1)\) with error at most
\(10^{-36}\) before multiplying by \(16\). All interval operations
are rounded outwards on the grid \(10^{-36}\), with integer square
roots for the radical endpoints. In particular no differentiation
of a rounded number is intended. The value and the gradient are
enclosed simultaneously. The short program
\texttt{computation/transfer/check.py} performs these steps and also
tests the 729 assignments of the three letters against the twelve
patterns and all vertex permutations.

There is also a verification using only values of \(J_P\).
For \(h=10^{-8}\) and a candidate \(x\), put
\(y_i=t-\operatorname{sgn}(x_i-t_i)he_i\) for each differing
coordinate. The point \(t\) is a convex combination of \(x\) and
the \(y_i\), with relative weights \(1\) and \(|x_i-t_i|/h\).
Consequently
\[
 J_P(x)\ge J_P(t)+\sum_i\frac{|x_i-t_i|}{h}
             \bigl(J_P(t)-J_P(y_i)\bigr).
\]
Adding \(\beta P_w(x)\) leaves a sum of univariate piecewise affine
functions with at most one break in each interval. The program
\texttt{audit/transfer/secants.py} checks positive definiteness at
the centre and all twelve possible probes, evaluates the vertex
angles by~\eqref{bare:solid}, and recovers all the printed lower
bounds by this method.
\end{proof}

\subsection{Summation}

\begin{proposition}\label{tr:transfer}
For every tetrahedron in the reduction,
\[
       U_T-(g_B-\delta+\varepsilon)v\ \ge\
       \sum_{e\subset T}p'_{T,e}.
\]
\end{proposition}

\begin{proof}
Put \(D=U_T/v-g_B+\delta\) in this proof. Let \(\mathcal A\) denote
the active edges of \(T\), and \(p_{\rm off}=\sum_{e\notin\mathcal A}p_{T,e}\).
By~\eqref{ring:reprice} we have the identity
\begin{align}
 D-\frac1v\sum_e p'_{T,e}
 &= (1-\eta)\left(D-\frac1v\sum_e p_{T,e}\right)
    +\eta D +(1-\eta)\frac{p_{\rm off}}v
    +\rho\sum_{e\in\mathcal A}h_e . \label{tr:identity}
\end{align}
If \(T\) has at least one \(B\) vertex, \(D\) can be negative. Its lower bound
\(\delta-.01930=-290\cdot10^{-6}\) suffices, because the last two
terms of~\eqref{tr:identity} are nonnegative and
\[
 10^6\left[(1-\eta)\left(D-\frac1v\sum_e p_{T,e}\right)+\eta D\right]
 \ \ge\ 11(1-\eta)-290\eta=11-301\eta>10 .
\]

In an all-\(G\) tetrahedron the first parenthesis is nonnegative
and \(D=G-g_B+\delta\). If one middle edge is inactive,
Lemma~\ref{tr:inactive} and~\eqref{tr:uniform} give
\[
 10^6\left(\eta D+(1-\eta)\frac{p_{\rm off}}v\right)
 > -13/4+(1-\eta)14>10 .
\]
Otherwise, \(\mathcal M\subseteq\mathcal A\) and~\eqref{tr:jointineq}
gives \(10^6(\eta D+\rho\sum_{e\in\mathcal A}h_e)>10\).
The two cases exhaust the possibilities, even if \(\mathcal M\) is empty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:theorem}]
Sum Proposition~\ref{tr:transfer} over the tetrahedron orbits. By
Theorem~\ref{ring:main} the right side is nonnegative when grouped by
edge orbits. This proves~\eqref{red:criterion} with
\(d=\delta-\varepsilon=19/1000\), so Proposition~\ref{red:reduction}
proves all the density inequalities. For the numerical endpoint use
\(2/b^3=(3/4)\sqrt{3/8}\). Substitution with outward rounding gives
\begin{equation}\label{tr:endpoint}
 1.45477676175815292659
 <\Theta(19/1000)<
 1.45477676175815292661 .
\end{equation}
For example, the lower truncations \(3.14159265358979323846\),
\(2.23606797749978969640917\) and \(0.61237243569579452454932\)
for \(\pi,\sqrt5,\sqrt{3/8}\), respectively, suffice, each with one
unit in its last place for the upper bound. The radical enclosures
follow by squaring, and the arctangent rule above checks the first one.
\end{proof}

\begin{corollary}\label{tr:refined}
The finite covering and lower density estimates of
Theorem~\ref{main:theorem} hold with the larger constant
\[
   \Theta(.018999984)>1.45477676910662215494 .
\]
\end{corollary}
\begin{proof}
Keep the prices fixed. In units of \(10^{-6}\), the mixed and
inactive cases of~\eqref{tr:identity} give lower bounds
\(11-301\eta=10.980435\) and \(-13/4+14(1-\eta)=10.74909\).
In the remaining case
each of the twelve support rows used to prove~\eqref{tr:jointineq}
gives at least \(10.016\). Thus in
Proposition~\ref{tr:transfer} we may use \(10.016\cdot10^{-6}\)
in place of \(\varepsilon\). Subtracting this from \(\delta\)
gives \(.018999984\). The same summation and the same radical
and arctangent bounds give the result.
\end{proof}

\subsection{A deduction for centres with a close neighbour}

The mixed case in~\eqref{tr:identity} still has a positive margin
at the refined bound. By retaining part of the corrected
solid angle we can count the affected sites directly.

\begin{corollary}\label{tr:close}
Put \(d_{\rm r}=.018999984\) and \(\xi=3\cdot10^{-7}\).
Suppose \(N\) labelled unit balls cover a cube of side \(H>0\).
Let \(C_b\) count the labels whose centres lie within distance
\(.7b=\sqrt{98/75}\) of the centre of a different label.
Include equality and coincident centres, and count each qualifying
label once. Then
\begin{equation}\label{tr:saving}
     \Theta(d_{\rm r})H^3
          \ \le\ \frac{4\pi}{3}\bigl(N-\xi C_b\bigr).
\end{equation}
For a covering of space and an observation cube of side \(L>2\)
the same estimate holds with \(H=L-2\), counting only labels and
witnesses inside the cube. An infinite count gives a vacuous bound.
\end{corollary}

\begin{proof}
For an admissible periodic covering put
\[
 Z_T=U_T-(g_B-d_{\rm r})v_T-\sum_{e\subset T}p'_{T,e}.
\]
By the proof of Corollary~\ref{tr:refined}, \(Z_T\ge0\).
On a mixed tetrahedron retain the term \(\eta D\)
in~\eqref{tr:identity}. Since the first parenthesis there is at
least \(11\cdot10^{-6}\), we have
\[
 Z_T\ge\eta(U_T-a_0v_T)+k v_T,\qquad
 a_0=g_B-.01930,\qquad k=(11-301\eta-10.016)10^{-6}.
\]
Here \(U_T\ge a_0v_T\) by Proposition~\ref{mix:main} and
\(10^6 k=.964435>.3a_0\), since \(a_0<3.2\). Hence
\[
 Z_T-\xi U_T\ge
     (\eta-\xi)(U_T-a_0v_T)+(k-\xi a_0)v_T\ge0 .
\]

Suppose there are \(n\) site orbits, \(m_B\) of them marked \(B\).
In all-\(G\) tetrahedra \(U_T=\Omega_T\), and every contributing
angle is at a \(G\) site. Their sum is at most \(4\pi(n-m_B)\)
by~\eqref{red:stars}. Summing the bounds on \(Z_T\) and using
Theorem~\ref{ring:main} and Lemma~\ref{red:budget} gives
\[
 (g_B-d_{\rm r})\sum_T v_T
 \ \le\ (1-\xi)\sum_T U_T
       +\xi\sum_{T\ {\rm all}\text{-}G}\Omega_T
 \ \le\ 4\pi(n-\xi m_B).
\]

Repeat the given cube covering as in Lemma~\ref{red:periodization},
contract by \(c\) and use moves of length less than \((1-c)/4\)
in Lemma~\ref{red:generic}. Each original witness pair gives
two distinct sites at distance less than
\(.7bc+(1-c)/2<.7b\) in every copy. Thus
\(n=m^3N\) and \(m_B\ge m^3 C_b\). Divide by \(3m^3\) and let
\(c\) increase to one as in Proposition~\ref{red:reduction}.
For a finite window count, retain every label whose centre lies in
the window, with multiplicities. These balls cover the closed
concentric cube of side \(L-2\) by the proof of that proposition.
The witnesses in the retained list are precisely the witnesses
within the window.
\end{proof}

%% file: parts/supports.tex
\texttt{******} & 810821 & 1000000 & 1000000 & 1000000 & 1000000 & 1000000 & 1000000 & -3.184 \\
\midrule
\texttt{S*S***} & 616608 & 751000 & 997211 & 751000 & 997211 & 1257722 & 1197514 & 11.516 \\
\texttt{***L*L} & 1329079 & 760901 & 713343 & 1018799 & 1218000 & 1018799 & 1218000 & \textbf{10.016} \\
\texttt{SL****} & 960898 & 751000 & 1218000 & 979792 & 979792 & 979792 & 979792 & 11.389 \\
\addlinespace[2pt]
\texttt{MMMMMM} & 863618 & 1000000 & 1000000 & 1000000 & 1000000 & 1000000 & 1000000 & \textbf{10.016} \\
\texttt{SMMMMM} & 785047 & 751000 & 922986 & 1078703 & 1078703 & 1078703 & 1078703 & 13.408 \\
\texttt{MMMMML} & 998312 & 918883 & 918883 & 918883 & 918883 & 1095442 & 1218000 & 11.576 \\
\texttt{SSMMMM} & 738637 & 751000 & 751000 & 1124500 & 1124500 & 1124500 & 1124500 & 14.645 \\
\texttt{MMMMLL} & 1017603 & 891000 & 891000 & 891000 & 891000 & 1218000 & 1218000 & 10.063 \\
\texttt{SMMMML} & 890213 & 751000 & 880528 & 1010899 & 997558 & 1129942 & 1218000 & 12.624 \\
\texttt{SSMMML} & 817478 & 751000 & 751000 & 1060554 & 1060554 & 1155795 & 1218000 & 12.755 \\
\texttt{SMMMLL} & 909489 & 751000 & 863627 & 972394 & 972394 & 1218000 & 1218000 & 10.340 \\
\texttt{SSMMLL} & 830398 & 751000 & 751000 & 1031000 & 1031000 & 1218000 & 1218000 & 10.047 \\
\bottomrule

%% file: parts/computation.tex
\section{Finite checks and reproducibility}\label{comp:section}

The manuscripts, Lean files, source code, certificates and a SHA-256
manifest are available together in version~1.0.1 at
\begin{center}
\small\url{https://github.com/LanyaLight/ball-coverings-3d/tree/v1.0.1}
\end{center}
Run the commands below from the root of that version, using a fresh
output directory each time. To check the local inequalities on all
the stored boxes and repeat the mixed calculation, use
\runcommand{python -I -B verify.py --leaves --jobs 6 --work run-leaves}
This requires Python 3.10 or newer and a C++20 compiler with signed
128-bit integer intermediates. The reference build uses GCC 16.1.0
with assertions enabled and trapping checks for undefined arithmetic.
The program must exit successfully and report \texttt{PASS} in
\texttt{run-leaves/summary.json}. Running \texttt{verify.py} without
options checks small calculations and the consistency of stored
records. It skips the fresh traversal of all terminal boxes.

For scale, a six-worker run on a Core i9-13980HX under Windows
took about 22 minutes, including compilation, the small checks and
the comparison of records. The mixed calculation took 204 seconds
and the priced traversal, including its build, took 954 seconds.
Peak private committed memory for the process group was about
830~MiB. These figures are from a development run under concurrent
load. They exclude the Lean builds and the additional checks below.

\subsection{Small checks}
The computer-assisted parts use a rational price table together with
the multipliers in~\eqref{ring:factors}.
The proof uses its entries, with no assumption about how well they
solve an optimization problem. Both copies of \texttt{C8f.tab} in
the accompanying material have the following SHA-256 digest.
\begin{center}
\small\texttt{8049cdf26a5761ce9e98fe1dd2190a867de702fc24ccdb8237c1dc516822fc5b}
\end{center}
Both copies retain CRLF line endings. The manifest covers the
other inputs as well.
The program \texttt{computation/faces/check.py} verifies the
arithmetic of the face tests. In \texttt{computation/rings},
\texttt{verify.py} checks the complete system of lower bounds, and
\texttt{solve.py} constructs minimizing cycles separately.
For the estimate in Section~\ref{tr:section}, the two checks in
\texttt{computation/transfer} and \texttt{audit/transfer} use different
expressions for the angles and different ways of establishing affine
bounds. These programs use only the Python standard library.

\input{parts/price-format}

\subsection{Box calculations}
For Appendix~\ref{mix:section} the command
\runcommand{python -I -B computation/mixed/verify.py}
builds and runs the C++ verifier. At precision
\(2^{-40}\), the angular comparisons visit \(675\,194\) nodes,
and the nine mixed cases visit \(9\,982\,179\). Repeating at
\(2^{-39}\) and \(2^{-41}\) gives the same conclusions with
different subdivisions.

For Appendix~\ref{loc:section} use
\runcommand{python -I -B computation/local/replay.py --jobs 10 --out c8f-run}
to regenerate the subdivision. This builds the different local
tests and runs the 31 root boxes on the grid \(2^{-42}\). An
optimized build and a build with Clang 23.1.1 reproduced all the
work records, including the diagnostic counters. These builds share
the mathematical tests. The run-time checks of
Section~\ref{loc:arithmetic} are part of the verification.
All splits are determined by the box and the selected tests. A work unit is specified by its root
and a binary path in the tree. The worker recovers the box by replay
of that path. Table~\ref{comp:counts} does not count these repeated
visits to ancestors.

The totals satisfy \(2\cdot29\,762\,516-31=59\,525\,001\), as
required for a forest of full binary trees. The recorded run
uses \(4\,563\) work units, each containing at most \(100\,000\)
nodes. The option \texttt{--audit} checks the partition and
the counts against the stored records. To establish the
inequalities one must also verify the leaves.

\par\medskip\noindent\begin{minipage}{\linewidth}
\makeatletter\def\@captype{table}\makeatother
\centering
\caption{Local inequalities for the original charges. In \(R,X,Y\)
the numbers of \(B\) vertices are zero, one and two, respectively.
Root depths are zero. Table~\ref{loc:roots} gives the root boxes,
including the outward rounding at the cut \(S\).}
\label{comp:counts}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Case & Roots & Nodes & Leaves & Maximum depth\\
\midrule
\(R\) & 17 & \(37\,492\,815\) & \(18\,746\,416\) & 67\\
\(X\) & 9 & \(7\,232\,857\) & \(3\,616\,433\) & 56\\
\(Y,\ s_{BB}\ge S\) & 1 & \(71\,233\) & \(35\,617\) & 35\\
\(Y,\ 1/1024\le s_{BB}<S\) & 4 & \(14\,728\,096\) & \(7\,364\,050\) & 64\\
\midrule
Total & 31 & \(59\,525\,001\) & \(29\,762\,516\) & 67\\
\bottomrule
\end{tabular}
\end{minipage}\par\medskip

A shorter replay uses \texttt{computation/forest/verify.py}.
The file \texttt{shape.bin.gz} gives one bit per node in preorder.
A one requests a split, whose axis and coordinate are recomputed
after propagating the order constraints. A zero requests the full
leaf test, which must succeed. Thus one can omit all unsuccessful
attempts at closing internal boxes. Each root starts with one
pending box and must finish with an empty stack. A split replaces
the first box by its two children, while an accepted leaf removes
one box. Unread bits and leftover boxes are both errors.
The program reconstructs all the work units from the bits before
comparing their records with the reference run.
This is the priced calculation selected by \texttt{--leaves}.

The top-level option \texttt{--full} regenerates the subdivision.
Floating-point proposals may differ across platforms. A difference
in the resulting partition can fail the strict comparison with
the archived records even if every box has been verified. In
diagnosing a failure one must distinguish such a mismatch from
a failed assertion, a rejected leaf or an incomplete traversal.
Only successful runs count as reproductions.

\subsection{A second verification of the local inequalities}\label{comp:independent}
We used a second implementation on the grid \(2^{-46}\).
For the nine mixed cases the command
\runcommand{python -I -B audit/mixedconvex/run.py -j 4}
starts from the edge ranges and order conditions in
Appendix~\ref{mix:section}. It constructs a new subdivision,
using the same geometric reduction and scalar arrow bounds.
The recorded trees have \(4\,095\,221\) nodes. Of their
\(2\,047\,615\) leaves, \(9\,220\) are excluded and
\(2\,038\,395\) pass a strict numerical comparison.
The program also checks the short-edge cutoff and all 57 slope
bounds used for the possible \(II\) price. The wider parameter
range in Proposition~\ref{mix:main} applies only to the unpriced
bounds. Details are in \texttt{audit/mixedconvex/README.md}.

For the priced boxes the command
\runcommand{python -I -B audit/smooth/run.py --part all -j 6}
checks the same \(29\,762\,516\) leaves as the primary calculation.
It reads the raw prices, the tree shapes and one method byte per leaf.
It uses the same geometric reduction and the same genericity
assumptions. It recomputes the inequalities without the proposed
planes, multipliers or numerical tests of the search.

Here is one difference in the estimates. On positive definite boxes,
write \(T=1/v\) and \(H_i=180\alpha_i/(\pi v)\), with \(\alpha_i\)
in radians. By the cone argument in Section~\ref{bare:section},
a tangent plane gives a lower bound for each of \(H_i,T\).
Multilinear interpolation of corner values gives an upper bound.
Thus an affine price \(ma+c\) in degrees, divided by \(v\), is
\(mH_i+cT\). An upper bound uses the lower estimate for a negative
coefficient and the upper estimate for a positive one. Taking the
cornerwise maximum of several upper arrays still gives an upper
bound for the maximum of their interpolants. This allows the
verifier to handle changes of slope of the angular prices directly.

The verifier checks all \(3\,182\,917\) geometric exclusions.
For the other \(26\,579\,599\) leaves it can exclude infeasible
subboxes or prove the required inequalities after further
subdivision. The recorded run made \(1\,602\,705\) additional
binary splits. In particular, for all \(23\,526\,337\) smooth
leaves the whole-box volume test precedes any such split.
Details of the price envelopes, the treatment of small volume
and the tests on the spherical segments are in
\texttt{audit/smooth/README.md}.

\subsection{An example with a small margin}\label{comp:cap}
A small positive value in a corner test can be checked independently
of the search that found it. Consider the short \(Y\) tree with index
30, numbering the roots from zero in the order of
Table~\ref{loc:roots}. Follow the path
\begin{center}
\texttt{100000101110100010100011100010101011101110101011010011111111},
\end{center}
where a zero selects the lower child. At this box the spherical
segment estimate of Section~\ref{loc:cap} applies. There is one
surviving mask and a single edge to price. For~\eqref{loc:plane}
use the weights
\[
                2^{-16}(49532,48609,64855,65536).
\]
Let \((a_k,c_k)\) be the two integer entries at corner \(k\) in the
test of Lemma~\ref{loc:multiplier}, after subtracting the price
and the interpolation loss. The first entry is the score, the
second a lower bound for the radius constraint, both in units
of \(2^{-42}\). Then
\begin{equation}\label{comp:margin}
 \max_{z\ge0}\min_{0\le k<64}2^{-42}(a_k+zc_k)
       =\frac{436958793}{123074370616780914688}.
\end{equation}
Indeed, at \(z=402657725/811532288\), all 64 pairs satisfy
\[
 811532288 a_k+402657725 c_k\ \ge\ 12671804997 .
\]
The two rows \((704115119,-1419101399)\) and
\((-101200331,203963177)\) attain equality. The opposite signs
of their slopes give the reverse bound for every \(z\).
Thus the best common margin for these rows and this plane is
between \(63957\cdot2^{-54}\) and \(63958\cdot2^{-54}\).
This is a margin of the certificate and need not equal the
minimum geometric slack on the box. The command
\runcommand{python -I -B audit/local/cap\_example.py --cpp}
checks the 64 pairs and repeats their calculation with two C++
builds. The Lean proof in \texttt{P03.CapExample}
starts at the root, reconstructs the box and proves its local
inequality, including~\eqref{comp:margin}.

\subsection{Scope of formalization}
The development uses Lean 4.36.0 and a fixed revision of Mathlib.
The periodic reduction, the construction of simplicial cells after
perturbation, the vertex-star budget, the ring reduction and the
summation of charges are formalized. The kernel checks lower
certificates and attaining cycles for all 57 discrete ring problems.
The lower bounds extend to real angles by the marked-segment
argument. For Lemma~\ref{tr:joint} the formal proof establishes
the convexities in squared lengths via~\eqref{bare:segment}
and~\eqref{bare:oneD}, the 169 evaluations for the secant argument
and the coverage of all 729 assignments. The inactive-edge estimate
uses 1,140 knot comparisons and interpolation in both variables.
The strict density enclosure~\eqref{tr:endpoint} uses rational
bounds for \(\pi\) and square roots.

\paragraph{\textbf{Tree structure.}}
The preorder words of the 31 local trees and the nine mixed trees
contain \(69\,507\,180\) bits before padding. Lean checks all prefix
conditions and the length of every word. It follows that there are
\(34\,753\,610\) terminal nodes. These totals include an auxiliary
mixed comparison and omit the separate angular tests. We group the
bits into lanes of length 16. Within a block the kernel checks
the prefix balances in parallel by exact integer operations.
The proof rules out carries across lanes. The command
\runcommand{python -I -B audit/forest/kernel.py --out words}
reconstructs these proofs from the compressed data, given the
Lean and Mathlib installation described in \texttt{REPRODUCE.md}.

\paragraph{\textbf{Leaf inequalities.}}
In \texttt{audit/forest/Application.lean} one can supply the local
inequalities for the boxes reached by the stored words, or use
\texttt{P03.Stored.checked\_decimal} with the single verification
hypothesis \(\mathtt{confirm}(f)=\mathtt{true}\).
The mixed words are fixed. For each priced box, \(f\) specifies either a split
by the prescribed rule or a leaf test. Each block must start at the required address,
pass the box tests and leave the ordered list of boxes reconstructed
from its pending addresses. Each root must end with an empty stack.
The proof covers the integer comparisons, interpolation errors and
passage to the covering inequality, independently of how the
proposals were found. The same hypothesis gives
Corollary~\ref{tr:refined} in \texttt{P03.Refinement.checked\_decimal}
and both the direct bound at loss \(.019010\) and
Corollary~\ref{tr:close} in \texttt{P03.Enhance}.

\paragraph{\textbf{The finite list of tests.}}
For the archived subdivision the ledger fixes the addresses and
bit range of each priced block. Only the proposal bytes remain
free. In \texttt{P03.Blocks}, \texttt{words\_eq} proves that the
blocks concatenate to the stored words and \texttt{jobs\_iff}
shows that acceptance is equivalent to passing \(612\) mixed and
\(4\,563\) priced tests.

The full interval verification and the kernel replay of all
\(552\) modules of the extended Lean project both passed.
The replay checks the proof terms with their stated hypotheses.
As an additional check, the compiled Lean evaluator accepted all
\(614\) mixed blocks (\(4\,978\,715\) leaves in the required
blocks, plus two auxiliary blocks) and \(260\) distinct priced
blocks covering \(8\,560\,683\) leaves in \(14\) complete trees
and parts of the remaining trees. These executions use the compiler
and runtime. Kernel reduction checked the first eight leaves of
each mixed tree, the single-leaf priced trees 24 and 25 and a
seven-leaf subtree of tree 23. The full Boolean hypothesis has
not been evaluated in the kernel.

\paragraph{\textbf{Independent checks of selected leaves.}}
A separate calculation with denominator \(2^{96}\) reconstructs
the boxes from their paths. It resolves all \(3\,182\,917\)
exclusions and all \(299\,675\) leaves of type \texttt{simple}.
It does not take a plane or a price bound from the search.
Including selected boxes from the other tests gives
\(3\,503\,971\) distinct leaves. The selections are deterministic
and carry no statistical guarantee for the remaining leaves.

\paragraph{\textbf{Storage of proposals.}}
The directory \texttt{audit/local/proposals} contains the method choices and
auxiliary data for every priced leaf. An integer implementation
of Cramer's rule at the grid midpoint reproduces all
\(29\,749\,148\) nonempty plane fields after rescaling and
rounding. With this predictor the compressed data occupy
\(15\,459\,134\) bytes, excluding the tree words and index.
The reconstructed proposals reproduce the original
\(406\,714\,563\) bytes. Each proposed plane and multiplier
still requires a proof of its applicability.

\paragraph{\textbf{Bounds without subdivision.}}
For Theorems~\ref{comp:secondary} and~\ref{edge:thm} the formal
proofs include the full argument through the density of arbitrary
coverings. Their entry points are \texttt{P03.DualBound} and
\texttt{P03.EdgeBound}. The commands
\runcommand{python -I -B audit/analytic/verify.py --out star-run}
\runcommand{python -I -B audit/analytic/verify.py --edge --out edge-run}
rebuild the two proofs separately and replay their declarations over
the external imports. The additional check in
\texttt{audit/analytic/slice.py} restricts the replay to the
declarations used by the specified results.
The full library proves the finite-cube part of
Corollary~\ref{edge:weighted} in
\texttt{P03.Edge.Weighted.labelled\_cube}. The window version
and its extension to arbitrary positive radii are proved in
\texttt{P03.Enhance}. These extensions lie outside the scope
of the second command.

\paragraph{\textbf{Statements for coverings.}}
The file \texttt{audit/forest/Radius.lean} gives the finite-cube,
window and uniform lower density statements without deductions
for arbitrary positive radius. The four theorems are
\texttt{P03.Radius.primary}, \texttt{refined}, \texttt{vertex}
and \texttt{edge}, the last three in the same namespace.
Only the first two require the Boolean hypothesis.
For general sets \texttt{P03.Enhance} proves the window
argument using a Borel set between the given set and its closure
with the same outer measure as the given set. The formal development uses the simplicial case of
the Delaunay construction after perturbation. The more general
subdivision for cospherical sites in Lemma~\ref{red:delaunay}
is outside its scope. The project in \texttt{audit/angular}
formalizes the sharp bounds, equality conditions and numerical
enclosures in the companion note. The covering bounds are
independent of those results.

%% file: parts/price-format.tex
\paragraph{\textbf{Reading the price table.}}\label{comp:prices}
The file \texttt{computation/rings/C8f.tab} starts with
\(19,60,27,2^{30}\), the numbers of length nodes, angle knots and phase
channels and the common denominator. The next line gives the knots
in degrees. Then come the 27 pairs \((H_\ell,r_\ell)\).
Each block starts with \(j,34,132,1,179,34,326\), the length index
and the angle bounds for \(AA\) wedges, mixed wedges and \(W\)
segments with distinct endpoints, respectively. Its next 18 rows give the
numerators of \(P_{j,r}\) in knot order, and its final three give
the numerators of \(w_{jk\ell}\) in channel order, one row per grade.
Thus there are \(19(18\cdot60+3\cdot27)=22\,059\) price and weight
entries. The examples in Section~\ref{ring:examples} can be checked
with \texttt{audit/rings/examples.py}.

%% file: parts/gap.tex
\section{An independent bound from the vertex stars}\label{comp:gap}

The solid angles alone give a shorter proof of a weaker bound.
It uses the reduction of Section~\ref{red:section} and the convexity
in Section~\ref{bare:section}. Two supporting planes suffice for the
numerical part of the proof, with no subdivision of the shape domain.

\begin{theorem}\label{comp:secondary}
If \(N\) unit balls cover a cube of side \(H>0\), then
\[
 \frac{4\pi N}{3H^3}\ \ge\ \Theta_{\rm v}
     =\frac{2}{b^3}(g_0+.00168)>1.43305358821 .
\]
In particular the uniform lower density is at least \(\Theta_{\rm v}\).
Inequality~\eqref{main:window}, Proposition~\ref{main:inner} and
Corollary~\ref{main:convex} follow with \(\Theta_{\rm v}\) in place
of \(\Theta_*\).
\end{theorem}

\subsection{The two adjacent integers}
The solid angle \(\omega=3\arccos(1/3)-\pi\) of the regular tetrahedron
satisfies \(22\omega<4\pi<23\omega\). We choose a piecewise linear
function that vanishes at the two averages \(4\pi/22\) and \(4\pi/23\)
and is negative between them. In this section put
\[
    \mu=.068,\qquad \nu=.061,\qquad L=4\pi ,
\]
and for \(u\ge0\) put
\begin{equation}\label{q:fee}
 f(u)=\min\{\mu u,\ \max\{\mu(u-L/22),\,\nu(L/23-u)\}\}.
\end{equation}
The cap \(\mu u\) allows any number of very small angles. In a vertex
star mark each corner at which we use the inner maximum, resolving
ties arbitrarily, and let \(n\) count these marks. An unmarked corner
contributes \(\mu u\ge-\nu u\). Since the angles sum to \(L\),
\[
 \sum_{\rm star} f(u)
 \ \ge\ \max\{\mu L(1-n/22),\,\nu L(n/23-1)\}\ \ge\ 0.
\]
The first term is nonnegative for \(n\le22\), the second for \(n\ge23\).

\emph{Comparison of marking rules.}
Write
\(P_0=L/\omega\), \(y=u/\omega\) and
\[
 M(I,y)=\min_{\ell\in\{-,+\}}\{w_\ell y-d_\ell I\},\qquad
 I\in\{0,1\}.
\]
For our two pairs
\[
 (w_-,d_-)=(1-\mu,-\mu P_0/22),\qquad
 (w_+,d_+)=(1+\nu,\nu P_0/23)
\]
the charges satisfy \(y-f(\omega y)/\omega=\max_I M(I,y)\) for
\(y\ge0\). Indeed, \(I=0\) gives \((1-\mu)y\), and marking the
corner (\(I=1\)) is optimal exactly when \(u\ge\nu L/(23(\mu+\nu))\).
The intercepts are chosen so that
\(w_-P_0-22d_-=w_+P_0-23d_+=P_0\).

Eriksson~\cite[\S2, (2)--(3), Lemma~3]{Eriksson}
uses the pairs \((.916,-.087034)\) and \((1.057,.0564912)\).
There a single mark \(I_T\) must work for all choices of the four
low or high labels. Here each corner can choose its own mark \(I_{T,j}\).
For fixed pairs this relaxes the local requirement, since
\[
 \max_I\sum_j M(I,y_j)\ \le\ \sum_j\max_I M(I,y_j),
 \qquad y_j=\Omega_j/\omega .
\]
Aquila~\cite[\S3, Lemma~1 and the proof of Theorem~1]{Aquila}
rounds the relative volume \(z=\sqrt2\,v\) to zero or one, rounding
up at \(1/2\). The count of ones in a star determines the choice of
parameter there, with a separate estimate for the rounding error.
We return to the local inequality of~\cite{Aquila} below.

\emph{The local requirement.}
It remains to show for each tetrahedron that
\begin{equation}\label{q:budget}
 G-\frac1v\sum_{j=0}^3 f(\Omega_j)\ \ge\ g_0+.00168 .
\end{equation}
Indeed, multiply by \(v\) and sum over a period of an admissible
periodic covering with \(N\) site orbits. By~\eqref{red:stars} the
angle sum is \(4\pi N\) and the sum of the charges is nonnegative.
Thus \(4\pi N\ge(g_0+.00168)6\mathcal V/b^3\) by~\eqref{red:sums}.
The passage to cubes and finite windows is the same as in the proof
of Proposition~\ref{red:reduction}.

If \(G-g_0\ge.23\), the left side of~\eqref{q:budget} is at least
\((1-\mu)G>g_0+.00168\). Henceforth suppose \(G-g_0<.23\).
Ignoring the cap gives an upper bound on each charge. Number the
vertices from zero, putting the \(k\) that use the increasing line
first. Define
\begin{align*}
 W_k&=(1-\mu)\sum_{j<k}G_j+(1+\nu)\sum_{j\ge k}G_j,\\
 K_k&=\sqrt2 L\bigl(k\mu/22-(4-k)\nu/23\bigr).
\end{align*}
It suffices to prove
\begin{equation}\label{q:five}
             W_k+K_k/z\ \ge\ g_0+.00168\qquad (0\le k\le4).
\end{equation}
In increasing order of \(k\) the \(K_k\) are, within \(10^{-9}\),
\[
 -.188532772,\quad -.086469390,\quad .015593992,\quad
 .117657374,\quad .219720756 .
\]
Using \(\arccos(1/3)=\pi/2-\arctan(1/\sqrt8)\) in~\eqref{bare:regular}
gives \(3.118542280176<g_0<3.118542280178\) and
\(22.7946651<P_0<22.7946652\). For these decimals one can
use Machin's formula \(\pi=16\arctan(1/5)-4\arctan(1/239)\)
and the alternating sums in Lemma~\ref{q:support}.

\subsection{Volume and the opposite edges}
In the order \((01,23),(02,13),(03,12)\), write the squared lengths
of each pair as \(p_i+d_i,p_i-d_i\), \(1\le i\le3\). Put
\[
 m=\tfrac13\sum_i p_i,\quad D=1-m,\quad A=\sum_i(p_i-m)^2,
 \quad B=\sum_i d_i^2,\quad \sigma=2A+B .
\]
Recall that \(D\ge0\) by~\eqref{bare:plane} with equal weights.
The following estimate controls \(K_k/z\) when \(K_k<0\).

\begin{lemma}\label{q:volume}
For every tetrahedron in the reduction,
\begin{equation}\label{q:energy}
                   G-g_0\ge 4.67D+.83A .
\end{equation}
If \(G-g_0<.23\), then
\[
 .46\le z\le1,\qquad
 1-z^2\le 3D+1.41\sigma\le3.4(G-g_0).
\]
\end{lemma}

\begin{proof}
For pair \(i\) give the endpoints of its first edge weight
\((1+t)/4\) and the other two vertices weight \((1-t)/4\).
After multiplication by 16, \eqref{bare:plane} reads
\[
 -2(3m-2p_i)t^2+4d_i t-6D\le0\qquad(t\in\mathbb R).
\]
Thus \(2p_i\le3m\) and \(d_i^2\le3(3m-2p_i)D\), including the
case of zero quadratic coefficient. Summing gives \(B\le9mD\le9D\).

By convexity and symmetry, averaging the squared lengths under the
identity and the three double transpositions can only decrease \(G\).
This replaces each pair by \(p_i,p_i\). The average still has a
positive definite Gram matrix. Divide these squared lengths
by \(m\), obtaining \(q_i=1+u_i=p_i/m\), and write
\(A'=\sum u_i^2=A/m^2\). Thus \(\sum_i u_i=0\) and \(0<q_i\le1.5\).
In the resulting tetrahedron the volume variable \(v'\) satisfies
\[
 2(v')^2=\prod_i(3-2q_i)\le1
\]
by expansion of the Gram determinant and the arithmetic--geometric
mean inequality. The four denominators in~\eqref{bare:solid} coincide,
with value
\[
                Z=\sqrt{q_1q_2q_3}+\sum_i \sqrt{q_i}(1.5-q_i)>0.
\]

We claim \(Z\le5/2-17A'/24\). For the product term,
\(u_1u_2u_3\le A'/12\). Indeed for a positive product arrange that
\(u_1>0\) and \(u_2,u_3<0\). Then \(u_1\le1/2\),
\(u_2u_3\le u_1^2/4\) and \(A'\ge3u_1^2/2\).
Thus \(q_1q_2q_3\le1-5A'/12\), and the square root is at most
\(1-5A'/24\). For the other terms use the identity, with \(q=1+u\),
\[
 \tfrac12-\tfrac34u-\tfrac12 u^2-\sqrt q(1.5-q)
             =(\sqrt q-1)^2(3-2q)/4\ge0 .
\]
This proves the claim. The new value \(8\arctan(v'/Z)/v'\) of the
objective decreases in \(v'\). At \(v'=1/\sqrt2\) its derivative in
\(Z\) is \(-8/(Z^2+1/2)\le-32/27\) for \(0<Z\le5/2\).
Comparison with the regular tetrahedron and rescaling give
\[
 G\ \ge\ m^{-3/2}\bigl(g_0+(32/27)(17/24)A'\bigr).
\]
Now \(m^{-3/2}\ge1+\tfrac32D\) and \(\tfrac32 g_0>4.67\),
which proves~\eqref{q:energy}.

Return to the original tetrahedron. Define
\[
 E=\begin{pmatrix}
 -2(p_1-m)& d_3&d_2\\
 d_3&-2(p_2-m)&d_1\\
 d_2&d_1&-2(p_3-m)
 \end{pmatrix}.
\]
To see the geometric meaning of \(mI+E\), take the sign vectors
\(\varepsilon_0=(1,1,1)\) and \(\varepsilon_i=2e_i-\varepsilon_0\)
for the three coordinate vectors \(e_i\). Dividing them by \(2\sqrt2\)
gives a regular tetrahedron of side one. If \(R\) is the linear part of
the affine map to our normalized tetrahedron, the six squared lengths
give \(R^{\mathsf T}R=mI+E\). These are also the coordinates used by
Eriksson~\cite[\S3, Lemma~4]{Eriksson} and
Aquila~\cite[\S4, (7)]{Aquila}. In particular, (7) of~\cite{Aquila}
gives \(B\le9D\).
Taking determinants and expanding gives
\(z^2=\det(mI+E)=m^3-m\sigma+\det E\). The arithmetic--geometric
mean inequality on the eigenvalues gives \(z^2\le m^3\le1\).
The sum of the squared row norms of \(E\) is \(2\sigma\), so
\(\lvert\det E\rvert\le(2\sigma/3)^{3/2}\).
Under the smallness hypothesis we have \(m>.95\) and
\(\sigma\le(2/.83)(G-g_0)<.555\), using \(B\le9D\).
Hence \(\lvert\det E\rvert\le.41\sigma\), giving
\[
 1-z^2\le 3D+1.41\sigma\le3.4(G-g_0).
\]
The last step follows by comparing coefficients of \(D,A\) in
\eqref{q:energy}. Since \(1-3.4\cdot.23>.46^2\), the lower bound
on \(z\) follows as well.
\end{proof}

In Eriksson's notation~\cite[\S3, (4)]{Eriksson},
\(s^2=\operatorname{tr}(E^2)=2\sigma\) and the relative volume
is our \(z\). Thus \(I_T=1\) exactly when \(2\sigma\le1.21\)
and \(z\ge.42\). In particular, \(G-g_0<.23\) forces this mark
by the bounds \(\sigma<.555\) and \(z\ge.46\) just proved.

\subsection{A weighted inequality and four applications}
For \(w_j\ge c_j^5>0\) we claim
\begin{equation}\label{q:tilt}
        \sum_j w_jG_j\ \ge\
        g_0\left(\frac58\sum_j c_j^2-\frac32\right).
\end{equation}
Order the outgoing edges at each vertex by opposite-pair index in
\eqref{bare:bary}. Average also over the three cyclic shifts of this
order. At fixed \(t\in\Delta\), let \(q_{j,\ell}\) be the squared norm
in that integral for vertex \(j\) and shift \(\ell\).
The corresponding value for the regular tetrahedron is
\(r=1-\sum_{i<l}t_it_l\). Across the twelve frames each edge occupies
each outgoing position equally often and likewise each opposite
position. Thus the mean of the \(q_{j,\ell}\) is \(mr\).
The tangent to \(c_j^5 q^{-3/2}\) at \(q=c_j^2r\) gives
\[
 w_j q^{-3/2}\ \ge\ (5c_j^2/2-3q/(2r))r^{-3/2}.
\]
Sum over the vertices, average over the shifts and integrate, using
\(m\le1\) and \(\int_\Delta r^{-3/2}=g_0/4\).
This yields~\eqref{q:tilt}.

Aquila~\cite[\S4, (6)]{Aquila} gives a remainder on a restricted
parameter interval. In our notation, with \(y_j=\Omega_j/\omega\),
that inequality reads
\[
 \frac1{4z}\sum_j t_j^{5/2}y_j-\frac58\sum_j t_j+\frac32
 \ \ge\ \frac{\min(z,1-z)}{25z}
       +\frac{\gamma}{4}\sum_j(t_j-1)^2
\]
for \(\gamma\in\{0,1/4\}\) and
\((22/P_0)^{2/3}\le t_j\le(23/P_0)^{2/3}\).
Since \(y_j/(4z)=G_j/g_0\), taking \(t_j=c_j^2\) and dropping the
nonnegative terms on the right gives~\eqref{q:tilt} in this range.
We also need parameters outside it, for example \(c_j=1.011912\)
with \(c_j^3P_0>23\). The scalar tangent itself works for all \(c_j>0\).
For \(w_j=c_j^5\)
its remainder is \(r^{-3/2}D_{\rm A}(c_j^2,q/r)\), where
\(D_{\rm A}(t,x)=t^{5/2}x^{-3/2}-5t/2+3x/2\) is the function
used in~\cite[\S4, (11)]{Aquila}.

We give lower bounds for the gain \(W_k+K_k/z-g_0\).
\begin{itemize}
\item For \(k=0\), Lemma~\ref{q:volume} gives
\((1+\nu)(G-g_0)\ge-K_0(1/z-1)\), since
\((1+\nu)z(1+z)/3.4>-K_0\). The gain is at least
\(\nu g_0+K_0>.001698\).
\item For \(k=4\), the gain is at least \(K_4-\mu g_0>.00765\).
\item For \(k=3\), use \(c_j=.986014\) for \(j<3\) and \(1.011912\)
for \(j=3\). The fifth powers are below the respective weights.
Equation~\eqref{q:tilt} and \(K_3/z\ge K_3\) give a gain above
\(.00195\).
\item For \(k=1\) and \(z\le.94\), write
\(W_1=G/2+(2W_1-G)/2\). Use Lemma~\ref{q:volume} for \(G\)
and~\eqref{q:tilt} for \(2W_1-G\), with \(c=.97118\) at vertex
zero and \(d=1.02328\) at the other three. The gain is at least
\[
 \frac{1-z^2}{6.8}+\frac54g_0\left(\frac{c^2+3d^2}4-1\right)
        +\frac{K_1}{z}.
\]
This is concave on \([.46,.94]\) because \(K_1<0\). Its values at
the endpoints exceed \(.01030\) and \(.00747\), respectively.
\end{itemize}

\input{parts/vertex-supports}

\subsection{A limit of the vertex argument}
How far can one improve Theorem~\ref{comp:secondary} by changing
the slopes? Aquila~\cite[\S6]{Aquila} gives an obstruction to the
two-count argument of~\cite[(2), (4), (5)]{Aquila} by combining a
regular tetrahedron with a pyramid over an equilateral triangle.
We use the same two shapes, with a slightly different height,
to test the corner charges in~\eqref{q:fee} directly.

\begin{proposition}\label{q:limit}
Let \(\mu,\nu\ge0\) in~\eqref{q:fee}. Suppose that for every
nondegenerate tetrahedron of normalized circumradius at most \(\sqrt{3/8}\)
we have
\[
       G-\frac1v\sum_j f(\Omega_j)\ge g_0+\delta .
\]
Then \(\delta<.0017617002\). In particular,
\(2(g_0+\delta)/b^3<1.4330911115\).
\end{proposition}

\begin{proof}
Put \(t=\min\{\nu,5\mu\}\). The regular tetrahedron has
\(v=1/\sqrt2\). Since
\[
 4\sqrt2(\omega-L/23)<.027841106,\qquad
 4\sqrt2(L/22-\omega)<5\cdot.027841106 ,
\]
its four charges give \(\delta\le .027841106\,t\).

For the second test take an equilateral base of normalized squared side
\(y=3s-2s^2\) with \(s=.986034\), and give the three edges to
the apex squared length \(s\). The height is \(s\sqrt{2/3}\), so
the circumradius is \(\sqrt{3/8}\) and \(v=sy/\sqrt2\).
In the unit-sphere coordinates of~\cite[\S6]{Aquila}, the base
lies at height \(1-4s/3=-.314712\).
The denominators \(Z_j\) used in Lemma~\ref{q:support} are
\(\sqrt s(4s-3y/2)\) at the apex and \(y(3\sqrt s/2+\sqrt y)\)
at each base vertex. The same arctangent bounds give
\[
 .57119890739<\Omega_{\rm apex}<.57119890741,\qquad
 .54473950732<\Omega_{\rm base}<.54473950733 .
\]
In particular \(G-g_0<.0021980504\). The apex angle exceeds
\(L/22\), so its charge is nonnegative. Writing \(u=\Omega_{\rm base}\),
we have \(u>5(L/23-u)>0\). Thus even the cap \(\mu u\) is at
least \(t(L/23-u)\). The three base vertices together give
\[
       \delta + .0068958804\,t \le .0021980504
\]
since \(3(L/23-u)/v>.0068958804\). Eliminating \(t\) between
the two tests gives the result.
\end{proof}

The gain \(.00168\) thus exceeds \(95.362\%\) of the supremum of
the gains allowed by this local condition. The restriction applies
to~\eqref{q:fee} and places no upper bound on the optimal covering
density.

%% file: parts/vertex-supports.tex
\subsection{Two supports with a quadratic remainder}
The remaining cases are \(k=1\) with \(z\ge.94\), and \(k=2\).
A tangent based at the regular tetrahedron misses the different
effects of changing the two edges of an opposite pair. We therefore
move the point of tangency, keeping the pair means fixed.
Write \(y\) for the point of tangency in each case. Take
\(p_i(y)=1\) for \(i=1,2,3\) and use the differences
\[
 \begin{array}{@{}crrr@{}}
 \toprule
 k & d_1(y)&d_2(y)&d_3(y)\\ \midrule
 1&-.0111&-.0111&-.0111\\
 2&-.023 &0&0\\
 \bottomrule
 \end{array}
\]
Only positive definiteness of the Gram matrix is required at \(y\).
Indeed, \(I+E(y)\) has diagonal entries one and the off-diagonal
entries in each row have absolute values summing to at most \(.023\).
Thus it is positive definite at both points.

\begin{lemma}\label{q:support}
For \(k=1,2\), let \(x=(x_{01},x_{23},x_{02},x_{13},x_{03},x_{12})\)
be the squared lengths of a nondegenerate tetrahedron in normalized
units, with every \(x_{ij}\le3/2\).
With \(\ell_k(x)=a_k+b_k\cdot x\) as in
Table~\ref{q:table}, one has
\begin{equation}\label{q:strong}
 W_k(x)\ \ge\ \ell_k(x)+.20 A+.35\sum_i\bigl(d_i-d_i(y)\bigr)^2 .
\end{equation}
\end{lemma}

\begin{table}[htbp]
\centering
\caption{Intercept and slopes of the tangent to \(W_k\) at \(y\).
Rounding each coefficient down preserves the lower bound because
all six squared edge lengths are positive.}
\label{q:table}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
\(k\)&\(a_k\)&\(01\)&\(23\)&\(02\)&\(13\)&\(03\)&\(12\)\\
\midrule
1&8.0153725&$-.7828611$&$-.8198034$&$-.7828611$&$-.8198034$&$-.7828611$&$-.8198034$\\
2&7.7621093&$-.7407323$&$-.8108114$&$-.7760276$&$-.7760276$&$-.7760276$&$-.7760276$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
For the table compute \(v=\sqrt{\det H}\) using the Gram matrix
at vertex zero, with \(H_{ij}=(y_{0i}+y_{0j}-y_{ij})/2\) for
\(1\le i,j\le3\) and \(y_{ii}=0\). If vertex \(j\) has outgoing
squared lengths \(s_1,s_2,s_3\)
with opposites \(s'_1,s'_2,s'_3\), put
\[
 Z_j=\sqrt{s_1s_2s_3}+
       \tfrac12\sum_{\rm cyc}\sqrt{s_1}\,(s_2+s_3-s'_1).
\]
At these two points \(Z_j>0\) and \(0<v/Z_j<1/3\). The value and
differential needed for each term are
\[
 G_j=\frac{2}{v}\arctan\frac{v}{Z_j},\qquad
 dG_j=\frac{2(Z_j\,dv-v\,dZ_j)}{v(Z_j^2+v^2)}
                         -G_j\,\frac{dv}{v}.
\]
To reproduce the bounds, use integer square roots to enclose radicals
and round each arithmetic operation outwards to multiples of
\(10^{-32}\). Bound the arctangent by the alternating partial sums
with last indices 33 and 34, starting at index zero. Use
\(d\sqrt r=dr/(2\sqrt r)\), form the weighted sum and take the
intercept \(W_k(y)-\nabla W_k(y)\cdot y\). The intercept lies in
\((8.01537256,8.01537257)\) and \((7.76210937,7.76210938)\),
respectively. The calculation is given in \texttt{audit/analytic/dual.py}.

We next bound the error of the exact tangent. Put \(\theta=1/16\)
and \(y'=(1-\theta)y+\theta x\). In any of the twelve frames used
for~\eqref{q:tilt}, write \(q(x)\) for the squared norm in
\eqref{bare:bary} at fixed barycentric coordinates. The function \(q\)
is linear in the squared lengths. It is positive and is bounded
above by the largest squared outgoing length, by convexity of the
squared norm. Thus
\[
 q(y')\le (15\cdot1.023+1.5)/16<1.03^2,\qquad
 \max\{q(x),q(y)\}\le1.5<1.23^2 .
\]
Write \(s=\sqrt{q(y')}\), and take \(t\) to be \(\sqrt{q(x)}\)
or \(\sqrt{q(y)}\). The error in the tangent to \(w q^{-3/2}\) at
\(s^2\), evaluated at \(t^2\), is exactly
\begin{equation}\label{q:remainder}
 \frac{w(t^2-s^2)^2}{s^5(s+t)^2}
       \left(\frac32+3\frac{s}{t}
                     +2\frac{s^2}{t^2}+\frac{s^3}{t^3}\right).
\end{equation}
This follows by multiplication. The coefficient of \((t^2-s^2)^2\)
is a positive combination of \(s^{i-5}t^{-i}(s+t)^{-2}\) for
\(0\le i\le3\), so it decreases in each of \(s,t\).
At \(s=1.03,\ t=1.23\) and the smallest weight \(w=.932\)
it exceeds \(.9\).

Let \(R\) be the integral over \(\Delta\) of the sum over vertices
and average over shifts of \((q(x)-q(y))^2\). Applying the two
tangent estimates with coefficients \(\theta,1-\theta\) cancels the
first variations and gives
\[
 \theta W_k(x)+(1-\theta)W_k(y)
         \ge W_k(y')+.9\theta(1-\theta)R .
\]
Use the ordinary support at \(y\) to bound \(W_k(y')\) below.
Subtract \(W_k(y)\) and divide by \(\theta\). This gives a gain
of at least \(.9(1-\theta)R\) over the value at \(x\) of the exact
tangent based at \(y\).

It remains to integrate a quadratic polynomial. In the barycentric
coordinates of~\eqref{bare:bary}, use cyclic indices and put
\(\rho_i=t_i-t_{i+1}t_{i+2}\) and
\(\tau_i=t_i+t_{i+1}t_{i+2}\). Before a cyclic shift, the four
expressions for \(q(x)-q(y)\) are
\[
 \sum_i\rho_i(p_i-1)+\sum_i\varepsilon_{ji}\tau_i(d_i-d_i(y)),
 \qquad 0\le j\le3,
\]
where \(\varepsilon_{ji}\) is coordinate \(i\) of the sign vector
\(\varepsilon_j\) in the proof of Lemma~\ref{q:volume}.
The sign columns and the constant column are orthogonal. In the
first sum, averaging the square over three shifts gives
\[
 D^2\Big(\sum_i\rho_i\Big)^2+\frac A6
                           \sum_{i<l}(\rho_i-\rho_l)^2 ,
\]
by expansion using \(\sum_i(p_i-m)=0\). The identities
\[
 \int_\Delta\sum_{i<l}(\rho_i-\rho_l)^2=\frac{11}{30},\qquad
 \int_\Delta\tau_i^2=\frac{19}{180}
\]
follow from \(\int_\Delta t_1^a t_2^b t_3^c=a!b!c!/(a+b+c+2)!\)
for nonnegative integers \(a,b,c\). The first identity also follows
from the moment in Aquila~\cite[\S4, before (10)]{Aquila}. Indeed,
\(\rho_i-\rho_l=(1-t_l)^2-(1-t_i)^2\), so each summand integrates to
\(11/90\), the mean of half this square under the uniform probability
measure on \(\Delta\). Summing over the four vertices gives
\[
       R\ge\frac{11}{45}A+\frac{19}{45}\sum_i(d_i-d_i(y))^2 .
\]
Multiplication by \(.9\cdot15/16\) proves~\eqref{q:strong}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{comp:secondary}]
For \(k=1,\ z\ge.94\), use Lemma~\ref{q:volume} to write
\[
 -K_1(1/z-1)
 \le \frac{-K_1(3D+1.41\sigma)}{.94\cdot1.94}
 \le .15D+.068\sigma .
\]
The first row of Table~\ref{q:table} and~\eqref{q:strong} therefore
give
\begin{align*}
 W_1+K_1/z-g_0
 &\ge 3.2073790+K_1-g_0+4.6579935D+.0369423\sum_i d_i \\
 &\hspace{12mm} +.35\sum_i(d_i+.0111)^2-.068B ,
\end{align*}
where the remaining coefficient of \(A\) is positive.
In~\eqref{bare:plane} use the weights
\((1+3u,1-u,1-u,1-u)/4\). This yields
\(3D\ge 2u(1-u)\sum_i d_i-3mu^2\).
Take \(u=-.01176\) and \(h=-3(.0369423)/(2u(1-u))\).
Since \(0<h<4.6579935\) and \(m\le1\), we obtain
\[
 4.6579935D+.0369423\sum_i d_i\ \ge\ -hu^2.
\]
Completing three squares bounds the last two terms of the previous
estimate below by \(-3(.35)(.068)(.0111)^2/(.35-.068)\).
The resulting gain exceeds \(.001692\).

For \(k=2\), use \(K_2/z\ge K_2\) and put \(r=p_1-m\).
The second row gives
\[
 W_2+K_2/z-g_0\ge 3.1064552+K_2-g_0+
         4.6556541D+.0700791d_1+.0005115r+.20r^2.
\]
The weights \((1+u,1+u,1-u,1-u)/4\) give
\(3D\ge2ud_1-(m-2r)u^2\). With \(u=-.02258\) and
\(h=-3(.0700791)/(2u)\) we have \(0<h<4.6556541\).
As \(m\le1\), the last four terms sum to at least
\[
           -hu^2/3-(.0005115+2hu^2/3)^2/.8 .
\]
This gives a gain above \(.002710\), completing~\eqref{q:five} and
hence~\eqref{q:budget}.
\end{proof}

%% file: parts/edge.tex
\section{A complete-turn bound without subdivision}\label{edge:section}

A single function of the dihedral angle suffices to exploit the
complete turn about an edge without using the price tables.
We need Lemma~\ref{q:volume}, inequality~\eqref{q:tilt} and the
rounding procedure in the proof of Lemma~\ref{q:support} from
Section~\ref{comp:gap}. The argument also gives a deduction for
close neighbours. The marking rule, the term \emph{active} and
the symbols \(f,\delta,\mu,\rho,\gamma\) are local to this section.

\begin{theorem}\label{edge:thm}
Put
\[
 \delta=.00266,\qquad
 \Theta_{\rm e}=\frac{2(g_0+\delta)}{b^3}>1.43350368195,
 \qquad r=\sqrt{26/75}.
\]
Suppose that \(N\) labelled unit balls cover a cube of side \(H>0\).
Let \(C\) count the labels whose centres are at distance at most \(r\)
from the centre of another label. Count each qualifying label once,
allowing coincident centres. Then
\begin{equation}\label{edge:finite}
 \Theta_{\rm e}H^3\ \le\ \frac{4\pi}{3}\left(N-\frac C{20000}\right).
\end{equation}
For a covering of space and a cube of side \(L>2\), the same inequality
holds with \(H=L-2\), counting only labels and neighbours inside
that cube. The assertion for an infinite count is vacuous.
In particular the uniform lower density is at least \(\Theta_{\rm e}\).
\end{theorem}

\subsection{The charge around an edge}
Fix an admissible periodic covering of cubic period \(P>10\) as in
Section~\ref{red:section}. Mark a site if another site lies at
normalized squared distance less than \(.13\), replacing the earlier
threshold \(.49\). Since \(r^2/b^2=.13\), this is exactly the
condition that a neighbour lies at physical distance strictly less
than \(r\). The neighbour need not belong to the tetrahedron under
consideration. An edge \(e\) is now \emph{active} if both endpoints
are unmarked and \(x_e\ge .86\). Thus every wedge at \(e\) uses the
same test, with no reference to face labels.

Let \(F_T\) and \(A_T\) denote the marked vertices and active edges
of a tetrahedron \(T\). We omit \(T\) when there is no ambiguity.
With angles in radians, put
\[
 \mu=.01225,\qquad \rho=.7,\qquad \gamma=.00225,
 \qquad g=G-g_0,\qquad G_j=\Omega_j/v,
\]
\[
 f(t)=\min\{t,\rho(\pi-t),\max\{t-2\pi/5,\rho(\pi/3-t)\}\}.
\]
The two inner lines allow a negative charge near the regular angle.
The two outer terms control small angles and angles near \(\pi\).

At each wedge of an active edge \(e\) choose a term attaining the
outer minimum in \(f\), resolving ties arbitrarily. Let \(k\) count
the choices of \(\rho(\pi-\alpha)\) and \(n\) the choices of the
inner maximum. The other choices give \(\alpha\). Using first the
increasing and then the decreasing line in the maximum gives
\[
 \sum_{T\supset e} f(\alpha_{T,e})
 \ \ge\ \pi\max\{2-k-2n/5,\,\rho(k+n/3-2)\}\ \ge\ 0 .
\]
Indeed \(\rho(\pi-\alpha)\ge\alpha-\pi\) and
\(\alpha\ge-\rho\alpha\), while the angles sum to \(2\pi\)
by~\eqref{red:stars}. If \(5k+2n>10\), then \(2(3k+n)>10\), so
\(3k+n\ge6\) by integrality. Summing over active edge orbits gives
\[
 E=\sum_T\sum_{e\in A_T} f(\alpha_{T,e})\ge0 .
\]

It remains to prove a local estimate and to control the marked
vertices. Our local estimate is
\begin{equation}\label{edge:budget}
 \mu\sum_{e\in A} f(\alpha_e)
 \ \le\ (g-\delta)v+
 \bigl(\gamma-.069\,\mathbf 1_{\{g\ge .23\}}\bigr)
                         \sum_{j\in F}\Omega_j .
\end{equation}
The change of coefficient at \(g=.23\) lets us recover the cost
of marks by summing over a cap in each marked vertex star.

\input{parts/edge-near}
\input{parts/edge-far}
\input{parts/edge-star}

%% file: parts/edge-near.tex
\subsection{An affine bound from one edge}
We first record a lower bound for \(G\) in terms of a single edge.
We will use it again in the large-\(g\) range and at a marked
vertex. For every edge \(e\),
\begin{equation}\label{edge:support}
                         G\ge4.3273-1.709x_e .
\end{equation}
In particular, \(g<.23\) implies \(x_e>.5727\), and \(g<.56\)
implies \(x_e>.375\).

To prove~\eqref{edge:support}, write \(s=x_e\), let \(t\) be the
squared length of the opposite edge and let \(q\) be the sum of
the four remaining squared lengths. To calculate a tangent, set these
four squared lengths equal to \(y\). Subtracting the equalities of squared
distances shows that the two opposite edges and the segment joining
their midpoints are mutually perpendicular. Near the test point
\((s,t,y)=(.51,.8111,1.1629)\) we have
\[
 v^2=st\bigl(y-(s+t)/4\bigr),\qquad Z_s=\sqrt s(2y-t/2)+s\sqrt y ,
\]
where \(Z_s\) is the denominator in~\eqref{bare:solid} at either
end of \(e\). Interchange \(s,t\) to obtain \(Z_t\). The restriction
of \(G\) to these shapes is therefore
\[
 \Psi(s,t,y)=\frac4v\left(\arctan\frac v{Z_s}+\arctan\frac v{Z_t}\right).
\]
The four slopes corresponding to \(y\) are equal by symmetry and the
intercept is \(5\Psi/2\) by homogeneity of degree \(-3/2\). At the
test point, within \(10^{-8}\) in each component,
\[
 (5\Psi/2,\Psi_s,\Psi_t,\Psi_y/4)
   =(8.64716367,-2.30357262,-.85536521,-.71366615).
\]
Here \(v^2=.344424490125\) and \(0<v/Z_s,v/Z_t<1/3\).
The rounding procedure in Lemma~\ref{q:support} applies directly.
Rounding all coefficients down in the tangent to \(G\) gives
\[
 G\ge8.647-2.304s-.8568t-.714q .
\]
Now~\eqref{bare:plane} with weights \((5,5,6,6)/22\), the first
two on \(e\), gives \(25s+36t+30q\le181.5\). Multiplying by
\(.714/30\) eliminates \(t,q\) and proves~\eqref{edge:support}.

\subsection{Small excess over the regular tetrahedron}

\begin{lemma}\label{edge:near}
Suppose \(0\le g<.23\). Then~\eqref{edge:budget} holds for any
set \(F\) of marked vertices, with \(A\) defined from \(F\) as above.
\end{lemma}

\begin{proof}
A uniform estimate follows by intersecting the rising line
\(x-2\pi/5\) with the cap \(\rho(\pi-x)\) and bounding the other
line by \(\rho\pi/3\). Thus
\begin{equation}\label{edge:fee}
 f(x)\le\max\left\{\frac{3\rho\pi}{5(1+\rho)},\frac{\rho\pi}{3}\right\}
       <.777\qquad(0\le x\le\pi).
\end{equation}
For \(.11\le g<.23\), Lemma~\ref{q:volume} gives
\(v\ge\sqrt{(1-3.4g)/2}\ge.77-1.94g\) by concavity and comparison
at the endpoints. The concave quadratic \((g-\delta)(.77-1.94g)\)
exceeds \(6\mu\cdot.777\) at both endpoints. This proves the claim
in this range since the vertex term is nonnegative.

\emph{Variation of the angles.}
Suppose \(g\le.11\). Use \(p_i,d_i,m,D,B,z\) from
Lemma~\ref{q:volume}, and write \(a_i=p_i-m\), \(S=\sum_i a_i^2\)
to distinguish this sum from the active set \(A\). Thus
\[
 g\ge4.67D+.83S,\qquad B\le9D,\qquad d_i^2\le3(m-2a_i)D.
\]
Since \(\sum_i a_i=0\), we have \(a_i^2\le2S/3<.09\), whence
\(d_i^2\le4.8D\). At the edge \(e\) of squared length
\(x_e=m+a_i+\epsilon d_i\), \(\epsilon=\pm1\), set
\(X_e=-4.5a_i+1.5\epsilon d_i\). Summing over all six edges gives
\begin{equation}\label{edge:variation}
 \sum_e X_e=0,\qquad \sum_e X_e^2=40.5S+4.5B\le48.8g .
\end{equation}
Also \(g\ge1.245a_i^2+(4.67/4.8)d_i^2\). Weighted Cauchy--Schwarz
gives
\[
 X_e^2\le(4.5^2/1.245+1.5^2\cdot4.8/4.67)g\le19g,\qquad
 (a_i+\epsilon d_i)^2\le(1/1.245+4.8/4.67)g\le1.84g .
\]

Put \(u=\sqrt{x_e}>.75\) by~\eqref{edge:support}, and
\(w=\epsilon d_i-D\). If \(j,l\) are the two other pair indices,
substitution in~\eqref{bare:angle} gives
\[
 2\sqrt2\,z\cot\alpha_e
   =u^3-6a_i u+\frac{(a_j-a_l)^2-(d_j+\epsilon d_l)^2}{u}.
\]
Indeed, if the signs on the outgoing edges at one endpoint are
\(\epsilon,\eta,\xi\), then \(\eta\xi=\epsilon\) by the ordering of
the pairs. Thus the product of the two differences in~\eqref{bare:angle}
is \((\eta d_j+\xi d_l)^2-(a_j-a_l)^2\).
Since \(u^2=1+a_i+w\),
\[
 1-4.5a_i+1.5w+w^2-u^3+6a_i u
     =(w-3(u-1))^2+(u-1)^2(5u-3.5)\ge0.
\]
Using \(w^2\le2B+2D^2\), \((a_j-a_l)^2\le2S\) and \(D\le.024\),
we obtain
\[
 2\sqrt2\,z\cot\alpha_e
 \le 1+X_e+(16.5+2D)D+\tfrac83 S
 \le 1+X_e+3.6g\le z+X_e+5.5g .
\]
Here \(z\ge.79\) and \(1-z\le3.4g/(1+z)\le1.9g\) by
Lemma~\ref{q:volume}.

Write \(k=1/\sqrt8\), \(\alpha_0=\pi/2-\arctan k\) and
\(\lambda=8k/(9z)\). The upper bound \(k(1+(X_e+5.5g)/z)\)
on \(\cot\alpha_e\) is at least \(-k\), since \(X_e^2\le19g\le4z^2\).
Since \(1/(1+t^2)\) is at least \(8/9\) on \([-k,k]\) and at most
\(8/9\) on \([k,\infty)\), the tangent at \(k\) majorizes
\(\arctan t\) on \([-k,\infty)\). First increase the argument of the
arctangent to the above upper bound, then apply the tangent. We get
\begin{equation}\label{edge:deficit}
 \Delta_e=\alpha_0-\alpha_e\le\lambda(X_e+5.5g),\qquad
 -\sum_e\Delta_e=\tfrac12(vG-g_0/\sqrt2)\le.354g ,
\end{equation}
where the sum follows from~\eqref{bare:excess} and \(z\le1\).

\emph{The interval \(.0082\le g\le.11\).}
Put \(e_1=.02567<2\pi/5-\alpha_0\),
\(e_2=.18376<\alpha_0-\pi/3\), and \(t_+=\max(t,0)\).
We bound the active sum by including both positive parts on all edges.
For \(\ell\ge\lambda\), \(Y=5.5\ell g\) and \(c>0\), we have
\[
 \sum_e(\lambda X_e+t)_+
 \le M_c(t):=3t+\tfrac32 c+\frac{48.8\ell^2g+6t^2}{4c}
\]
by \(x_+\le(x+c)^2/(4c)\) and~\eqref{edge:variation}. In particular,
we retain the common factor \(\lambda\) on the signed terms until
summing. Using \((-x)_+=x_+-x\) and~\eqref{edge:deficit} gives
\begin{align*}
 \sum_{e\in A} f(\alpha_e)
 &\le \sum_e\bigl((-\Delta_e-e_1)_++\rho(\Delta_e-e_2)_+\bigr)\\
 &\le .354g-6e_1+M_{c_1}(Y+e_1)+\rho M_{c_2}(Y-e_2).
\end{align*}
Denote the last line by \(P(g)\). In each row below, with right
endpoint \(h\), we have \(2v_*^2\le z_*^2\le1-3.4h\) and
\(\ell z_*\ge8k/9\). Thus \(v\ge v_*\) and \(\lambda\le\ell\).
The last column gives a strict lower bound at both endpoints.
It holds throughout the interval by concavity, proving~\eqref{edge:budget}
there since the vertex term is nonnegative.
\[
\begin{array}{@{}crrrrrc@{}}
 \toprule
 \text{interval for }g&z_*&v_*&\ell&c_1&c_2&
 \begin{gathered}\text{lower bound on}\\v_*(g-\delta)-\mu P(g)\end{gathered}\\
 \midrule
 {[.0082,.0150]}&.974&.688&.323&.094&.186&.00027\\
 {[.0150,.0500]}&.911&.644&.346&.135&.192&.00183\\
 {[.0500,.1100]}&.790&.550&.400&.300&.260&.00716\\
 \bottomrule
\end{array}
\]

\emph{The interval \(0\le g\le.0082\).}
Here \(z\ge.9859\), \(v\ge.697\) and \(\lambda\le.319\).
Every edge has \(x_e\ge1-g/4.67-\sqrt{1.84g}>.86\), so the active
edges are precisely those between unmarked vertices. To obtain a
positive gain even at the regular shape, we retain the sign of the
rising line. Put
\[
 d=\frac{\rho(\alpha_0-\pi/3)-(2\pi/5-\alpha_0)}{1+\rho}>.06055 .
\]
Then \(f(\alpha_e)\le\alpha_e-2\pi/5+(1+\rho)(\Delta_e-d)_+\).
Since \(d-5.5\lambda g\ge.04616\), the inequality
\((x-a)_+\le x^2/(4a)\) for \(a>0\) gives
\[
 \mu(1+\rho)\sum_e(\Delta_e-d)_+
 \le\frac{1.7\mu\cdot.319^2\cdot48.8}{4\cdot.04616}g\le.561g .
\]
We also use the following consequence of~\eqref{q:tilt}. For any
vertex \(j\), if \(b'>0\) and \(0<c^5\le1+w/b'\), then
\begin{equation}\label{edge:tilt}
 b'g+wG_j\ge\tfrac58 b'g_0(c^2-1).
\end{equation}
Indeed, take the weight \(1+w/b'\) and parameter \(c\) at \(j\),
and take both equal to one elsewhere.

If \(F\) is empty, all six angles sum to \(2\pi+vG/2\).
After division by \(v\), the right side of~\eqref{edge:budget}
minus the left is therefore at least
\[
 (1-\mu/2-.561/v)g+\mu(2\pi\sqrt2/5-g_0/2)-\delta>0 ,
\]
using \(.697\le v\le1/\sqrt2\) and
\(\mu(2\pi\sqrt2/5-g_0/2)>.002669\).

If \(F=\{j\}\), the three angles at \(j\) sum to \(\pi+\Omega_j\).
Thus the three active angles sum to \(\pi+vG/2-\Omega_j\).
Equation~\eqref{edge:tilt} with \(b'=.125\), \(w=\gamma+\mu\),
\(c=1.02219\) gives \(.125g+(\gamma+\mu)G_j\ge.01093\).
The corresponding difference after division by \(v\) is at least
\[
 (1-\mu/2-.125-.561/v)g+.01093+\mu(\pi\sqrt2/5-g_0/2)-\delta>0 ,
\]
since \(v\ge.697\) and the constant term exceeds \(.000053\).

Finally suppose \(|F|\ge2\). Applying~\eqref{edge:tilt} at two marked
vertices with \(b'=.1\), \(w=\gamma\), \(c=1.00446\) gives
\(.2g+\gamma\sum_{j\in F}G_j\ge.00348\).
There is at most one active edge. By~\eqref{edge:deficit} and
\(\sum_eX_e=0\), summing the other five deficits yields
\(-\Delta_e\le-\lambda X_e+(5\cdot5.5\lambda+.354)g\).
Both lines in the inner maximum are negative at \(\alpha_0\)
and have slopes of absolute value at most one. Hence
\(f(\alpha_e)\le|\Delta_e|\le1.4\sqrt g+11g\), since
\(\lambda\sqrt{19}\le1.4\). The remaining inequality
\[
 .697(.8g+.00348-\delta)-\mu(1.4\sqrt g+11g)>0
\]
follows by completing the square in \(\sqrt g\), with minimum
greater than \(.000397\). This proves~\eqref{edge:budget}.
\end{proof}

The file \texttt{audit/edge/arithmetic.py} gives independent rational
checks of the tangent coefficients and the numerical inequalities.

%% file: parts/edge-far.tex
\subsection{Large excess and the active edges}

\begin{lemma}\label{edge:far}
If \(g\ge .23\), then \eqref{edge:budget} holds.
\end{lemma}

\begin{proof}
We first bound the charge at an edge by the solid angles at its
endpoints. For \(0\le t\le\pi\) we have
\begin{equation}\label{edge:sine}
                         f(t)\le 1.04\sin t .
\end{equation}
Indeed, on \([0,.44]\) use \(f(t)\le t\) and
\(\sin t\ge t-t^3/6\). On \([.44,1]\) the rising line
\(t-2\pi/5\) is negative and the other line is bounded above by
\(\rho(\pi/3-.44)<1.04(.44-.44^3/6)\). On \([1,\pi-1]\) use
\(f(t)\le .777\) from \eqref{edge:fee} and \(\sin t\ge\sin 1\ge5/6\).
Finally, on \([\pi-1,\pi]\) apply the cubic bound to \(\pi-t\)
and use \(f(t)\le\rho(\pi-t)\).

Fix \(ij\in A\) and write \(k,l\) for the remaining vertices.
Translate \(i\) to the origin. The three unit vectors along the
edges from \(i\), together with the origin, span a tetrahedron
inside the intersection of the tangent cone with the unit ball.
This intersection has volume \(\Omega_i/3\). Comparing volumes and
expanding the determinant along \(ij\), we obtain
\begin{equation}\label{edge:cone}
 \Omega_i\ \ge\ \frac{v}{2\sqrt{x_{ij}x_{ik}x_{il}}}
 =\tfrac12\sin\angle jik\,\sin\angle jil\,\sin\alpha_{ij}
 \ \ge\ \frac{\sqrt{x_{jk}x_{jl}}}{3}\sin\alpha_{ij}.
\end{equation}
For the last inequality, the circumcircle of each face is a plane
section of the circumsphere, so its radius in normalized units is at
most \(\sqrt{3/8}\).
The sine rule in \(ijk\) gives \(\sin\angle jik\ge\sqrt{2x_{jk}/3}\),
and similarly in \(ijl\).

Let \(n_i\) be the degree of \(i\) in the graph of active edges of
this tetrahedron. Suppose \(a>0\) bounds from below the squared
length of every edge with at least one unmarked endpoint.
Of \(jk,jl\), precisely \(n_j-1\) are active. Thus
\(x_{jk}x_{jl}\ge a^{3-n_j}(.86)^{n_j-1}\).
Choose \(\Phi\) such that
\[
 \Phi\ \ge\ \frac32\max\left\{\frac1a,\,
                    \frac2{\sqrt{.86a}},\,\frac3{.86}\right\}.
\]
These three terms correspond to degrees \(1,2,3\).
By \eqref{edge:cone} and its counterpart at \(j\),
\[
 \sin\alpha_{ij}
 \le 2\Phi\min\left\{\frac{\Omega_i}{n_j},\frac{\Omega_j}{n_i}\right\}
 \le 2\Phi\sqrt{\frac{\Omega_i\Omega_j}{n_i n_j}}
 \le \Phi\left(\frac{\Omega_i}{n_i}+\frac{\Omega_j}{n_j}\right).
\]
On summing over \(A\), each vertex with \(n_i>0\) contributes
\(\Omega_i/n_i\) exactly \(n_i\) times inside the parentheses.
All such vertices are unmarked. Hence, with \(c=1.04\mu\Phi\),
\eqref{edge:sine} gives
\[
 \mu\sum_{e\in A} f(\alpha_e)
 \le c\sum_{i\notin F}\Omega_i
 = c\left((g_0+g)v-\sum_{i\in F}\Omega_i\right).
\]

If \(.23\le g<.56\), \eqref{edge:support} permits \(a=.375\).
If \(g\ge .56\), take
\(a=.13\) by the marking rule. The respective choices
\(\Phi=5.30,11.55\) give \(c=.067522,.147147\).
In both cases \(c\ge .069-\gamma\) and \(c(g_0+g)\le g-\delta\).
Indeed, \(g-\delta-c(g_0+g)\) increases with \(g\) and at the two
left endpoints exceeds \(.0012\) and \(.016\), respectively, using
\(g_0<3.118543\). This proves \eqref{edge:budget}.
\end{proof}

%% file: parts/edge-star.tex
\subsection{A spherical cap and the deduction for close neighbours}

\begin{proof}[Proof of Theorem~\ref{edge:thm}]
By~\eqref{bare:regular}, \(g_T\ge0\), so Lemmas~\ref{edge:near}
and~\ref{edge:far} establish~\eqref{edge:budget} for every tetrahedron.
In the admissible periodic covering, fix a marked site \(p\) and
a witness \(q\) at physical distance \(0<d<r\).
Write \(u=(q-p)/d\), \(t=r-d\), and \(z_T=o_T-p\) for each incident
tetrahedron. Its empty circumball gives
\[
       |z_T|\le1,\qquad u\cdot z_T\le d/2<.2944-t/2 .
\]
If \(g_T<.23\), every edge has \(x_e>.5727\)
by~\eqref{edge:support} and \(g_0<3.118542280178\). For each edge
vector \(w\) from \(p\), equidistance from the circumcentre gives
\[
 \frac{w\cdot z_T}{|w|}=\frac{|w|}{2}>
          \sqrt{2\cdot .5727/3}>.61789 .
\]
Each \(\xi\in C_{T,p}\) is a nonnegative combination of the three
edge vectors. The triangle inequality therefore gives
\(\xi\cdot z_T>.61789\).

On the other hand, for any unit vector \(\xi\) in the cap
\(\xi\cdot u\ge14/15-3t/16\),
\[
 |\xi-.823u|^2
 \le 1+.823^2-2\cdot .823(14/15-3t/16)
 < (.37559+.4115t)^2 ,
\]
by comparison of coefficients. By Cauchy--Schwarz,
\[
 \xi\cdot z_T<.37559+.4115t+.823(.2944-t/2)
            =.6178812 .
\]
Thus the spherical triangles \(C_{T,p}\) with \(g_T\ge.23\) cover
the cap. Since \(0<t<r<1\), its defining threshold lies in \((0,1)\).
Its area is \(4\pi(1/30+3t/32)\) by the cap formula in the proof of
Lemma~\ref{red:cap}.
By subadditivity and~\eqref{red:stars},
\begin{align*}
 \sum_{T\ni p}(\gamma-.069\,\mathbf 1_{\{g_T\ge.23\}})\Omega_{T,p}
   &\le 4\pi\bigl(\gamma-.069(1/30+3t/32)\bigr)
    =-4\pi\beta(d),\\
 \beta(d)&=\frac1{20000}+.00646875(r-d).
\end{align*}

\emph{Summation and passage to the cube.}
Choose one witness per marked site orbit and translate this choice
with the site. Let \(N\) be the number of site orbits and
\(\mathcal M\) the set of marked orbits. Sum~\eqref{edge:budget}
over tetrahedron orbits and regroup the marked incidences by site.
Using \(\sum_T G_Tv_T=4\pi N\) and
\(\sum_T v_T=6P^3/b^3\) as in Lemma~\ref{red:budget}, we obtain
\[
 \Theta_{\rm e}P^3+\frac{\mu E}{3}
 \ \le\ \frac{4\pi}{3}
         \left(N-\sum_{p\in\mathcal M}\beta(d_p)\right).
\]

Now let \(N\) labelled balls cover the cube of side \(H\). Take any
subset \(J\) of the \(C\) qualifying labels. For each \(i\in J\)
choose another label at distance \(d_i\le r\).
Apply Lemmas~\ref{red:periodization} and~\ref{red:generic} with
\(mH>20\), restricting each move after contraction to less than
\((1-c)/4\). The genericity argument applies in these smaller open
balls, giving \(m^3N\) site orbits of period \(P=cmH\).
Each chosen pair occurs in all \(m^3\) copies, with distinct
labels even when \(d_i=0\). Its new distance is less than
\(cd_i+(1-c)/2<r\), since \(r>1/2\). Thus each selected label
is marked in every copy. Use these witnesses in the preceding
inequality, discard the other deductions and the nonnegative term
\(\mu E/3\), and divide by \(m^3\). Since \(\beta\) is decreasing, this gives
\begin{equation}\label{edge:move}
 \Theta_{\rm e} c^3H^3
 \le \frac{4\pi}{3}\left(N-\sum_{i\in J}
                 \beta\bigl(cd_i+(1-c)/2\bigr)\right).
\end{equation}
Let \(c\) tend to one through admissible values. Taking all \(C\)
labels and using \(\beta(d_i)\ge1/20000\) proves~\eqref{edge:finite}.
The stated decimal bound follows from \(g_0>3.118542280176\)
and \(b^3=8b/3\) with \(b<1.6329931618555\).

For a window of side \(L>2\) with finite count, retain just the
labels in the window. By the proof of Proposition~\ref{red:reduction}
their balls cover the concentric open cube of side \(L-2\) and hence,
by closedness of the finite union, its closure. Apply~\eqref{edge:finite}
to this list. In computing \(C\) we use only pairs with both labels
retained. For infinite counts set the corrected count
equal to \(+\infty\). After division by \(L^3\) the lower bound
\(\Theta_{\rm e}(1-2/L)^3\) is uniform over all positions, orientations
and open, half-open or closed boundary conventions. It tends to
\(\Theta_{\rm e}\), as required.
\end{proof}

\begin{corollary}\label{edge:weighted}
In~\eqref{edge:finite} one may replace \(C/20000\) by
\[
 \sum_{i\in J}
       \left(\frac1{20000}+.00646875(r-d_i)\right),
\]
where \(J\) is any subset of the qualifying labels and each
\(i\in J\) uses one other label at distance \(d_i\le r\).
Several labels may use the same witness. For the window version
both labels in each pair must lie in the window. For balls of
any common radius, measure distances in units of that radius.
\end{corollary}
\begin{proof}
Keep the individual terms in the limit in~\eqref{edge:move} and
apply the same restriction to the window.
\end{proof}

The deduction per label is at most \(\beta(0)\). Using \(r<.588785\),
\(b>1.6329931618554\) and \(g_0<3.118542280178\) gives
\[
             \frac{\Theta_{\rm e}}{1-\beta(0)}<1.439057<\Theta_* .
\]
Thus the numerical inequality of Corollary~\ref{edge:weighted}
already follows from Theorem~\ref{main:theorem}. The proof here avoids
subdivision of the shape domain.

%% file: parts/mixed.tex
\section{Tetrahedra with marked vertices}\label{mix:section}

As in Section~\ref{tr:section}, a tetrahedron is \emph{mixed} if at
least one vertex is marked \(B\). This includes the case of four
\(B\) vertices. Write \(X\) and \(Y\) for the cases of exactly one
and exactly two, respectively. We first bound \(U_T/v\) before any
wedge charges are subtracted. We then account for the charges in
the mixed cases omitted from the search in Appendix~\ref{loc:section}.
Throughout this appendix lengths are divided by \(b\).

\begin{proposition}\label{mix:main}
For a mixed tetrahedron \(T\) put \(D_T=U_T/v-g_B\). Then
\begin{enumerate}
\item \(D_T>-.01930\). For \(X\) with no \(A\) face, \(D_T>.030\).
\item With at least two \(B\) vertices, \(D_T>.005\). If in addition
there is at most one short edge, \(D_T>.006\). In particular the
latter bound holds throughout \(Y\).
\item Suppose either that at least three vertices are marked \(B\)
or that \(T\) is of type \(Y\) and satisfies at least one of
\(s_{BB}<1/1024\), \(s_{GG}\notin[24/32,42/32]\). Then
\begin{equation}\label{mix:priced}
 U_T-g_B v\ \ge\ \sum_{e\subset T}p_{T,e}.
\end{equation}
Here \(s_{BB}\) and \(s_{GG}\) are the squared edge lengths of the
unique \(BB\) and \(GG\) edges in \(Y\), respectively.
\end{enumerate}
The first two assertions hold even for \(.47\le S\le .50\) and
\(q\ge .459\), with the other conditions defining \(A\) unchanged.
The third uses \(S=.49,\ q=.479\) and holds for every grade
\(K\in\{4,5,6\}\) on the possible \(GG\) edge and every choice of
multipliers \(0\le\kappa_j\le1\) at the length nodes in \eqref{ring:price}.
\end{proposition}

A tetrahedron with no \(A\) face can still have an active edge due to a
face elsewhere around that edge. We retain the corresponding \(II\)
charges. If a mixed tetrahedron has no active edge, it has no \(A\)
face, so the first two bounds give \(D_T>.005\).

\subsection{Angular control of nearest-neighbour charges}

We extend the expression for
\(\lambda\) in \eqref{red:rates} to \(0<s\le1/2\). It is nondecreasing,
as follows by differentiation before taking the positive part.
An arrow \(P\to Q\) in the estimates below requires
\(|PQ|\le |PX|\) at both other vertices \(X\). Write \(\alpha\)
for the dihedral angle at \(PQ\) and put
\[
 z=\sqrt{\frac{2s}{9-6s}},\quad \theta=\arccos z,\quad
 a(s)=\frac{\lambda(s)\theta}
 {\arctan\!\big(z\sqrt{1-z^2}/(1+z^2)\big)},\quad s=|PQ|^2 .
\]
Angles in this subsection are in radians.

\begin{lemma}\label{mix:arrows}
Suppose the circumradius is at most \(\sqrt{3/8}\) and every
arrow has squared edge length at most \(1/2\).
\begin{enumerate}
\item For \(P\to Q\),
\[
 \lambda(s)\alpha
 \ \le\ \frac{\lambda(s)}{1-\sqrt{1-2s/3}}\,\Omega_Q.
\]
If \(|QX|\le |PQ|\) at one of the other vertices, the multiplier
can be replaced by \(.669\). If this holds at both, one can use
\(a(s)\le .499\). In each case the condition on \(X\) can be
weakened to \(\angle PQX\ge\pi/3\).
\item For \(P\leftrightarrow Q\),
\[
  2\lambda(s)\alpha\le a(s)(\Omega_P+\Omega_Q),
  \qquad a(s)\le .499.
\]
\item If \(P\to Q,\ R\to Q\) and the remaining vertex \(Z\) has
\(|QZ|\le\min(|QP|,|QR|)\), the two incoming charges together
are at most \(.677\,\Omega_Q\).
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(d=\sqrt s\), \(O\) be the circumcentre, \(M\) the midpoint of
\(PQ\), and \(n_i\) the unit radial directions from the axis \(PQ\)
to the other vertices \(X_1,X_2\). Set \(r_i=\operatorname{dist}(X_i,PQ)\),
where \(PQ\) in this distance is the line. Put
\(Q_i=\angle PQX_i\), \(\psi_i=\angle PX_iQ\). Equidistance gives
\begin{equation}\label{mix:project}
 (O-M)\cdot n_i=\frac{|PX_i|^2+|QX_i|^2-s}{4r_i}
                =\frac d2\cot\psi_i>0.
\end{equation}
Here \(\psi_i\le Q_i\) by nearestness. Thus the angles \(u_i\)
between the \(n_i\) and \(O-M\) lie in \([0,\pi/2)\) with
\(u_1+u_2\ge\alpha\). Write
\[
 h=\sqrt{(3/2-s)/s},\qquad P_0(x)=\sqrt{1+x^2}+x .
\]
Then \(\cot(Q_i/2)=P_0(\cot Q_i)\le P_0(h\cos u_i)\).
If \(|QX_i|\le d\), the cosine rule gives
\(\cos Q_i\le |QX_i|/(2d)\le1/2\). In this case put
\(\theta_i=\theta\), since \(h\cos\theta=1/\sqrt3\).
The same choice works whenever \(Q_i\ge\pi/3\).
In the remaining cases put \(\theta_i=0\). We may assume \(\theta_1\ge\theta_2\).

The solid-angle identity \eqref{bare:solid} with \(QP\) as the polar axis gives
\[
 \Omega_Q=2\arg\big(\cot(Q_1/2)\cot(Q_2/2)+e^{\mathrm i\alpha}\big).
\]
Indeed, divide the real and imaginary coordinates of the half-angle
formula by \(\sin Q_1\sin Q_2\). The real coordinate before division
is \((1+\cos Q_1)(1+\cos Q_2)+\sin Q_1\sin Q_2\cos\alpha\).
The argument decreases with the real coordinate. The logarithm of
the cotangent product is bounded above by the sum of
\(f(\max(u_i,\theta_i))\), where
\[
 f(u)=\log P_0(h\cos u),\qquad
 f''(u)=\frac{-h(1+h^2)\cos u}{(1+h^2\cos^2 u)^{3/2}} .
\]
Since \(f\) is decreasing and concave on \([0,\pi/2]\), take the
smallest allowable sum \(\max(\alpha,\theta_1+\theta_2)\) of its two
arguments and make them as equal as the lower constraints permit.
Writing \(P(u)=P_0(h\cos u)\), we obtain
\(\Omega_Q\ge 2\arg(E+e^{\mathrm i\alpha})\), where
\[
 E=\begin{cases}
 P(\theta_1)P(\theta_2),&\alpha\le\theta_1+\theta_2,\\
 P(\theta_1)P(\alpha-\theta_1),&
               \theta_1+\theta_2\le\alpha\le2\theta_1,\\
 P(\alpha/2)^2,&2\theta_1\le\alpha.
 \end{cases}
\]
On the first interval the argument is concave in \(\alpha\), its
second derivative being
\(E(1-E^2)\sin\alpha/(1+2E\cos\alpha+E^2)^2\).
Its ratio to \(\alpha\) decreases. On the last interval twice the
argument equals
\[
 \alpha-2\arcsin\big(\sqrt{1-2s/3}\,\sin(\alpha/2)\big).
\]
Indeed for \(x=\alpha/2,\ k=P(x)\) use
\(k^2+e^{2\mathrm ix}=2k\cos x\,(h+e^{\mathrm ix}/k)\) and
\(h\cos x+1/k=\sqrt{1+h^2\cos^2 x}\).
The ratio now increases because
\(x\mapsto\arcsin(c\sin x)\) is concave for \(0<c<1\) on
\([0,\pi/2]\). With both constraints omitted the limit at zero is
\(1-\sqrt{1-2s/3}\). With both constraints imposed it suffices to
take \(\alpha=2\theta\), giving \(a(s)\). With one constraint
it suffices to take \(\theta\le\alpha\le2\theta\).

We give the two scalar checks explicitly. Put
\(y=\cos(\alpha-\theta)\), \(J(x)=\sqrt{1-x^2}\), and
\[
\begin{aligned}
 L(z)&=.32\,\frac{\sqrt2\,z+1/\sqrt3}{\sqrt{1+3z^2}}-.194,
 & A&=\arccos z+\arccos y,\\
 P_1&=z\big(zJ(y)+yJ(z)\big),\\
 W_1&=y+\sqrt{3z^2+y^2}+z\big(zy-J(z)J(y)\big).
\end{aligned}
\]
Here \(\lambda(s)=\max(0,L(z))\) and
\(W_1+\mathrm iP_1=z(E+e^{\mathrm i\alpha})\) on the middle interval.
Both coordinates are positive. The derivative
\(.32(\sqrt2-\sqrt3 z)/(1+3z^2)^{3/2}\) is positive for
\(0\le z\le .42\), and \(L(1/50)<0\).
Since \(z\le1/\sqrt6<.41\), it suffices to verify
\begin{equation}\label{mix:scalar}
 \max(0,L(z))A<2c\arctan(P_1/W_1),
 \qquad 1/50\le z\le .41,\quad z\le y\le1 .
\end{equation}
Use \(c=.669\) on this whole domain and \(c=.499\) on the
diagonal \(y=z\). The procedure
\texttt{envelope} in \texttt{mixed.cpp} bisects the longer interval,
intersects the coordinate ranges with \(z\le y\), and checks
\eqref{mix:scalar} by comparing an upper bound on the left with
the lower bound from \(P_1^{\rm lo}/W_1^{\rm hi}\) on the right.
The diagonal search uses a single interval. The two checks take
\(672\,495\) and \(2\,699\) nodes, respectively, with the rounding rules
below. This proves the first assertion.

An independent proof in Lean changes variables to
\(t=z\tan(\alpha-\theta)\), so \(0\le t\le J(z)\). Then
\[
 A=\arccos z+\arctan(t/z),\qquad
 \frac{P_1}{W_1}
 =z\,\frac{J(z)+t}{1+z^2+\sqrt{1+3(z^2+t^2)}-J(z)t}.
\]
The quotient following \(z\) is increasing in \(t\) up to \(t=1\).
Bounding \(L(z)/z\) on each interval avoids the common small factor
on the two sides of \eqref{mix:scalar}. The proof uses
\(\arctan u\ge u/(1+u^2/3)\) for \(u\ge0\) and, after subtracting
\(\pi/4\) from \(\arctan(t/z)\), the upper bound
\(\arctan w\le w-w^3/3+w^5/5+w^6/12\) at \(w=(t-z)/(t+z)\).
The error in the latter bound has derivative
\(w^5(1+w)^2/(2(1+w^2))\).
The Lean kernel checks integer comparisons on two subdivision trees
with \(21\,431\) nodes on the rectangle \([.02,.41]\times[0,1]\)
and \(353\) nodes for the diagonal. The real inequalities are
\texttt{scalar\_middle} and \texttt{scalar\_diagonal}
in \texttt{MixedBoxes.lean}.

For mutual arrows let \(u,v_1\) be the products of half-angle tangents
at \(P,Q\), respectively, in the two faces through \(PQ\). In each face
the product at its two ends is
\[
 \frac{|PX_i|+|QX_i|-d}{|PX_i|+|QX_i|+d}\ \ge\ \frac13 ,
\]
by the triangle half-angle formula. Thus \(uv_1\ge1/9\).
Write \(f_1(x)=\arg(1+xe^{\mathrm i\alpha})\), increasing in \(x>0\).
For \(uv_1\ge1\),
\(f_1(u)+f_1(v_1)\ge f_1(u)+f_1(1/u)=\alpha\).
For \(uv_1<1\) the product
\[
 e^{-\mathrm i\alpha}(1+ue^{\mathrm i\alpha})
                     (1+v_1e^{\mathrm i\alpha})
\]
has fixed negative imaginary part at fixed \(uv_1\), and its real
part is minimized at \(u=v_1\). Its argument is
\(f_1(u)+f_1(v_1)-\alpha\in(-\pi,\pi)\).
Hence in both cases \(\Omega_P+\Omega_Q\ge 4 f_1(1/3)\).
In both faces \(PQ\) is a shortest side, so \(\psi_i\le\pi/3\).
By \eqref{mix:project}, \(\cos u_i\ge z\), giving
\(\alpha\le2\theta\). Apply the first-interval ratio bound with
\(E=3\) at \(2\theta\). This proves the second assertion.

For the two incoming arrows, consider the spherical triangle of
the three directions from \(Q\). Each pair has separation at least
\(\pi/3\) by nearestness and the hypothesis on \(|QZ|\). Write
\(\alpha\ge\beta\) for the spherical angles in the directions of
the two sources, and \(\zeta\) for the third.
Thus \(\Omega_Q=\alpha+\beta+\zeta-\pi\) and
\(\Omega_Q\ge F(\alpha)\) for the concave function
\(F(t)=2\arg(3+e^{\mathrm it})\). Put
\(M_1=F(2\pi/3)=2\arctan(\sqrt3/5)\) and \(l=\lambda(1/2)\).
The scalar checks in \texttt{arrows} give
\[
 M_1>\pi/5,\quad l<.1077,\quad
 4\pi l/(3M_1)<.677,\quad .499+1.6l<.677 .
\]
For an independent check, the alternating series for sine gives
\[
 \sin(1/3)\le 1/3-1/162+1/29160<.3273
 <\sqrt{3/28}=\sin(M_1/2).
\]
Thus \(M_1>2/3\), and \(2\pi l<.677\) already follows from
\(\pi<22/7\).
If \(\alpha\le2\pi/3\), the chord of \(F\) from zero gives the claim
since the charges are at most \(2l\alpha\).
If the separation of \(QP,QR\) exceeds \(2\pi/3\), the half-angle
tangent product for the larger angle is at least one, so
\(\Omega_Q\ge\alpha\).

Otherwise suppose \(\alpha>2\pi/3\) and the separation of \(QP,QR\)
lies in \([\pi/3,2\pi/3]\). The spherical sine rule yields
\(\sin\zeta\ge(\sqrt3/2)\sin\beta\), hence
\(\zeta\ge(2/3)\min(\beta,\pi-\beta)\) by the concavity used above.
For \(\beta\ge\pi/2\) this gives \(\Omega_Q\ge\pi/2\), and
\(2\pi l<.677\pi/2\). For \(\beta<\pi/2\), the chord of \(F\)
ending at \(\pi\) gives
\(\Omega_Q\ge(3/5)(\pi-\alpha)\). Consequently
\[
 \beta\le(3/5)(\Omega_Q+\pi-\alpha)\le1.6\,\Omega_Q .
\]
Both face angles at \(Q\) adjoining the larger angle are at least
\(\pi/3\), the only angle condition used for the multiplier \(.499\).
Applying it to \(\alpha\) and bounding the other charge by \(l\beta\)
finishes the proof.
\end{proof}

\begin{lemma}\label{mix:direct}
Under the hypotheses of Lemma~\ref{mix:arrows}, consider an arrow
\(P\to Q\). Put \(x_i=|PX_i|^2,\ y_i=|QX_i|^2\),
\(T_i=x_i+y_i-s,\ \rho=\sqrt{3/8-s/4}\). Then
\[
 \frac{\lambda(s)\alpha}{v}\le
 \frac{4\pi\lambda(s)\rho}{\sqrt{s}(T_1r_2+T_2r_1)} ,
 \qquad r_i^2=x_i-\frac{(s+x_i-y_i)^2}{4s}\ge\frac{2x_iy_i}3 .
\]
\end{lemma}
\begin{proof}
Add \eqref{mix:project} for both wings and use
\(|n_1+n_2|=2\cos(\alpha/2)\), \(|O-M|\le\rho\).
Now \(v=\sqrt{s}\,r_1r_2\sin\alpha\) and
\(\alpha\le\pi\sin(\alpha/2)\).
The radial bound follows from the face circumradius squared
\(x_iy_i/(4r_i^2)\le3/8\).
In applying it one may take the larger of this lower bound for
\(r_i^2\) and the minimum of its formula over the eight corners,
by concavity of the affine term minus a quadratic-over-linear term.
Also \(T_i\ge y_i\), and \(T_i\ge x_i\) in the mutual case.
\end{proof}

\subsection{Reduction to nine boxes}\label{mix:boxes}

At every vertex incident to a short edge in \(T\), supply an arrow
on the first such edge in the common order of Lemma~\ref{red:arrows}
if none is registered. This can only decrease \(U_T\). A vertex
with no short edge in \(T\) can still be \(B\) because of an external
neighbour. Both labels must then be allowed unless specified.

In \(X\) put the \(B\) vertex at \(3\) and order
\(s_{01}\le s_{02}\le s_{12}\). There are no short edges.
Use this domain twice, once in full and once with \(012\) required
to be \(I\). In the second search a box is discarded if all three
squared edge lengths lie in \([24/32,42/32]\) and the longest-side
term in \eqref{face:clearance} is certainly less than \(.459\).
For \(x=s_{01},y=s_{02},z=s_{12}\), use lower endpoints for \(x,y\)
and the upper endpoint for \(z\). Indeed \((x+y-z)/\sqrt{xy}\)
is increasing in \(x,y\) on this cube, since \(x-y+z,y-x+z>0\).
This gives an upper bound on \(H\).

With at least two \(B\) vertices and no short edge (mode \(-1\)),
put two \(B\)'s at \(0,1\). Otherwise let \(01\) be the first short
edge. It is mutual. Label the ends of the two opposite edges so that
\(02\) is first among \(02,03,12,13\). In mode \(-1\) we may likewise
make \(02\) first among these four. If \(01\) is the only short edge
we have mode \(0\). If \(23\) is short and precedes \(02\), it is
mutual and we have mode \(1\). In every other case \(02\) is short
and precedes \(23\), giving \(2\to0\). At \(3\) there is either no
short edge or an arrow to \(2,0,1\), in modes \(2,3,4,5\) respectively.
These implications use one order on unordered edges, including ties.
The verifier uses weak inequalities for each comparison and in
modes \(3,4,5\) requires the selected edge at \(3\) to be no longer
than the other two there. Every extra single arrow has at its target
another incident edge at most as long. In mode \(4\) the two extra
arrows into \(0\) share the shorter or equal edge \(01\).

Table~\ref{mix:table} gives the strict lower bounds on \(D_T\),
the numbers of nodes visited and the maximum depths. The nine
trees have \(9\,982\,179\) nodes in total. In modes \(0\) through
\(5\) the arrows shown are in addition to \(0\leftrightarrow1\).
All endpoints of arrows are \(B\). The vertices whose labels remain
open are \(2,3\) in modes \(-1,0\) and \(3\) in mode \(2\).
\par\medskip
\noindent\begin{minipage}{\linewidth}
\makeatletter\def\@captype{table}\makeatother
\caption{Unpriced bounds for the mixed cases}\label{mix:table}
\smallskip
\centering
\begin{tabular}{clrrr}
\toprule
Case & Extra condition or arrows & Bound & Nodes & Depth\\
\midrule
\(X\)& all & \(-.01930\) & 17\,301 & 42\\
\(X\)& \(012\) is \(I\) & \(.030\) & 24\,757 & 39\\
\(-1\)& no short edge & \(.020\) & 29\,761 & 27\\
\(0\)& only \(01\) short & \(.006\) & 1\,987\,857 & 49\\
\(1\)& \(2\leftrightarrow3\) & \(.005\) & 1\,591\,711 & 51\\
\(2\)& \(2\to0\) & \(.020\) & 797\,795 & 29\\
\(3\)& \(2\to0,\ 3\to2\) & \(.020\) & 801\,103 & 36\\
\(4\)& \(2\to0,\ 3\to0\) & \(.020\) & 3\,235\,263 & 39\\
\(5\)& \(2\to0,\ 3\to1\) & \(.020\) & 1\,496\,631 & 36\\
\bottomrule
\end{tabular}
\end{minipage}\par\medskip

The default root range is \([1/1024,3/2]\). For a prescribed short
edge the upper endpoint is \(1/2\). For a prescribed nonshort edge
the lower endpoint is \(.47\) rounded down to the grid.

The prescribed nonshort edges are all six in \(X\) and mode \(-1\), all
except \(01\) in mode \(0\), and all three at \(3\) in mode \(2\).
The overlap of the ranges is intentional. An edge incident to a
\(G\) vertex can have squared edge length below \(1/2\). An
unlisted edge, such as a cross-edge in mode \(1\), can also be
short. We leave such coordinates unrestricted apart from the order
comparisons. The estimates for the selected arrows use only the
comparisons at their sources and the stated length bounds. A tie
may put one tetrahedron in several boxes, which is harmless for a
lower bound.

\subsection{Bounds on a box}

We describe how each row is certified. In addition to
\eqref{red:range}, use the necessary conditions
\begin{align}
 \mathcal P(s)&=\sum_{i<j}w_iw_j s_{ij}
          -\frac38\Big(\sum_i w_i\Big)^2\le0,\label{mix:plane}\\
 4xy-(x+y-z)^2&\ge 8xyz/3\label{mix:face}
\end{align}
for arbitrary real weights and every face of squared edge lengths \(x,y,z\).
For \eqref{mix:plane}, expand the weighted squared differences about
the circumcentre. The resulting expression is
\((R^2-3/8)(\sum_iw_i)^2-|\sum_iw_iX_i|^2\) for the four radius
vectors \(X_i\) of length \(R\). Equation \eqref{mix:face} uses
the circumradius bound for the face. The weights, rounded to
multiples of \(2^{-13}\), are suggested by the adjugate formula for
the circumcentre at the midpoint of the box. Any choices work.
If the minimum of \(\mathcal P\) is positive, discard the box.
Otherwise, given a lower bound \(m\le0\) for this minimum and a
nonzero coefficient \(c_i\), any feasible value of coordinate \(i\)
is within \(-m/|c_i|\) of its minimizing endpoint. Round the retained width upward so that
real endpoints are enclosed. The verifier also propagates the ordering constraints
and ordinary triangle inequalities.

Index the squared edge lengths \(s_i\) in the order
\(01,23,02,13,03,12\), and write \(\bar i\) for the index of the
opposite edge. For \(i=PQ\) use the notation of
Lemma~\ref{mix:direct} and set
\[
 N_i=\tfrac12\big\{s_i(x_1+y_1+x_2+y_2-s_i-2s_{\bar i})
                       -(x_1-y_1)(x_2-y_2)\big\}.
\]
By \eqref{bare:angle} the dihedral angle and the Gram determinant
\(D=v^2\) satisfy
\[
 \alpha_i=\arg(N_i+2\mathrm i\sqrt{s_i}\,v),\qquad
 \partial_iD=N_{\bar i}/2,\qquad \partial_{ii}D=-s_{\bar i}/2 .
\]
For the first identity project onto the normal plane of \(PQ\).
The resulting dot product and unsigned area are
\(N_i/(2s_i)\) and \(v/\sqrt{s_i}\). For the derivatives expand the
determinant with diagonal \(s_{0j}\) and off-diagonal entries
\((s_{0j}+s_{0k}-s_{jk})/2\).
The function \(N_i\) is separately affine except for the term
\(-s_i^2/2\). Corner extrema enclose it after adding the squared
width in \(s_i\) divided by eight to the upper extreme. The derivative
bounds give a range of \(D\) from its midpoint value. Separate
concavity permits a lower bound from all 64 corners. Discard when
the upper bound on \(D\) is nonpositive.

For an arrow we can combine Lemma~\ref{mix:direct} with an upper bound
on \(\alpha_i/v\). Use the lower bound on \(N_i\) in the argument,
then the upper bound on \(\sqrt{s_i}\) for nonnegative \(N_i\)
and the lower one otherwise. For fixed real \(x\) and \(y>0\),
\(\arg(x+\mathrm iyv)/v\) is decreasing in \(v>0\), by
\(\arctan t\ge t/(1+t^2)\) for \(t\ge0\) if \(x>0\), and directly
if \(x\le0\). Thus a positive lower bound on \(v\) suffices.
If \(x>0\) we can also use \(y/x\). In all upper estimates use
the right endpoint for \(\lambda\). In \(a(s)\) the factor multiplying
\(\lambda\) is decreasing, since \(z\) increases and
\(z\sqrt{1-z^2}/(1+z^2)\) increases for \(z^2\le1/6\).

Write \(G_j=\Omega_j/v\), \(G=\sum_j G_j\).
We record which of the general estimates from
Lemmas~\ref{loc:cone} and~\ref{loc:clip} the independent mixed
calculation uses. These lemmas concern angular integrals alone and
are independent of the arrow estimates. At a vertex \(j\) write
\(V_i\) for the three outgoing vectors. With \(Z_j\) the real
coordinate in the solid-angle formula, we take the largest available
lower bound \(\ell_j\) from
\begin{equation}\label{mix:prod}
 G_j=\frac2v\arg(Z_j+\mathrm iv),\quad
 G_j\ge\frac1{2(\operatorname{avg}_\Delta Q)^{3/2}},\quad
 G_j\ge\frac1{2\prod_i |V_i|}.
\end{equation}
Here \(Q=|\sum_i t_i V_i|^2\) on the barycentric triangle \(\Delta\),
with average \((4\sum_{i\ni j}s_i-\sum_{i\not\ni j}s_i)/12\).
Use upper bounds on \(Z_j,v\) in the first formula. In the second,
a nonpositive upper bound on the average excludes the box.

Set \(D_0=\sum_j\ell_j\). For a joint bound
\(D_0\le L_0\le G\), take the best of \(D_0\), the symmetric bound
\[
   4\sqrt2\,(3\arccos(1/3)-\pi)
       \left(\frac{\sum_i s_i}{6}\right)^{-3/2}
\]
and, where used, a tangent lower bound. In \(X\) also take a tangent
of \(G+\gamma G_3\). Start at the midpoint of the box and move
towards the point with all squared edge lengths equal to one until
the three leading principal minors are verified positive and \(D\ge1/1024\).
Enclose the gradient
as in Lemma~\ref{loc:cone} and evaluate the affine form on displacements
from this point. Add a nonnegative multiple of \(\mathcal P\) from
\eqref{mix:plane} before minimizing. The checker tries zero and
multipliers that nearly cancel a slope. Every such choice is valid.

To enclose \(A_j\) use the ordinary clipping of Lemma~\ref{loc:clip}
with denominator \(3\cdot2^{14}\) for barycentric coordinates.
This calculation takes nine bisections on the unsplit triangle, or
seven or thirteen on each of the six median triangles. At every cut
retain a certified high endpoint. Check that the resulting triangles
have total area fraction one. For each high triangle take the Jensen
lower bound. For each undecided triangle use the bound obtained by
integrating \((\sum_i t_i |V_i|^2)^{-3}\) over the triangle. If
the three outgoing squared edge lengths are bounded below by \(1/4\),
also try the whole solid-angle upper bound \(2f/Z\) for area
fraction \(f\) and positive lower real coordinate \(Z\). These
rules give
\[
 \bar A_j\ge A_j/v,\qquad 0\le h_j\le G_j-A_j/v .
\]
For finite \(\bar A_j\) one may increase \(h_j\) to
\(\max(h_j,\ell_j-\bar A_j)\). Updates for different vertices and
different trials are used only in the direction of the bounds.

\subsection{Combining the charges}

Group a mutual pair into one charge and in mode \(4\) group the two
extra arrows together. All other extra arrows are individual groups.
For each group \(i\) denote its charge divided by \(v\) by \(F_i\).
The preceding estimates give
\[
 F_i\le w_i,\qquad F_i\le a_i\sum_{j\in J_i} G_j ,
\]
where \(J_i\) is the pair of mutual endpoints or the single target.
For shares \(0\le u_i\le1\) put
\[
 d=\max_j\sum_{i:j\in J_i}u_i a_i,\qquad
 C=\sum_i\left((1-u_i)w_i+u_i a_i\sum_{j\in J_i}\ell_j\right).
\]
A missing direct bound requires \(u_i=1\), omitting its first term.
Retain only choices with \(d\le\tau\).
Since \(G_j-\ell_j\ge0\),
\(\sum_i F_i\le C+d(G-D_0)\). Hence for \(\nu=\tau,1\),
\begin{equation}\label{mix:comp}
 \nu G-\sum_i F_i\ge \nu L_0-E,\qquad E=C+d(L_0-D_0).
\end{equation}
The correction \(E\) is valid together with substitution of \(L_0\)
for \(G\). Used alone, it need not bound the total charge.
The procedure \texttt{compensate} tries shares zero and one for
the first mutual pair and also the breakpoints where a further
group would use up the remaining allowance. For each further group
it tries zero and the largest share fitting the remaining allowance
rounded down. Every accepted choice has its loads checked from above.

For a \(B\) vertex set
\(b_j=\mu h_j,\ c_j=\gamma\ell_j-\mu\bar A_j\).
For \(G\) set \(b_j=(\mu-\gamma)\ell_j,\ c_j=0\). At an optional
vertex take the lesser of the two alternatives in each coefficient
separately. Equations \eqref{red:U} and \eqref{mix:comp} give
\begin{equation}\label{mix:accept}
 U_T/v\ge
 \max\left\{\tau L_0+\sum_j b_j,\ L_0+\sum_j c_j\right\}-E .
\end{equation}
Indeed a \(B\) contribution before arrow charges can be written
as \(\tau G_j+\mu(G_j-A_j/v)\) or
\(G_j+\gamma G_j-\mu A_j/v\). For \(X\) the second estimate may use
the weighted tangent for \(G+\gamma G_3\) and subtract
\(\mu\bar A_3\). One can try the first bound with all \(h_j=0\)
before clipping. A bound that requires an unavailable upper estimate
is skipped.

\paragraph{\textbf{Finite verification.}}
The files \texttt{mixed.cpp} and \texttt{verify.py} in
\texttt{computation/mixed} reproduce the table and the scalar
checks above. At a feasible box the procedure \texttt{Tree::test}
requires a strict lower bound exceeding an upper bound on \(g_B\)
plus the tabulated margin. Inconclusive boxes are bisected into
closed intervals sharing one strictly interior grid point. This
statement remains true for a noncentral split. A depth limit or
an unsplittable undecided box is a failure. The program checks that
each full binary tree has one fewer node than twice its number of
leaves.

For the counts above, endpoints are integers in units of \(2^{-40}\).
Products and quotients use signed 128-bit intermediates and round
outward. The wrapper traps arithmetic overflow and the source checks
narrowing conversions. A floating square root only suggests an integer
whose two enclosing square inequalities are verified. For angles the
program first bounds \(\pi\) by Machin's identity and evaluates
\(\arctan(k/512)\) using the same alternating series after reduction
to \([0,1/2]\), bracketing by the sums of 30 and 31 terms.
For a reduced argument \(x\in[0,1]\) put \(k=\lfloor512x\rfloor\).
The angle difference is \(\arctan u\) for
\(u=(512x-k)/(512+kx)\). Bound this between
\(u-u^3/3\) and \(u\) with directed rounding. Quadrant reductions
and monotonicity give interval arguments. The finite checks use no
unverified floating-point transcendental values.

\subsection{Very short edges and the omitted cases}

\begin{proof}[Completion of the proof of Proposition~\ref{mix:main}]
It remains to justify the lower cutoff and to check \eqref{mix:priced}.
If \(s_{01}<1/1024\) for a shortest edge then
\(\lambda(s_{01})=0\) by monotonicity and the endpoint test in
\texttt{arrows}. By \eqref{mix:prod} and \eqref{red:range},
\(G_0,G_1\ge32/3\).
In mode \(0\) use \(\tau(G_0+G_1)\).
In mode \(1\) the other mutual pair costs at most
\(.499(G_2+G_3)\) after division by \(v\).
In modes \(2,3,4\) the extra arrows use only vertices \(0,2\)
as targets, at rates at most \(.677<\tau\). Thus the contribution
\(\tau G_1\) alone suffices. In mode \(5\),
\(s_{02},s_{13}\le1/2\) give
\(s_{03},s_{12}\le(1/32+1/\sqrt2)^2<.56\).
Consequently \(G_0+G_1>60\) by \eqref{mix:prod}, and
\((\tau-.669)60>g_B+.020\), since \(g_B<3.2\).
This proves the first two assertions on the full domain.

With at least three \(B\) vertices there is no \(GG\) edge.
Here and in \(Y\) outside the \(GG\) support, all wedge charges
vanish and \(U_T-g_B v>.005v\). The only remaining case in
part~3 is \(Y\) with \(s_{BB}<1/1024\) and \(s_{GG}\) in the support.
Here \(D_T\ge \tau(64/3)-g_B>12\). The only possible wedge charge
is of type \(II\) on the \(GG\) edge. We bound it even for an
arbitrarily flat tetrahedron.

At length node \(j\) and grade \(K\), let \(f_i\) be the base
price of the \(II\) row at degree knot \(a_i\) and \(w_{jk\ell}\)
the weight of a channel of height \(H_\ell\), with \(k=K-4\) as
in Section~\ref{ring:charges}. These values include the table
denominator but precede multiplication by \(\kappa_j\). Put
\[
 c_{jK}=\max_{0<a_i<180}\frac{f_i}{\min(a_i,180-a_i)}
               +\sum_\ell\frac{w_{jk\ell}}{2H_\ell}.
\]
Both endpoint entries are zero. The tent \(a\mapsto\min(a,180-a)\)
is concave, so the first term controls the interpolated base price
relative to this tent. The second controls the phase contribution
by Lemmas~\ref{face:phase} and~\ref{face:lipschitz}, since nonzero
channels occur only over \([25/32,36/32]\), where both phases are
below \(110\) degrees. Both length nodes use the same actual phases.
Each \(II\) charge at a node is nonnegative, so multiplication by
its own \(\kappa_j\le1\) preserves the upper bound. Linear
interpolation between the two scaled charges preserves the common
bound as well. The rational check \texttt{slope} in \texttt{verify.py}
over the 57 rows gives
\[
 \max_{j,K}c_{jK}=\frac{109271853}{21474836480}
 \quad\text{at }(j,K)=(7,6),\qquad
 \frac{180}{\pi}\max_{j,K}c_{jK}<.292 .
\]
Thus in any \(Y\) with \(s=s_{GG}\) in the support and dihedral
angle \(\beta\) at that edge in radians,
\begin{equation}\label{mix:tent}
 p_{T,GG}\le .292\min(\beta,\pi-\beta).
\end{equation}
The two wing distances satisfy \(r_i^2\ge S-s/4\) by
\eqref{face:radial-floor}. Since \(v=\sqrt{s}\,r_1r_2\sin\beta\) and
\(\min(\beta,\pi-\beta)\le(\pi/2)\sin\beta\),
\[
 \frac{p_{T,GG}}{v}
 \le \frac{.292\,\pi}{2\sqrt{3/4}\,(\,.49-42/128\,)}
 <3.28 .
\]
Since \(U_T-g_B v>12v\) in this case, this proves \eqref{mix:priced}.
\end{proof}

Table~\ref{loc:roots} lists the complementary \(X,Y\) domains.
In \(Y\), with \(0,1\) marked \(B\), only \(01\) can carry arrows.
Supplying both directions there when it is short is safe by the
local completion rule. The rescaling of Lemma~\ref{red:generic}
avoids dyadic cut endpoints in the priced search. Ties between
edge lengths are harmless throughout.

The following estimate covers both the omitted interval and the first
short \(Y\) box in Section~\ref{loc:domain}. Table~\ref{comp:counts}
retains all \(121\,427\) leaves of that box, root \(27\).

\begin{lemma}[First short \(Y\) band]\label{mix:first-band}
Suppose \(S=.49,\ q=.479\) and \(T\) has type \(Y\), with \(0,1\)
marked \(B\). If \(0<s=s_{01}\le1/8\) and \(3/4\le w=s_{23}\le21/16\),
then \(U_T-p_{T,23}>3.26v\) for every grade and all
\(0\le\kappa_j\le1\).
\end{lemma}

\begin{proof}
Let \(r_2,r_3\) be the distances from vertices \(2,3\) to the line
\(01\), and \(t_0,t_1\) those from \(0,1\) to the line \(23\).
Write \(\alpha,\beta\) for the respective dihedrals in radians.
Put \(P=r_2r_3,\ H=t_0t_1,\ J=r_2+r_3,\ u=1+\cos\alpha\).
Thus \(v=\sqrt s P\sin\alpha=\sqrt w H\sin\beta\). By
\eqref{mix:face}, each altitude squared is at least \(2xy/3\),
where \(x,y\ge S\) are the two squared cross-edge lengths in its
face. Hence all four altitudes lie in \([.4,1.25]\). Expanding
\((r_2-h)(r_3-h)\ge0\) for \(h=.4,1.25\) gives
\(J\le\min(.4+2.5P,1.25+.8P)\).
If \(z_i\) is the signed axial coordinate of vertex \(i=2,3\)
from the midpoint of \(01\), then
\[
 s_{0i}s_{1i}=(r_i^2+s/4)^2+(2r_i^2-s/2)z_i^2+z_i^4
 \ge (r_i^2+s/4)^2 .
\]
Multiplying the bounds for \(t_0^2,t_1^2\) therefore gives
\(H\ge\frac23(r_2^2+s/4)(r_3^2+s/4)\ge\frac23(P+s/4)^2\).

Let \(E\) be the mean of the four squared cross-edge lengths. Set
\(b_0=\sqrt{3/8},\ a=\sqrt{3/8-w/4}\).
By the arithmetic-geometric mean inequality and \eqref{mix:plane}
with weights \((a,a,b_0,b_0)\),
\(P\le E\le3/4+2ab_0<1.281\).
The mean of the two averages in \eqref{mix:prod} at \(2,3\) is
\[
 \frac{6E+4w-s}{12}
 \le \frac{121}{128}-\frac43(a-3b_0/8)^2 .
\]
The tangent bound \(x^{-3/2}\ge(5-3x)/2\) in \eqref{mix:prod}
gives \(G_2+G_3\ge277/256>1.08\).
Projection perpendicular to each axis gives
\(2P(2-u)\le w\) and \(2H(1-\cos\beta)\le s\).
By \eqref{mix:project} and \(2\cos u_1\cos u_2\le1+\cos\alpha\),
\(Pu\ge(2S-s)^2/(3-2s)>1/4\), since the fraction decreases with \(s\).

As in the proof of Lemma~\ref{mix:arrows}, write
\(\Omega_j=F(L_j)\) for \(j=0,1\), where \(L_j\) is the logarithm
of the product of the two half-angle cotangents and
\(F(L)=2\arg(e^L+e^{\mathrm i\alpha})\).
For each \(i=2,3\) the two log cotangents are
\(\operatorname{arsinh}((\sqrt s/2\pm z_i)/r_i)\).
Oddness and the unit Lipschitz bound give \(L_0+L_1\le\sqrt s J/P\).
The product of the complex numbers at \(L,-L\) is
\(2e^{\mathrm i\alpha}(\cosh L+\cos\alpha)\), so
\(F(L)+F(-L)=2\alpha\). Since
\(-\sin\alpha/u\le F'(L)=-\sin\alpha/(\cosh L+\cos\alpha)<0\),
\[
 \Omega_0+\Omega_1\ge 2\alpha-\frac{\sqrt s J\sin\alpha}{Pu}.
\]
Take \(c=3.86\). Then \(c\sqrt s\le2(\tau-\lambda(s))\) by
\eqref{red:rates}, monotonicity and \(\lambda(1/8)<.059\).
Differentiating \(\alpha(2+\cos\alpha)-3\sin\alpha\) and using
\(\tan(\alpha/2)\ge\alpha/2\) gives \(3\sin\alpha\le\alpha(1+u)\).
Thus
\[
 \frac{\tau(\Omega_0+\Omega_1)-2\lambda(s)\alpha}{v}
 \ge\frac{3c}{P(1+u)}-\frac{\tau J}{P^2u}
 \ge\frac cP-\frac{\tau J}{2P^2}.
\]
For the second inequality it suffices that
\(\tau J(1+u)\le2cPu\). On \(.16\le P\le.5\), use \(Pu\ge1/4\)
and check \(\tau(.4+2.5P)(1+4P)\le2cP\) at both endpoints by
convexity. Otherwise \(2P(2-u)\le w\le21/16\) gives
\(u\ge11/16\), and \(J\le1.25+.8P\le3.3P\).

Finally \eqref{mix:tent} and \(\beta\le2\tan(\beta/2)\) give
\[
 \frac{p_{T,23}}v\le\frac{.292}{\sqrt w\,(H-s/4)}
 \le\frac{.338}{H-s/4}.
\]
This is at most \(2.63,\ .624/P^2,\ .507/P^2\) on the three
successive intervals with endpoints \(.16,.5,1,1.281\).
Indeed \(H\ge.16\), and \(H-s/4\ge\frac23(P+s/4)^2-s/4\)
is at least \(13P^2/24\) for \(P\ge.5\) and \(2P^2/3\) for \(P\ge1\).
In \eqref{red:U} charge both arrows and use \(A_j\le\Omega_j\).
This yields
\[
 \frac{U_T-p_{T,23}}v\ge\frac cP-\frac{\tau J}{2P^2}+1.08-\frac{p_{T,23}}v .
\]
Insert the three charge bounds, using \(J\le.4+2.5P\) on the first
interval and \(J\le1.25+.8P\) on the other two. The resulting
quadratics in \(1/P\) are concave. Their endpoint minima exceed
\(3.71,3.55,3.26\), respectively.
\end{proof}

%% file: parts/local.tex
\section{Certification on the six-dimensional boxes}\label{loc:section}

We verify a local inequality for three families of tetrahedra.
Throughout this appendix \(S=.49,\ q=.479,\ M=3/8\).
Use squared edge lengths in units of \(b^2\), and put
\[
 v=\frac{6\operatorname{vol}(T)}{b^3},\qquad
 G_j=\frac{\Omega_{T,j}}v,\qquad G=\sum_{j=0}^3 G_j .
\]
Let \(\mathcal G,\mathcal B\) be the sets of vertices marked \(G,B\),
respectively. We use the rates \(\gamma=.063,\ \mu=.32\) of
\eqref{red:rates}. All angular derivatives are in radians.
The angle arguments of the price table are in degrees.

\begin{proposition}[Local calculation]\label{loc:local}
Let \(T\) have positive volume and normalized circumradius at most
\(\sqrt M\), with no dyadic squared edge length in the above units.
Use the marks and arrows of \eqref{red:U} and the face labels of
Section~\ref{face:def}. In particular every edge with at least one
\(G\) endpoint has squared edge length at least \(S\).
Suppose \(T\) is of one of the following types.
\begin{itemize}
\item \(R\) has four \(G\) vertices.
\item \(X\) has three \(G\) vertices and one \(B\) vertex.
\item \(Y\) has two \(G\) and two \(B\) vertices. We require
\(s_{GG}\in[24/32,42/32]\) and \(s_{BB}\ge1/1024\).
\end{itemize}
Choose the grades \(K_e\in\{4,5,6\}\) of the \(GG\) edges
independently, and determine the incidence marks \(t\) as in
Section~\ref{ring:grade}. Then the original charges in
\eqref{ring:price} satisfy
\begin{equation}\label{loc:claim}
 U_T-(g_B-\delta_T)v \ \ge\ \sum_{e\subset T}p_{T,e},
 \qquad
 \delta_R=.019010,\qquad \delta_X=\delta_Y=.018999 .
\end{equation}
\end{proposition}

The proof covers the 31 root boxes of Table~\ref{loc:roots}.
In each box we retain every possible assignment of the face labels
(a \emph{mask}). The tests either exclude all feasible points,
prove \eqref{loc:claim} for every remaining mask and all grade
choices, or leave the box undecided. We split each undecided box
and repeat. Table~\ref{comp:counts}
records the completed trees. Lemma~\ref{mix:first-band} already
implies \eqref{loc:claim} for \(Y\) with \(s_{BB}\le1/8\), since
\(g_B-.018999<3.26\). We keep this band as a check on the method.

Two distinctions govern the interpolation tests. For each fixed
mask a single vector of nonnegative multipliers must work at all
64 corners. The interpolated constraints need only be nonpositive
at feasible points with that mask (Section~\ref{loc:lift}).
The derivative bounds in Section~\ref{loc:smooth} must hold on
the whole box. At a point to be tested we select one angular piece
of each corrected charge bound and extend it affinely in the angle.
The corner bounds control these extensions. A volume bound
conditional on the circumradius cannot justify their derivatives.

\paragraph{\textbf{Charges at the length nodes.}}
We use \texttt{C8f.tab} and the factors in \eqref{ring:factors}.
At each length node \(s_j=(24+j)/32\) we bound the scaled charge
\(\kappa_j p^{(j)}_{T,e}\) of \eqref{ring:price}. The factor scales both the
signed base prices and the nonnegative channel weights
\emph{before} interpolation. For any of their integer numerators
\(n\) in the file, the scaled entry at node \(j\) is
\[
 \frac{c_j}{4096}\frac{n}{2^{30}}=\frac{c_j n}{Q},
 \qquad Q=2^{42}.
\]
The array \texttt{stationFactor} in \texttt{profile.hpp} lists
the \(c_j\) in order of increasing length node. The scaling is
exact. All bounds, slopes and interpolants below refer to these
scaled data, including the mixed derivative in the second
derivative test. The adjustment in \eqref{ring:reprice} is
applied later.

\subsection{What the boxes cover}\label{loc:domain}

Write \(x_i\), \(0\le i<6\), for the squared edge lengths in order
\[
                  01,\quad 23,\quad 02,\quad 13,\quad 03,\quad 12 .
\]
The map \(i\mapsto\bar i\) taking an edge to its opposite
interchanges the indices in each pair \((0,1),(2,3),(4,5)\).
We reserve \(s_j\) for the length nodes. In \(R\), take \(01\) shortest. By \eqref{red:range},
\(x_0\le1\). In \(X\), put the \(B\) vertex at \(3\) and order the
three sides of \(012\) by \(x_0\le x_2\le x_5\). In \(Y\), put the
two \(B\) vertices at \(0,1\). In \(R\) and \(Y\) we may
exchange endpoints within \(01\) and within \(23\) to make
\(02\) a shortest cross-edge. These relabellings allow ties.

\begin{table}[htbp]
\centering
\caption{Root boxes for Table~\ref{comp:counts}. The types
\(R,X,Y\) have \(0,1,2\) vertices marked \(B\), respectively.
The ranges precede intersection with the bounds in the text.
Equality \(x_0=S\) belongs to long \(Y\). Outward rounding adds
one grid unit of overlap.}\label{loc:roots}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llcll@{}}
\toprule
Type & Root IDs & Kind & Range for \(x_0\) & Engine\\
\midrule
\(R\) & \(0\)--\(16\) & 0 & \([j,j+1]/32,\ 15\le j\le31\)
 & \(3\)\\
\(X\) & \(17\)--\(25\) & 1 & \([j,j+1]/8,\ 3\le j\le11\)
 & \(2\) for \(j=6,7\), else \(1\)\\
Long \(Y\) & \(26\) & 2 & \([S,3/2]\) & \(1\)\\
Short \(Y\) & \(27\)--\(30\) & 3 & \([j,j+1]/8,\ 0\le j\le3\)
 & \(1\)\\
\bottomrule
\end{tabular}
\end{table}

The root IDs in Table~\ref{loc:roots} start at zero. Within each
row they follow increasing \(j\). The kind specifies the labels,
order constraints and possible arrows. The engine selects the
available tests. Except for \(x_0\) of short \(Y\), intersect every
coordinate with \([S,3/2]\). For both kinds of \(Y\) intersect
\(x_1\) also with \([24/32,42/32]\). The exact range for short
\(Y\) is \(1/1024\le x_0<S\), subdivided as shown. Only the short
edge \(01\) in this last case can carry arrows. Supplying both
arrows there only decreases the left side by Lemma~\ref{red:arrows}.

The program uses closed grid intervals of mesh \(1/Q\). It replaces
\(S\) as a lower endpoint by \(\lfloor QS\rfloor/Q\) and as an
upper endpoint by \(\lceil QS\rceil/Q\). The two ranges for
\(Y\) thus overlap by \(1/Q\). The cutoff \(1/1024\) is exact.
All interval enclosures are outward, as detailed in
Section~\ref{loc:arithmetic}.

In \texttt{sortBox} a required order \(x_i\le x_j\) replaces the upper
endpoint of \(i\) by the smaller upper endpoint, and the lower endpoint
of \(j\) by the larger lower endpoint. Each operation preserves every
ordered point. An empty interval excludes the box. A singleton
would force a dyadic coordinate, excluded by hypothesis and, in
an admissible periodic covering, by Lemma~\ref{red:generic}.
For the same reason a contact only at an endpoint of the charge
support can be ignored, even when the endpoint charge is nonzero.

If the leaf tests do not decide the box, choose a widest coordinate
(first in a tie). Start with the midpoint rounded down to the grid and
use the closest multiple of \(1/32\) to this grid point when strictly
interior, rounding halfway cases upwards. Otherwise retain the grid
point. Width at most \(1/Q\) or depth greater than \(112\) at this
stage reports failure. The split is checked to be strictly interior.
The two closed intervals have the split point in common and their
union is the interval after sorting. Thus the children cover every
remaining real point. A resumed computation reconstructs its box by
following the indicated left and right choices from the root,
rechecking that every ancestor splits. The cuts of internal boxes
are integer functions of their endpoints and their kind.

\subsection{Geometric exclusions and affine bounds}\label{loc:geom}

For positive definite Gram data denote the Gram matrix locally by
\(C\) and its determinant by \(D=v^2\). Put
\[
 L(x,y,z)=4xy-(x+y-z)^2,\qquad
 J=L(x_0x_1,x_2x_3,x_4x_5)-6D.
\]
For a face \(f\) of squared edge lengths \(x,y,z\), write \(L_f=L(x,y,z)\).
Its circumradius squared is \(xyz/L_f\). In normalized coordinates,
\(L(x_0x_1,x_2x_3,x_4x_5)=16D R^2\), with \(R\) the tetrahedron
circumradius. Indeed let \(C\) be based at any vertex and \(d\)
its diagonal. Solve the three equidistance
equations to obtain \(4R^2=d^{\mathsf T}C^{-1}d\) and expand.
Consequently \(8xyz\le3L_f\) and \(J\le0\).

For edge \(i\), with \(s=x_i\), let \(x,y\) be the
squared distances of one remaining vertex to its endpoints and
\(z,w\) those of the other, in the same endpoint order. Set
\begin{align}
 N_i&=\tfrac12\{s(x+y+z+w-s-2x_{\bar i})-(x-y)(z-w)\},
 \quad V_i=2\sqrt{s}\,v,\notag\\
 \alpha_i&=\operatorname{atan2}(V_i,N_i),\qquad
 E_i=V_i^2+N_i^2=L_fL_g/4, \label{loc:angle}\\
 D_i&=\partial_{x_i}D=N_{\bar i}/2,\qquad
 D_{ii}=-x_{\bar i}/2. \notag
\end{align}
Here \(f,g\) meet along \(i\). After orthogonal projection
perpendicular to the edge the two radial vectors have dot product
\(N_i/(2s)\) and parallelogram area \(v/\sqrt{s}\). This gives the
angle and the identity for \(E_i\). The derivatives follow from
the Gram determinant
\begin{align*}
 (u,v_1,w)&=(x_2+x_4-x_1,x_0+x_4-x_3,x_0+x_2-x_5),\\
 D&=x_0x_2x_4+\tfrac14(u v_1w-x_0u^2-x_2v_1^2-x_4w^2).
\end{align*}

The polynomial \(N_i\) is affine in each of the four variables
\(x,y,z,w\) (the \emph{legs}), decreasing in \(x_{\bar i}\), and
quadratic with leading coefficient \(-1/2\) in \(s\).
Its corner minimum is a lower bound. Its corner maximum plus one
eighth of the squared width in \(s\) is an upper bound. The interval
for \(D\) is computed at the grid midpoint, enlarged on both sides
by the sum of the coordinate derivative bounds times the right
half-widths. Those half-widths cover both directions. Since \(D\) is
separately concave, a positive lower bound at all 64 corners can
improve a nonpositive lower endpoint. The scan stops at the first
nonpositive corner bound. In this case we use zero as a lower
bound for \(v\) on feasible tetrahedra. The partial scan need
not bound \(D\) at points where \(D<0\). An upper endpoint for
\(D\) at most zero excludes the box.

The same mean value estimate bounds \(L_f\) and \(J\), using
\(\partial_x L=2(y+z-x)\) and
\[
 \partial_{x_i}J=2x_{\bar i}(x_0x_1+x_2x_3+x_4x_5-2x_ix_{\bar i})-3N_{\bar i}.
\]
Thus \texttt{faces} and \texttt{extraRad} reject only when a necessary
inequality fails. Either positive return code of \texttt{faces}
continues the search. The test on the sum of the lower endpoints uses
\eqref{red:range}.

An additional affine constraint is available for \emph{any} four
real numbers \(w_p\). Writing \(X_p\) for vertex positions relative
to the circumcentre gives
\begin{equation}\label{loc:plane}
 P(x)=\sum_{p<r}w_pw_r s_{pr}-M\Big(\sum_p w_p\Big)^2
 =(R^2-M)\Big(\sum_p w_p\Big)^2-\Big|\sum_p w_p X_p\Big|^2\le0 .
\end{equation}
The class \texttt{Plane} suggests the weights in floating point, then
rounds each to an integer of absolute value at most \(2^{16}\)
divided by \(2^{16}\). The coefficients of \(P\) are then exactly
representable on the grid. A positive lower bound on \(P\) excludes
the box.

\begin{lemma}[Cone estimates]\label{loc:cone}
The values \(\ell_j\) from \texttt{Cost::eval} and the total lower
bound \(G_*\) used by the search satisfy
\[
 0\le\ell_j\le G_j,\qquad D_*:=\sum_j\ell_j\le G_*\le G.
\]
The same tangent construction is valid for every nonnegative weighted
sum of the \(G_j\).
\end{lemma}

\begin{proof}
Use the integral and solid-angle formulas
\eqref{bare:bary} and \eqref{bare:solid}. For normalized outgoing
vectors \(Y_1,Y_2,Y_3\), set \(Y(u)=\sum u_iY_i\) on the unit
barycentric triangle \(\Delta\) of coordinate area \(1/2\), and put
\[
 L_u=\sum_i u_i|Y_i|^2,\qquad
 Q_u=|Y(u)|^2=L_u-\sum_{i<j}u_i u_j |Y_i-Y_j|^2 .
\]
The bounds used individually are the following.
\begin{align*}
 G_j&=\frac{2\operatorname{atan2}(v,Z_j)}{v}
       =\int_\Delta Q_u^{-3/2}\,du,\\
 Z_j&=\prod_i|Y_i|+\sum_{\rm cyc}|Y_1|(Y_2\cdot Y_3),\\
 G_j&\ge\frac{1}{2(\operatorname{avg}_\Delta Q_u)^{3/2}},
 \qquad
 G_j\ge\frac{1}{2\prod_i|Y_i|}.
\end{align*}
The angle quotient decreases in each of \(v,Z_j\) for \(v>0\).
For positive \(Z_j\) this follows from monotonicity of
\(\arctan t/t\), and for \(Z_j\le0\) the numerator is nonincreasing
in \(v\). The mean of \(Q_u\) equals
\((4\sum_{i\ni j}x_i-\sum_{i\not\ni j}x_i)/12\).
A nonpositive upper endpoint of this mean is impossible. Raising
its upper bound to at least \(1/64\) only weakens Jensen's bound.
The product estimate follows from \(|Y(u)|\le\sum u_i|Y_i|\)
and \(\int_\Delta(\sum u_i c_i)^{-3}du=1/(2c_1c_2c_3)\) for
positive \(c_i\), by radial integration in the positive octant.

As \(Q_u\) is affine in the squared edge lengths, each \(G_j\) is
convex on the open positive definite Gram cone. Symmetrization
as in Corollary~\ref{bare:simplex} gives
\(G\ge g_0(\sum_i x_i/6)^{-3/2}\), where
\[
 g_0=4\sqrt2(3\arccos(1/3)-\pi)
     =2\sqrt2(\pi-6\arctan(1/\sqrt8)).
\]
Use the smaller of the upper endpoint of \(\sum x_i\) and 6.
Further lower bounds are tangents at a point of the cone, chosen
by moving the grid midpoint towards the regular tetrahedron as
necessary. Positivity of the leading principal minors is checked.
In particular \(D\ge1/512\) is required at the usual reference point.
The finer versions permit \(D\ge1/32768\) and require all
\(Z_j\ge1/8\). These checks concern only the point of tangency.
The differential used is
\[
 dG_j=\left(\frac{Z_j}{D+Z_j^2}-\frac{G_j}{2}\right)\frac{dD}{D}
          -\frac{2\,dZ_j}{D+Z_j^2}.
\]
The difference \(D(x+e_i)-D(x)+x_{\bar i}/4\) is \(D_i\) by
\eqref{loc:angle}. Lower endpoints for the affine intercept and each
coefficient give a minorant since the coordinates are positive. One
can add \(\zeta P\), \(\zeta\ge0\), before minimizing over the whole
box. The maximum over the tried multipliers is valid. Including the
sum of the individual bounds gives the asserted \(G_*\).
\end{proof}

\subsection{A volume lower bound in the presence of a strong face}
\label{loc:height-section}

\begin{lemma}\label{loc:height}
If at least one face is strong then \(v>.01949\).
\end{lemma}
\begin{proof}
Write \(x\le y\le z\) for its squared edge lengths,
\(A_0=3/4\), \(R_f^2=r=xyz/L(x,y,z)\) and
\(c=(x+y-z)/(2\sqrt{xy})\). The face is acute since
\(x,y,z\in[3/4,42/32]\) and \(x+y\ge3/2>z\). Thus \(0<c\le1/2\).
Let \(h\) be the altitude to the face. We have
\(2v=\sqrt{L(x,y,z)}\,h\). The functions \(L,r\) are nondecreasing
in each argument on this cube, as follows from
\[
 \partial_x L=2(y+z-x),\qquad
 \partial_x r=yz\{x^2-(y-z)^2\}/L^2.
\]
In particular \(L\ge z(3-z)\ge3A_0^2\). It suffices to consider
\(0<h\le1/4\).

Let \(d\) be the distance from the projected fourth vertex to
the circumcentre of the face. With \(b_0=\sqrt{M-r}\), equidistance
from the tetrahedron circumcentre gives
\(d^2=r+2b'h-h^2\) for some \(|b'|\le b_0\).
If \(d=0\), all three squared distances are \(r+h^2<S\),
which is impossible. In the direction of the projection the
closest vertex on the circumcircle is at angular
distance at most \(\arccos c\). Hence
\[
 S\le r+h^2+d^2-2\sqrt r\,dc.
\]
At \(d=0\) the right side is less than \(S\). Convexity in \(d\)
allows replacement of \(d\) by \(\sqrt{r+2b_0h-h^2}\).
Moving the radical and squaring gives
\begin{equation}\label{loc:power}
 (3/2-z)h^2+2\sqrt{M-r}\,(z-2S)h\ \ge\ r(4S-z)-S^2 .
\end{equation}

Two lower bounds for \(r\) will suffice. The first is
\(r_A=A_0^2/(3-z)\). If \(z>2q\), the strong-face inequality gives
\((z-2q)\sqrt{xy}\le q(x+y-z)\), hence \(r\ge r_q=q^2/(4q-z)\).
Here \(4q-z>0\) throughout the interval. The curves meet at
\[
 z_*=\frac{4A_0q}{A_0+q},\qquad r_*=\frac{A_0+q}{4},\qquad
 1.169<z_*<1.170.
\]
If \(z\le2S\), discard the nonpositive linear term of
\eqref{loc:power}. Its right side is at least
\[
 r_A(4S-z)-S^2
 =\frac{(A_0-S)(4A_0 S-(A_0+S)z)}{3-z}
 \ge\frac{2S(A_0-S)^2}{3A_0}>.026,
\]
which suffices. For \(z>2S\), lowering \(r\) weakens
\eqref{loc:power}. Use \(r_A\) up to \(z_*\), then \(r_q\).

On \(2S<z\le z_*\) put \(W=\sqrt{z(3-z)}h\) and
\(z_0=4A_0S/(A_0+S)\). Then \(z_*<z_0<1.2\).
After dividing by the positive right side, the coefficients of
\(W^2,W\), respectively, are positive constant multiples of
\[
 \frac{1.5-z}{z(z_0-z)},\qquad
 \frac{z-2S}{z_0-z}\sqrt{\frac{1.5-z}{z}}.
\]
Both increase. The first logarithmic derivative is positive since
\[
 \frac{1}{z_0-z}-\frac{1}{1.5-z}
 \ \ge\ \frac{.3}{(1.2-2S)(1.5-2S)}>\frac1{2S},
\]
and the second is larger. Thus \(2v\ge W\) is bounded below by the
positive root for \(W\) at \(z_*\).

For the remaining interval we record a slightly more general
monotonicity fact needed by the program. Let
\[
 .479\le q'\le .480,\quad .48999\le U\le .50,\quad
 1.10\le z\le z_b:=4q'-8(q')^2/3 .
\]
Write \(r'=q'^2/(4q'-z)\) and
\begin{align}
 A&=1.5-z,\quad B=\sqrt{M-r'}(z-2U),\notag\\
 C&=r'(4U-z)-U^2
   =(U-q')\frac{z(U+q')-4Uq'}{4q'-z},\notag\\
 h_{\min}(z,U,q')&=\frac{C}{B+\sqrt{B^2+AC}} .
 \label{loc:hmin}
\end{align}
This is the positive root of \(Ah^2+2Bh=C\), increasing in \(z\).
Indeed \(A/C\) decreases and \(B/C\) is proportional to
\[
 \frac{z-2U}{z-z_1}\sqrt{(4q'-z)(z_b-z)},
 \qquad z_1=\frac{4q'U}{q'+U}<2U .
\]
In its logarithmic derivative the positive term is
\((2U-z_1)/((z-2U)(z-z_1))\le .022/.10^2\). The two negative
terms have combined magnitude at least
\(1/(2(1.92-1.10))+1/(2(4/3-1.10))\), which is larger.
Use continuity at \(z_b\). For \(z\ge z_*\), \(r_q\le M\)
requires \(z\le 4q-8q^2/3\). Taking \(q'=q,\ U=S\) now bounds
\(h\) below by \(h_*=h_{\min}(z_*,S,q)\).
As \(z(3-z)\) is increasing, both intervals give
\(2v\ge\sqrt{z_*(3-z_*)}\,h_*\).

For clarity the last numerical comparison needs only rational
arithmetic. At \(z_*,S,q\), \(C=(S-q)(A_0-S)\).
With \(u=.026646\) one has
\[
 C-Au^2>0,\qquad (C-Au^2)^2>4B^2u^2,\qquad
 z_*(3-z_*)u^2>4(.01949)^2 .
\]
Thus \(h_*>u\), proving the stated bound.
\end{proof}

For a tetrahedron with a strong face, engine 1 uses the grid
floor of \(.01\). Engines 2 and 3 use the grid floor of
\(.01949\) and can also use the next refinement.

\begin{lemma}[Using two endpoint distances]\label{loc:twopoints}
Choose any side of a strong face with squared length \(z\ge1.10\).
Let \(w\) be the mean of the squared distances from the fourth
vertex to the two ends of this side. Suppose \(2w\le z\).
Let \(S_0=\lfloor QS\rfloor/Q,\ q'=\lceil Qq\rceil/Q\).
For
\[
 S_0\le U\le\min\{.50,w-(w-S_0)^2/z\}
\]
one has \(h\ge h_{\min}(z,U,q')\) from \eqref{loc:hmin}.
\end{lemma}

\begin{proof}
Choose the edge midpoint as origin and take the edge as the first
axis. Write the face centre as \((0,d,0)\), the fourth vertex as
\((t,y,h)\) and the tetrahedron centre as \((0,d,b')\).
As above \(r\) denotes the squared circumradius of this face.
We have
\begin{align*}
 t^2&\le e=(w-S_0)^2/z,& d^2&=r-z/4,\\
 y^2&=w-z/4-t^2-h^2,& 2dy&=w-z/2-2b'h .
\end{align*}
Squaring the last identity, using \(2w\le z\) and
\(|b'|\le\sqrt{M-r}\), gives
\[
 r(4w-z)-w^2-(4r-z)t^2
 \le (1.5-z)h^2+2\sqrt{M-r}(z-2w)h .
\]
The left side exceeds or equals \(r(4(w-e)-z)-(w-e)^2\).
The difference is
\((4r-z)(e-t^2)+(z-2w)e+e^2\).
The quadratic \(u\mapsto r(4u-z)-u^2\) is nondecreasing for
\(u\le z/2\le2r\). Substitute \(U\) for \(w-e\) on the left and
for \(w\) on the right. The individual strong-face condition on the
chosen side gives \(r\ge q'^2/(4q'-z)\), even if that side is not
longest. The desired inequality follows.
\end{proof}

In \texttt{Height38::faceMin}, \(z\) is replaced by the lower
endpoint of the side and \(w\) by a rounded-down mean of lower
endpoints. The sum of the two upper endpoints must be at most
the lower endpoint of \(z\). The expression \(w-(w-S_0)^2/z\)
is nondecreasing in both arguments in this range.
Round the subtracted term up and check \(U\ge S_0\).
The threshold clamp has both ends equal to \(q'\) for this table.
If \(r'>M\) even at the lower endpoint of \(z\), that face is
impossible. Otherwise the monotonicity in \eqref{loc:hmin} permits
evaluation there. Multiply by \(\sqrt{L}/2\) using the lower squared
sides restricted to the strong-face range. For each proposed set of
strong faces use the maximum of the applicable volume lower bounds.
Eliminate any set for which the result exceeds the upper bound for
\(v\). The minimum over the remaining nonempty sets is a common
lower bound conditional on having a strong face.

\subsection{Face sets, edge grades and phase bounds}\label{loc:fees}

Bit \(j\) of a face mask is one precisely when the face opposite
vertex \(j\) is strong. The integer returned by \texttt{setFaces}
encodes a \emph{set} of masks. Its low bit permits the empty
(all-\(I\)) mask. In \(X\) only face \(012\) can be strong.
In \(Y\) all faces are \(I\).
For \(R,X\) and a possible strong face, test each cyclic permutation
of \(x,y,z\) in
\[
 H_z=\frac{z}{2+(x+y-z)/\sqrt{xy}}\le q .
\]
On \([.75,1.5]^3\) this expression increases with \(z\) and is
nonincreasing in \(x,y\), since \(x-y+z,y-x+z\ge0\).
For exclusion take the largest \(x,y\) and the smallest \(z\)
allowed by \(z\ge.75\). A coordinate interval disjoint from the
support also excludes strength, as does one whose only contact is
at \(24/32\), by non-dyadicity. For inclusion require all three
intervals in the support and all three worst-case tests strictly
favourable.
These are sign tests after clearing the positive denominator.
A doubtful face retains both possibilities. A volume upper bound
below the applicable floor of Lemma~\ref{loc:height} permits only
the empty mask.

For a fixed mask the grades can be relaxed locally. Mark which
edges have \(K=6\). On each incident \(A\) face count the other
marked edges, say \(n\). Its bit \(t\) is \(1\) for \(K=4,n=2\),
or for \(K\ge5,n\ge1\), and \(0\) otherwise. This is bit
\(3(K-4)+n\) of the integer \(436\), starting at bit zero.
With \(k=K-4\) and \(u\) the sum of these bits on the incident
strong faces, the table rows for \(AA,AI,II\) are respectively
\[
                    3u+k,\qquad 9+3u+k,\qquad 15+k.
\]
The mixed row uses the phase of the \(I\) face. For fixed markings,
an unmarked edge may maximize over \(K=4,5\) independently, since
it affects no other bit. At an \(II\) wedge, neither face in this
tetrahedron is strong, so the grade of its edge enters no other
row here. In particular the local inequality permits changing
this one grade to \(K=4\) independently, even if other wedges on
the same edge are assigned different grades for a comparison.
The local test imposes no condition on the remainder of the ring.
It charges all \(GG\) edges in the support, including inactive
edges, whose \(II\) charges are nonnegative. Outside the support
the charge is zero. Thus the enumeration of \(64\) markings
in \(R\), or \(8\) on indices \(0,2,5\) in \(X\), can be restricted
to edges incident to a strong face of \(T\) if each \(II\) charge
is maximized independently over all three grades.
A cruder bound maximizes separately over every possible row at each edge.

\paragraph{\textbf{Phase enclosure.}}
For the two squared distances \(x,y\) at an edge of squared length \(s\) use
Lemma~\ref{face:phase} in the form
\[
 \theta=\frac{180}{\pi}\operatorname{atan2}
 \left(\sqrt{(6-4s)xy-\tfrac32(x+y-s)^2},(x+y-s)\sqrt{s}\right).
\]
The radicand has pure quadratic coefficient \(-3/2\) in each variable.
Its corner range enlarged upwards by \(3/8\) times the sum of
the three squared widths is therefore an enclosure, by successive
one-variable interpolation. The program may intersect this with
direct interval evaluation. On feasible faces the radicand is
nonnegative. A negative upper bound permits a vacuous phase interval
\([0,180]\). Both length nodes of a cell use the phase at the
actual squared edge lengths.

For a phase channel with parameters \(h,r\), use interval minima
and maxima to bound the function
\[
 B(\theta)=\max(0,\min(h,\theta-r,70-\theta)).
\]
Only length nodes \(2,\ldots,11\) can contribute.
The nonnegative channel coefficient multiplies
\((h-B(\theta_I))/(2h)\) in the mixed case and
\(\min(a,B(\theta)+B(\theta'))/(2h)\) in the \(II\) case.
In the latter numerator one may also take the minimum with \(180-a\),
by Lemma~\ref{face:lipschitz}. We need this truncation only for
terms with nonzero channel coefficient and positive interpolation
weight. Then the actual \(s\) lies in \([25/32,36/32]\), so both
phases are below \(110\) by Lemma~\ref{face:phase}, even if the box
extends beyond this band. The code \texttt{Profile} makes this
replacement in its upper bound. The \(AA\) charge has no channel term.

\paragraph{\textbf{A volume bound from five edges.}}\label{loc:link}
In every \(R\) root (IDs 0 through 16), engine 3 attempts
\texttt{LinkVolume38::trial} when the volume lower endpoint
is below \(\nu=\lfloor Q/6\rfloor/Q\) and the maximum width
is at most \(1/16\). The edge interval must meet the interior
of the charge support. Even when it crosses
a support boundary, \(11/16<s<11/8\). The lift in
Lemma~\ref{face:phase} still applies, since its construction only
requires \(0<s<3/2\) and a feasible circumsphere. Using the
triangle inequality also with one vector replaced by its antipode
gives
\[
 |\theta-\theta'|\le a\le180-|180-\theta-\theta'| .
\]
For phase intervals \([l_1,u_1]\), \([l_2,u_2]\), put
\[
 m=\min\{\max(l_1-u_2,l_2-u_1),
          \max(180-u_1-u_2,l_1+l_2-180)\}.
\]
Then \(m\le\min(a,180-a)\). For \(m>0\) use
\[
 v=\sqrt{s}\,r_1r_2\sin\alpha
       \ge \sqrt{s}\,r_1r_2\sin(\pi m/180).
\]
The squared radial distances from \eqref{face:radial} are jointly
concave, since the subtracted quadratic-over-linear term is convex.
Their corner minima and the bound \eqref{face:radial-floor} give
lower bounds. The axial argument in that formula holds here for
all \(s\ge S\), since the absolute axial coordinate is at most
\(\sqrt M<\sqrt{s}\). The program skips \(m\) below
\(\lfloor Q/10000\rfloor/Q\). It maximizes the volume lower
bound over the tested edges. An improvement exceeding the upper
endpoint excludes the box. Otherwise the retained improvement
is capped at \(\nu-1/Q\). Thus a conditional estimate can improve
the charge bounds without ever enabling the whole-box second
derivative test.

\paragraph{\textbf{Bounds on the charge divided by volume.}}
Write \(a_i=180\alpha_i/\pi\). At a length node, bound the base
price from above by its maximum over the two endpoints of the
enclosed angle interval and all intervening knots. Add the
channel bounds. Interpolate the resulting upper bounds on the
charge with nonnegative weights. The maximum over the length
interval occurs at an endpoint or an intervening length node.
In \texttt{Span}, the weights on the two partial cells are
computed after intersection with \([24/32,42/32]\).
For \(AA,AI\) a feasible edge already lies there. For \(II\)
the charge outside is zero. Extending the charge by the nearest
endpoint row dominates zero there. Both outer length nodes have
nonnegative \(II\) rows and no phase channels, so this argument
requires no phase bound outside the support.

Divide a negative upper bound on the charge by the \emph{upper}
bound on \(v\), and a positive one by a positive lower bound if
available. Only rows requiring a strong face use the special
volume floor at this step.

For \(II\), the base price vanishes at \(0,180\) and is nonnegative.
A bound at its knots by \(C\min(a,180-a)\) holds between the knots
by concavity of the latter function. Take the maximum ratio at
interior knots and add the sum of channel coefficients divided by
their respective \(2h\). Multiplication by \(180/\pi\) gives the
per-radian coefficient \texttt{pmax}, checked to be less than
\(1/2\). Engines 2 and 3 may restrict to knots bracketing the
angle interval and omit channels whose upper bounds vanish.
The estimate survives length interpolation. It gives a finite
bound even when the lower endpoint of \(v\) is zero, using
\begin{equation}\label{loc:ii}
 \frac{\min(\alpha,\pi-\alpha)}{v}
 \le \frac{\pi}{2\sqrt{s}\,r_1r_2},
 \qquad
 \frac{\min(\alpha,\pi-\alpha)}{v}
 \le\frac{2\sqrt{s}}{|N_i|}\quad (N_i\ne0).
\end{equation}
These follow from the sine chord on \([0,\pi/2]\) and
\(\arctan t\le t\), respectively. Denote by \(p^+\) any of the
resulting joint upper bounds on \(\sum_e p_{T,e}/v\).

\subsection{Sharing one reciprocal volume}\label{loc:shared}

Engines 2 and 3 can improve the bound for masks containing at least
one strong face. They do so on boxes of maximum width at most
\(1/16\) with lower volume endpoint below \(\nu\).
First, for a face with squared edge lengths \(a,b_1,c\), let \(x,y,z\)
be the respective opposite squared edge lengths, and set
\begin{align*}
 \Phi&=a(b_1+c-a)x+b_1(c+a-b_1)y+c(a+b_1-c)z-2ab_1c,\\
 R_0&=6L(a,b_1,c)-16ab_1c .
\end{align*}
Expansion of the Gram determinant gives
\[
 16ab_1cD+\Phi^2=L(a,b_1,c)L(ax,b_1y,cz),
 \qquad \Phi^2\le R_0 D ,
\]
where the implication uses \(J\le0\).
In \texttt{refineV}, use midpoint evaluation and the derivatives
\begin{align*}
 \partial_a\Phi&=(b_1+c-2a)x+b_1 y+cz-2b_1 c,&
 \partial_x\Phi&=a(b_1+c-a),\\
 \partial_aR_0&=12(b_1+c-a)-16b_1c,&\partial_x R_0&=0
\end{align*}
and cyclic permutations. A negative upper bound on \(R_0\) is
impossible. If \(p>0\) bounds \(|\Phi|\) below and \(u\) bounds
\(\sqrt{R_0}\) above, require \(u v_{\max}\ge p\) and then
raise the lower endpoint to at least the rounded-down \(p/u\).
These refinements apply at feasible points. In the program they
are made on a separate copy before using Lemma~\ref{loc:twopoints}.

Now let \([l,u]\) be the resulting common positive interval for
\(v\) on nonempty masks. Set \(\xi=1/v\). Each pair of endpoint
values below specifies an affine upper bound on \([1/u,1/l]\),
or a single value when \(l=u\). For example, if \(y\) bounds the
charge at a given length node from above, then \(y\xi\) bounds
that charge divided by \(v\).

When \(N_i\) has a fixed sign and \(|N_i|>1/128\) throughout,
write \(d=a_i\) for positive sign and \(d=180-a_i\) otherwise.
Enclose
\[
 J_d=\frac{d}{v}=\frac{180}{\pi v}\arctan\frac{2\sqrt{s}\,v}{|N_i|}.
\]
It increases with \(\sqrt{s}/|N_i|\) and decreases with \(v\)
by the identity \(\arctan t/t=\int_0^1(1+t^2z^2)^{-1}\,dz\).
Represent each relevant base price segment as \(b_2+m d\).
Dividing by volume gives an upper bound
\[
 b_2\xi+\max(m\inf J_d,m\sup J_d).
\]
Channel upper bounds may be multiplied by \(\xi\). For \(II\)
one may instead use \(d\) as an upper bound for a channel numerator,
so its quotient is at most \(\sup J_d\). Taking maxima over the
affine bounds at the two endpoints yields a chord dominating every
segment.

At a length node choose between the two bounds as \emph{whole
pairs} of endpoint values. For each fixed endpoint of the \(\xi\)
interval, bound interpolation in length as before. When the
length interval lies in a single cell with weights \(w_l,w_r\),
recover the right value from the left and the next length node
using weight \((w_r-w_l)/(1-w_l)\) if \(w_l<1\). Across several
cells the maximum already found also bounds the left node of the
last cell. These operations preserve domination by the chord for
each fixed length. At an exterior \(II\) point use the nearest
endpoint row at the actual angle as above. Its nonnegativity is
needed at the actual reciprocal volume only. One can again choose
a whole pair, including
the constant bound previously obtained for this row.
Choosing the smaller ordinate independently at each end would
require a separate justification.

For each mask and each marking, sum the bounds at the \emph{same}
endpoint for all edges, allowing the unmarked choices to maximize
there. Take the larger sum and maximize over the masks and
markings. This is \(\texttt{hA}\) in the code. The empty mask,
if present, keeps its earlier bound. Combining these alternatives
by a maximum gives another valid \(p^+\), which can be minimized
with the previous one.

\subsection{Clipping the cone and paying for arrows}\label{loc:cone-cost}

\begin{lemma}[Area bounds]\label{loc:clip}
The clipping procedures at \(j\) supply
\[
 a_j^+\ge A_j/v,\qquad 0\le h_j^-\le G_j-A_j/v .
\]
A saturated upper bound is discarded.
\end{lemma}

\begin{proof}
In the notation of Lemma~\ref{loc:cone} the normalized circumcentre
vector from the vertex has dot product \(L_u/2\) with \(Y(u)\).
Consequently the low region of \eqref{red:low} is
\(L_u\le\sqrt{Q_u}\). Its high counterpart \(L_u\ge\sqrt{Q_u}\)
is convex by the triangle inequality. If \(L_u^2=Q_u\) on
\(\Delta\), homogeneity gives equality on the positive octant
and hence as quadratic forms. This is impossible since \(L_u^2\)
has rank one and \(Q_u\) has rank three. Thus their equality set
in \(\Delta\) has planar measure zero, and~\eqref{bare:bary} gives
it zero spherical area.

The vertex test in \texttt{Cone::make} certifies
\[
 L_u(L_u-1)+\sum_{i<j}u_i u_j|Y_i-Y_j|^2\ge0
\]
for the entire box by minimizing the quadratic at the point of
the available \(L_u\) interval nearest to \(1/2\) and using the
opposite edge lower endpoints. A failed test leaves a point
unclassified. On a segment with one certified endpoint the
bisection always retains a certified endpoint. This argument
requires no monotonicity of the interval test.

For a subtriangle of relative area \(d\), with vertices \(a,b_1,c\)
and vectors \(A,B,C\), the low contribution divided by \(v\) is
at most
\[
 \frac{d}{2L_aL_{b_1}L_c}.
\]
On the low part \(Q_u^{-3/2}\le L_u^{-3}\), so integrate the latter
over the full subtriangle. Another upper bound, tried when the
three outgoing squared edge lengths exceed \(1/4\),
uses the entire subtriangle. The absolute determinant of \(A,B,C\)
is \(dv\). If \(Z=|A||B||C|+\sum_{\rm cyc}|A|(B\cdot C)>0\),
then \(2\operatorname{atan2}(dv,Z)/v\le 2d/Z\). For its denominator use
\[
 2A\cdot B=L_a+L_{b_1}
       -\sum_{i\ne k}a_i(b_1)_k|Y_i-Y_k|^2 .
\]
A negative dot product lower bound is multiplied by an upper bound
on the third norm, a nonnegative one by a lower bound.

For a certified high subtriangle, Jensen gives the lower bound
\(d/(2U^{3/2})\) where
\[
 U\ge\frac{|A|^2+|B|^2+|C|^2+|A+B+C|^2}{12}
      =\operatorname{avg}_{\rm subtriangle} Q_u .
\]
Evaluate the quadratic with upper bounds on outgoing squared edge
lengths and lower bounds on the opposite ones. Raising \(U\) to
\(1/128\) when necessary weakens
the bound. Zero-area terms have zero contribution.

The ordinary clipping starts either with \(\Delta\), or with its
six triangles formed by the centroid and side midpoints. For one
or two certified vertices, join the certified cuts on the two
mixed sides. The polygon on the certified side is high by convexity.
Triangulate the other polygon and bound its low contribution as
above. With three or zero certified vertices one need only charge
the whole triangle as high or potentially low, respectively.
The individual trials use 8 bisections on the unsplit triangle,
or 7 or 12 on each of the six triangles.

There is an additional trial in \texttt{Ribbon} when using 12
bisections and exactly two original vertices are certified.
The side joining them is high for each point in the box. Divide
that side into eight equal segments and join their endpoints to
the remaining vertex \(p\). On each dividing ray choose a certified
cut in 12 bisections. In each sector the outer quadrilateral lies
in the high region by convexity. Its complement is the triangle
from \(p\) to the two cuts. Summing its low bound over the eight
sectors gives a second upper bound. Retain the smaller of the
two complete upper bounds and retain the original high lower bound.
The barycentric denominator \(3\cdot2^{15}\) permits every midpoint
used, including an initial division by eight followed by twelve
bisections. All computed barycentric points and all required exact
divisions are checked.
\end{proof}

\paragraph{\textbf{Short \(Y\).}}
Put \(F=2\lambda(s)\alpha/v\) for the mutual pair on \(s=x_0\),
and \(F=0\) in the other three kinds. In the short case \(s<S\)
and all four cross-edges have squared edge lengths at least \(S\).
In the interval computation use the nondecreasing extension of \(\lambda\) from
\eqref{red:rates} through \(s=1/2\). Its monotonicity follows by
differentiation before taking the positive part.

A direct bound \(w\ge F\) uses \eqref{loc:angle}. Bound \(N_i\)
below, then use the upper endpoint of \(2\sqrt s\) if this lower
bound is nonnegative, the lower endpoint otherwise. The quotient
of \(\operatorname{atan2}(2\sqrt{s}\,v,N_i)\) by \(v\) is
nonincreasing in \(v\). With a positive lower bound for \(N_i\)
one may also use \(2\sqrt{s}/N_i\). A second direct bound is
twice the one-arrow estimate in Lemma~\ref{mix:direct}. For a wing with
legs \(x,y\) the code bounds \(x+y-s\) below by
\(\max(x,y,x+y-s)\) evaluated with lower leg bounds and an upper
bound on \(s\) in the third entry. This is valid because both legs
are at least \(s\). For its radial distance use
\[
 r^2=x-\frac{(x+s-y)^2}{4s}\ge 2xy/3,
\]
the latter inequality following from the circumradius of that
face. The other bound on \(r^2\) in \texttt{Cost::eval} uses the
maximum absolute endpoint of \(x+s-y\) in the same identity.

Independently \(F\le c(G_0+G_1)\), where \(G_0,G_1\) here refer to
the two vertices. By Lemma~\ref{mix:arrows} the code may use the minimum
of the upper enclosures of
\[
 .551,\qquad
 \frac{\pi\sqrt3\,\lambda(s)}{b\sqrt{s}},\qquad
 \lambda(s)\frac{\arccos z}
 {\arctan(z\sqrt{1-z^2}/(1+z^2))},
 \qquad z^2=\frac{2s}{9-6s}.
\]
Indeed the first constant weakens \(.499\). The second follows from
the third by \(\arctan u\ge u/\sqrt{1+u^2}\) and
\(\arccos z\le(\pi/2)\sqrt{1-z^2}\). The factors multiplying
\(\lambda\) are nonincreasing since \(z^2\le1/6\) and
\(z\sqrt{1-z^2}/(1+z^2)\) increases there. Thus we bound
\(\lambda(s)\) at the right endpoint and each multiplier at the left.

Let \(\tau_-\) be the program's lower endpoint for \(\tau\) in
\eqref{red:rates}. It exceeds \(c_+=\lceil .551Q\rceil/Q\).
Compute, rounding up,
\[
 w_*=\min\{w,\ \min(w,c(\ell_0+\ell_1))+c_+(G_*-D_*)\}.
\]
Here \(c\) denotes the enclosed upper bound. An unavailable \(w\)
is omitted, and \(w_*=0\) in the absence of the mutual charge.
The role of \texttt{due} is the joint inequality
\begin{equation}\label{loc:due}
             \tau_- G-F\ \ge\ \tau_-G_*-w_* .
\end{equation}
In fact \(G_0+G_1\le\ell_0+\ell_1+(G-D_*)\), so
\(F\le w_*+c_+(G-G_*)\). This explains why the code can substitute
\(G_*\) in the same test.

\paragraph{\textbf{Constant and tangent tests.}}
Write \(g=g_B-\delta_T\). The code evaluates
\(g_B=5\sqrt5\,\pi\cdot 8b/144\) from \eqref{main:constants} and subtracts
\(19010/10^6\) in \(R\) and \(18999/10^6\) in \(X,Y\) to enclose \(g\)
in \texttt{gb}. In \(R\), compare \(G_*\) with
\(g+p^+\), first with separate edge maxima (\texttt{simple}) and
then with the compatible bound (\texttt{full}).
For either \(X\) or \(Y\) the following are lower bounds on
\(U_T/v\).
\begin{align}
 &\tau_-G_*-w_*+(\mu-\gamma)\sum_{j\in\mathcal G}\ell_j
        +\mu\sum_{j\in\mathcal B}\max(0,\ell_j-a_j^+,h_j^-),
 \label{loc:constant}\\
 &\tau_-G_*-w_*+
    \operatorname{LB}\left((1-\tau_-)G+\gamma\sum_{j\in\mathcal B}G_j\right)
                   -\mu\sum_{j\in\mathcal B}a_j^+ . \label{loc:weighted}
\end{align}
Here \(\operatorname{LB}\) is the weighted tangent bound of
Lemma~\ref{loc:cone}.
For \eqref{loc:constant} expand \(U_T/v\) as
\[
 \tau G-F+(\mu-\gamma)\sum_{j\in\mathcal G}G_j+
                 \mu\sum_{j\in\mathcal B}(G_j-A_j/v)
\]
after supplying any missing arrows. Use \eqref{loc:due} and
nonnegativity of \(G\). For \eqref{loc:weighted} split off exactly
\(\tau_-G-F\) instead. Dropping the last sum of
\eqref{loc:constant} gives the \texttt{full} test. The two tests
with clipping are counted as \texttt{tight}. Each accepts only
on a strict comparison with \(g+p^+\). The tests in this paragraph
use actual enclosures of \(\gamma,\mu,\tau\) with directed rounding.

\subsection{Corner comparisons and multipliers}\label{loc:lift}

For a box with positive widths let \(\mathcal I\) be interpolation
of corner values using products of the six endpoint weights.
The weights are nonnegative, sum to one, and reproduce any function
affine in each variable separately. We use the following observation
in two distinct interpolation tests.

\begin{lemma}\label{loc:multiplier}
Suppose a desired residual is at least \(\mathcal I f\) on the
feasible subset for a fixed mask. Suppose also that the corner
arrays \(c_j\) satisfy \(\mathcal I c_j\le0\) on this subset.
If a single vector of nonnegative multipliers \((\zeta_j)_j\)
satisfies
\[
                f_k+\sum_j\zeta_j c_{j,k}>0
                 \qquad(0\le k<64),
\]
then the residual is positive on that subset.
\end{lemma}

\begin{proof}
Interpolate the inequalities with the same weights at the chosen
point. The sum of the multiplier terms is nonpositive.
\end{proof}

The basic array \(c_0\) consists of the lower endpoints for
\(P\) of \eqref{loc:plane} at the corners. The class \texttt{Lift}
solves \(u_k+\zeta c_{0,k}>0\) by maintaining a lower endpoint,
initially zero, and an optional upper endpoint. Positive
\(c_{0,k}\) gives a lower bound \(-u_k/c_{0,k}\), negative
\(c_{0,k}\) an upper bound \(u_k/(-c_{0,k})\), and zero requires
\(u_k>0\). A strict gap, or no upper bound, suffices. All comparisons
are by cross multiplication.

All three engines may add constraints in the smooth test.
The orders in Section~\ref{loc:domain} give arrays \(x_i-x_j\).
For a face whose status is uncertain, use the following arrays
only when all three length intervals lie within the support and
the selected coordinate satisfies \(z\ge2q\) throughout.
On a strong face,
\[
                 T=(z-2q)\sqrt{xy}-q(x+y-z)\le0 .
\]
The function is separately concave, hence the interpolation of
its corner lower bounds is at most \(T\). On a weak face require
in addition that the face has three \(G\) vertices and \(z\)
is provably largest throughout. By \eqref{face:clearance} this
implies \(T>0\). For any fixed \(t_0>0\) use
\[
        q(x+y-z)-(z-2q)(t_0x+y/t_0)/2\le -T .
\]
This function is separately affine. The interval for \(t_0\)
encloses a single value chosen from the midpoint data.

\texttt{Support38} only attempts a face constraint when the mask
with this one bit toggled is also present. Dropping constraints
is always allowed. A floating point simplex iteration suggests
coefficients. Each extra multiplier is converted to a grid value
in \([0,33]\), checked, and used with downward products to form
\(u_k\) at every corner. The radius multiplier is then found anew
by \texttt{Lift}. Success of the floating point iteration alone
has no bearing on acceptance.

\subsection{All-\texorpdfstring{\(I\)}{I} boxes with small volume}\label{loc:flat}

Suppose the empty mask remains. The following test in \(R\) and
its extension in \(X\) may also be used in the presence of other
masks, provided all those have already passed the constant comparison
with \(g+\texttt{hA}\).

For a \(GG\) edge and a fixed length node, use
\(\min(a,180-a,U)\) for each \(II\) channel numerator, with \(U\)
an upper bound on the sum of the two channel values. The resulting
upper bound on the charge is a nonnegative piecewise affine function
of \(a\). Bound its ratio to \(\sin(\pi a/180)\) by checking the
enclosure endpoints, the intervening table knots, \(90\), and
the intervening \(U,180-U\) of all channels. This suffices because
the sine is concave on each piece. At \(0,180\) both sides of the
undivided comparison vanish, so those endpoints can be skipped.
Within \(10^{-5}\) degrees of either endpoint one may use
\(\texttt{pmax}\,(1+\lfloor Q/10^6\rfloor/Q)\) by
\(\sin x\ge x-x^3/6\). Take the largest bound over grades.

Call the resulting upper bound \(\mathcal D_i(s)\) after length interpolation.
If the length interval meets the interior of the support and also
extends outside it, this test stops. Over more than one cell take
the constant maximum over the interval. In a single cell use
the affine interpolant of the two endpoint upper bounds. When
the charge is identically zero, no radial calculation is needed.
Otherwise
\[
 \frac{p_{T,i}}{v}\le \mathcal D_i(s)F_i,\qquad
 F_i=\frac{1}{\sqrt{s}\,r_1r_2}.
\]
The five-variable function \(F_i\) is jointly convex wherever the
two squared radial distances are positive. Indeed
\((xyz)^{-1/2}\) is log-convex and decreasing in each positive
argument, and the three inputs are concave. The code checks the
squared radial distances at the 32 corners, requiring lower bounds
above \(1/256\). This ensures positivity throughout the box.

At a fixed corner of the four legs, let \(D_0,D_1,F_0,F_1\)
be the rounded-up endpoint values in the \(s\) interval. Use
this same set of values throughout the following identity,
with interpolation weight \(\omega\).
\begin{align*}
 &((1-\omega)D_0+\omega D_1)((1-\omega)F_0+\omega F_1)\\
 &\quad=(1-\omega)D_0F_0+\omega D_1F_1
           -\omega(1-\omega)(D_1-D_0)(F_1-F_0).
\end{align*}
Interpolate over the four leg coordinates and use convexity of
\(F_i\). The full corner interpolant of the products, plus
\[
 \tfrac14\max_{\text{16 leg corners}}
                 \max(0,-(D_1-D_0)(F_1-F_0)),
\]
bounds \(p_{T,i}/v\) from above. In particular the signs of the
two differences in this correction are retained.

For \(R\), \texttt{plateau} subtracts these upper bounds and \(g\)
from either a single tangent to \(G\) or \(G_*\).
For \(X\), the \(B\) vertex 3 has no arrow within the tetrahedron.
In addition to a constant from \eqref{loc:constant} or
\eqref{loc:weighted}, \texttt{FlatX38} can use either of the bounds
\[
  G+(\gamma-\mu)G_3+\mu h_3^-,\qquad
  G+\gamma G_3-\mu a_3^+
\]
on \(U_T/v\), replacing the weighted sums by tangents. Both
weights at 3 are positive. Among the clipping trials \(h_3^-\)
may be maximized and \(a_3^+\) minimized. Each proposed lower
bound has its own \texttt{Lift}. At least one proposal must pass
at \emph{all} 64 corners. The resulting \texttt{tight} leaf is
therefore justified by Lemma~\ref{loc:multiplier} even on a box
with some geometrically impossible corners.

\subsection{A spherical segment for short \texorpdfstring{\(Y\)}{Y}}\label{loc:cap}

The smooth test of Section~\ref{loc:smooth} can use an affine
upper bound on \(\mu(A_0+A_1)\) before division by \(v\).
Section~\ref{comp:cap} gives an example. Here \(A_0,A_1\) are
the low areas at the endpoints \(p_0,p_1\) of the short edge.
Write \(s=x_0<1\). For each remaining vertex \(p_j\), \(j=2,3\),
let \(X_j=|p_j-p_0|^2\) and \(Y_j=|p_j-p_1|^2\) in the normalized
coordinates. Suppose all four squared distances are at least one.
Put
\begin{align*}
 r_j^2&=X_j-\frac{(s+X_j-Y_j)^2}{4s},&
 L_j&=\frac{X_j+Y_j-s}{2r_j},\\
 H_j&=\sqrt{L_j^2+s-1},&
 t_j&=\frac{1-\sqrt{s}}{L_j+H_j}.
\end{align*}
For the dihedral angle \(\alpha\) at \(p_0p_1\), set \(C=\cos\alpha\),
\(P=t_2t_3\), and
\[
 B=\frac{(t_2-t_3)^2+2P(1-C)}{(1+t_2^2)(1+t_3^2)} .
\]
Let \(R\) be the normalized circumradius and \(c=1/(2R)\).
\begin{lemma}\label{loc:segment}
With \(u=\arcsin\sqrt{B/(1-c^2)}\) and \(\arg\) denoting
the principal argument, one has
\[
 A_0=A_1=2\arg(1+Pe^{\mathrm i\alpha})-\mathcal F(c,B),
 \quad
 \mathcal F(c,B)=2\{\arctan(c\tan u)-cu\}.
\]
Replacing \(c\) by \(c_0=\sqrt{2/3}\) gives an upper bound.
\end{lemma}
\begin{proof}
At \(p_0\) let \(e\) be the unit direction to the circumcentre
and \(P_i\) the unit direction to \(p_i\) for \(i=1,2,3\).
Equidistance from the circumcentre gives
\(e\cdot P_1=c\sqrt s<c\) and \(e\cdot P_j=c\sqrt{X_j}\ge c\)
for \(j=2,3\). Hence \(0<c<1\), since \(c\ge1\) would force
\(P_2=P_3=e\). Decompose the outgoing vectors as
\[
 \sqrt{X_j}P_j=a_j P_1+r_j U_j,\qquad
 a_j=\frac{s+X_j-Y_j}{2\sqrt s},\qquad
 |U_j|=1,\quad U_j\perp P_1 .
\]
Then \(e\cdot U_j=cL_j\) and \(U_2\cdot U_3=C\).
On the shorter arc from \(P_1\) to \(P_j\) the first point \(B_j\)
at height \(c\) occurs after an angle \(\beta_j\) satisfying
\[
      \sqrt{s}\cos\beta_j+L_j\sin\beta_j=1 .
\]
The left side increases to its maximum
\(\sqrt{s+L_j^2}\) in the first quadrant. It reaches one on
the way, possibly at the maximum, since \(P_j\) has height at
least \(c\). This also justifies the square root defining \(H_j\).
The smaller half-angle root is \(\tan(\beta_j/2)=t_j\), giving
\(|B_2-B_3|^2/4=B\).

We justify subtracting precisely one segment
(Figure~\ref{loc:picture}). All three generators have positive
height, so the projection
\(u'\mapsto u'/(e\cdot u')-e\) is defined on the entire spherical
triangle. It sends the closed cap of height at least \(c\) to a
disk of radius \(r=\sqrt{c^{-2}-1}\) and great-circle arcs to
line segments.
The polygon with vertices \(B_2,P_2,P_3,B_3\) lies in the disk,
using the same letters for projected points. At first contact
the squared distance from the disk centre has nonpositive derivative
along the segment from \(P_1\) to \(B_j\). Thus
\(B_j\cdot(B_j-P_1)\le0\), also at tangency.

\input{figures/segment}
In particular
\(P_1\cdot B_j\ge r^2\), so both contacts lie in an open
semicircle. They are distinct since \(0<\alpha<\pi\) and
\(\beta_j>0\). Rotate to write \(B_j=(a,\pm b_1)\), \(a,b_1>0\),
\(P_1=(x,y)\). Then
\(a(x-a)\ge b_1^2+b_1|y|\). In particular \(x\ge r\).
The part of the disk with first coordinate \(X\ge a\) lies in
the triangle \(P_1B_2B_3\), since
\[
 |Y|\le\sqrt{r^2-X^2}\le b_1-(a/b_1)(X-a)
\]
there, and the slopes from \(B_2,B_3\) to \(P_1\) enclose these
two supporting lines. This part of the disk is exactly the
intersection with that triangle, including at tangency.

On the sphere the two contacts subtend azimuth \(2u<\pi\)
at \(e\). Hence \(0<B=(1-c^2)\sin^2u<1-c^2\).
Applying the solid-angle formula to the rays at
\(P_1\) gives triangle area \(2\arg(1+Pe^{\mathrm i\alpha})\).
The removed segment has area \(2u(1-c)\) minus that of the
triangle \(eB_2B_3\), which is
\[
 2\arg\left(1+\frac{1-c}{1+c}e^{2\mathrm i u}\right)
       =2\{u-\arctan(c\tan u)\}.
\]
This gives the stated formula at \(p_0\). Interchanging
\(p_0,p_1\) preserves \(r_j,L_j,t_j,\alpha\) and \(c\), giving
the same value at \(p_1\). Differentiation at fixed \(B\) gives
\(\partial_c\mathcal F=2(\tan u-u)>0\). Since \(c\ge c_0\), the
substitution \(c_0\) decreases the subtracted area or leaves it
unchanged.
\end{proof}

\paragraph{\textbf{The affine majorant.}}
Put \(W=\sqrt{s}\,r_2r_3\), \(N=N_0\) from \eqref{loc:angle},
\(C=N/(2\sqrt{s}\,W)\), and \(Z=W+PN/(2\sqrt{s})\).
Since \(v=W\sin\alpha\), the function to bound from above is
\[
 f=2\mu\left(2\operatorname{atan2}(Pv,Z)-\mathcal F(c_0,B)\right).
\]

The code \texttt{RawCap38} permutes the edge coordinates to
\(01,02,03,12,13,23\). For \(j=2,3\) it checks over the entire box
\begin{gather*}
 1/4\le s<1,\quad X_j,Y_j\ge1,\quad v\ge1/8,\quad
 r_j^2\ge1/4,\quad L_j\ge1/4,\\
 H_j^2\ge1/64,\quad 0\le t_j<1,\quad Z\ge1/16,\quad 0<3B<31/32 .
\end{gather*}
The bound \(R\le\sqrt M\) is needed only to majorize the low areas
at feasible points. The fixed-\(c_0\) expression is differentiable
in a neighbourhood of the entire box. Omitting
the wing index and putting \(\rho=(s+X-Y)/(2s)\), one obtains
\begin{align*}
 d(r^2)&=(1-\rho)dX+\rho\,dY-\rho(1-\rho)\,ds,\\
 dL&=(dX+dY-ds)/(2r)-L\,d\log r,\\
 dt&=\{(t^2-1)ds/(2\sqrt{s})-2t\,dL\}/(2H).
\end{align*}
For the last identity differentiate
\((1+\sqrt{s})t^2-2Lt+1-\sqrt{s}=0\).
With \(dv=\sum N_{\bar i}dx_i/(4v)\) in the original order,
the remaining derivatives are
\begin{align*}
 dC&=\frac{dN}{2\sqrt{s}W}-C\left(\frac{ds}{2s}+d\log W\right),\\
 dB&=\frac{2\{(t_2-Ct_3)dt_2+(t_3-Ct_2)dt_3-P\,dC\}}
              {(1+t_2^2)(1+t_3^2)}
         -2B\sum_j\frac{t_j\,dt_j}{1+t_j^2},\\
 \frac{df}{2\mu}
   &=2\frac{Wv(dP-P^2dC)+ZP(dv-v\,d\log W)}{Z^2+P^2v^2}
               -\frac{c_0\sqrt B\,dB}{(1-B)\sqrt{1/3-B}} .
\end{align*}
For the grid midpoint \(m\), box intervals \(I_i\), derivative
enclosures \(D_i^f\) and fixed grid slopes \(c_i\) chosen near
their centres, the mean value theorem gives
\[
 f(x)\le\overline{f(m)}+\sum_i c_i(x_i-m_i)
       +\sum_i\sup\big((D_i^f-c_i)(I_i-m_i)\big).
\]
This affine majorant accounts for the entire low-area deduction,
so the ensuing volume coefficient remains \(g\).

\subsection{The second derivative test}\label{loc:smooth}

The C++ search uses the following conditions for its
\texttt{smooth} test.
The maximum width must be at most \(1/32\), and the unconditional
volume lower endpoint must be at least \(\nu\).
Require \(L_f\ge1/32\) for all faces and \(E_i\ge1/256\) for
all edges. The leading Gram minors are then positive throughout.
Each coordinate of a \(GG\) edge must lie in a single length cell
or be disjoint from the open support. At an endpoint of the support
the corner value is taken by continuation from the side under test.
This is valid because the claim excludes dyadic squared edge lengths.
Thus no extension crosses a jump at a support boundary.

Fix a face mask and a choice of grades. Use the corresponding
table rows throughout the box, regardless of the actual labels
at its corners. Fix the phase bounds at each length node for the
whole box. In particular, for an \(II\) channel use the numerator
bound \(\min\{a^+,180-a^-,U\}\), where \([a^-,a^+]\) is the
direct \(\operatorname{atan2}\) enclosure in degrees and \(U\)
bounds the sum of the two channel values. Interpolate these
constants affinely in the squared edge length. Only the base
price then depends on the angle of a
\(GG\) edge. Write \(T_i(s,\alpha_i)\) for the resulting upper
bound on its charge, the sum of the base price and the phase
bound. Set \(T_i=0\) on other edges, with one exception. For
short \(Y\), take \(T_0=\Lambda(s)\alpha_0\) for the mutual
arrows, with \(\Lambda(s)=2\lambda(s)\) continued by its
short-edge expression.
In this case the test requires \(s\ge1/16\) and verifies that
the expression before taking the positive part is nonnegative
on the entire box. Let \(m_B\) count \(B\) vertices and
\(b_i=2+\gamma\#\{\text{\(B\) endpoints of edge }i\}\).
Girard's identity at the four vertices reduces the desired
comparison to positivity of
\begin{equation}\label{loc:smoothres}
 F=\sum_i b_i\alpha_i-(4+\gamma m_B)\pi
                 -g_*v-A(x)-\sum_i T_i(x_i,\alpha_i).
\end{equation}
Here \(g_*=g+\mu\sum_{j\in\mathcal B}a_j^+\), \(A=0\), except that on
success of \texttt{RawCap38} one takes \(g_*=g\) and \(A\) equal
to its affine majorant. The sum of the 12-step clipping bounds,
including any \texttt{Ribbon} improvement, must be below 4 even
when \texttt{RawCap38} succeeds. Formula \eqref{loc:smoothres} gives a
lower bound for the residual at feasible points. Its continuation
to the whole box will be used for interpolation.

\begin{lemma}[Interpolation error]\label{loc:error}
Suppose along each coordinate, rescaled to \([0,1]\), a continuous
function is piecewise twice continuously differentiable on finitely
many pieces. If its second derivative is bounded above by
\(M_j\ge0\) on the pieces and its first derivative can jump only
downwards, then
\[
                   F\ge\mathcal I F-\tfrac18\sum_j M_j .
\]
\end{lemma}
\begin{proof}
In the \(j\)th coordinate \(F-M_j t^2/2\) is concave.
Use its endpoint chord and \(t(1-t)\le1/4\). The other coordinate
interpolations preserve inequalities, so the errors add.
\end{proof}

\paragraph{\textbf{Enclosures from the angular derivatives.}}
Let a prime denote differentiation in the unit parameter along
coordinate \(j\), with full width \(w\) in \(x_j\).
For \(N_i\) in \eqref{loc:angle}, the partials with respect to
\(s=x_i\) and \(x_{\bar i}\) are \((x+y+z+w_1)/2-s-x_{\bar i}\) and \(-s\), where
we have called the fourth leg \(w_1\) to distinguish it from the
width. The partials in the order \(x,y,z,w_1\) are
\[
 \tfrac12(s-z+w_1),\quad \tfrac12(s+z-w_1),\quad
 \tfrac12(s-x+y),\quad \tfrac12(s+x-y).
\]
Thus \(N_i''=-\mathbf1_{i=j}w^2\). For each incident face of
squared edge lengths \(u,y,z\), the partial of \(L_f\) in \(u\) is
\(2(y+z-u)\), and the partial in an absent edge is zero.
Using \eqref{loc:angle}, \texttt{Deriv} computes
\begin{align}
 h&=v'/v=N_{\bar j}w/(4D),\notag\\
 k&=v''/v=-x_{\bar j}w^2/(4D)-h^2=-E_{\bar j}(w/(4D))^2,\notag\\
 h_i&=V_i'/V_i=h+\mathbf 1_{i=j}w/(2x_i),\notag\\
 k_i&=V_i''/V_i=k+\mathbf 1_{i=j}
                     (wh/x_i-w^2/(4x_i^2)),\notag\\
 \alpha_i'&=\frac{V_i}{E_i}\big(N_i h_i-w\partial_{x_j}N_i\big),
 \label{loc:jets}\\
 \alpha_i''&=\frac{V_i}{E_i}
     \big(N_i k_i+\mathbf 1_{i=j}w^2\big)
                      -\alpha_i'\frac{E_i'}{E_i}.\notag
\end{align}
Indeed \(\alpha_i=\pi/2-\arctan(N_i/V_i)\) with \(V_i>0\).
The cross terms cancel on differentiating
\(E_i\alpha_i'=N_i V_i'-V_iN_i'\). For the two incident faces
\(f,g\), one has \(E_i'/E_i=L_f'/L_f+L_g'/L_g\).
The code intersects the two enclosures of \(E_i\) in
\eqref{loc:angle} and the two enclosures of \(k\) above.
Apply Lemma~\ref{loc:error} to \(\pm\alpha_i\), using absolute
second derivative bounds, and intersect the enlarged range of
the 64 corner angles with the direct \(\operatorname{atan2}\)
enclosure. Use this tighter range for the base-price slopes below.
These intervals cover every point of the box.
In particular the conditional volume estimates of
Sections~\ref{loc:height-section} and \ref{loc:shared} play no
part in the derivative enclosures.

\paragraph{\textbf{Slope changes.}}
Fix one angular interval between consecutive knots. Let \(m_0,m_1\)
be the slopes of the base price per degree at the two length nodes
\(s_j,s_{j+1}\) of the chosen cell. Its angular slope at \(s\) is
\(m_0+32(s-s_j)(m_1-m_0)\), and its mixed derivative is
\(32(m_1-m_0)\). Both are multiplied by \(180/\pi\) for derivatives
in radians.

On the enclosed degree interval \([l_a,r_a]\), at each interior
knot \(d\) bound the positive part of the left slope minus the
right slope above by \(D_d\), uniformly over the length interval.
For each such \(d\) add to the base price the nonnegative function
\[
                 c_L(d-a)_+ + c_R(a-d)_+.
\]
Use the grid floor of \((r_a-d)/(r_a-l_a)\) as \(u\) and round
\(c_L=uD_d,\ c_R=(1-u)D_d\) upwards. The resulting upper bound
on the charge has a nonnegative slope jump at \(d\). These
corrections are independent of length, so the mixed derivative is
unchanged. Slopes on all pieces are enclosed by expanding the
original interval down by the sum
of the \(c_L\) and up by the sum of the \(c_R\). The program
abandons this test when the two extreme angle cell indices differ
by more than 15.

Fix the point at which we wish to bound the residual. For each
charged \(GG\) edge choose an angular cell containing its angle,
using an inward cell at an endpoint of the enclosed interval. If
the interval is a singleton, use the cell selected by the table.
Let \(\widehat T_i\) be \(T_i\) with the above corrections added.
Extend the chosen piece of \(\widehat T_i\) affinely in the angle
across the entire interval, retaining its dependence on length,
and denote the extension by \(\widetilde T_i\). At every fixed
length, the slopes of \(\widehat T_i\) are nondecreasing and its
pieces agree at the knots. Hence \(\widetilde T_i\le\widehat T_i\)
throughout the box, with equality at the chosen point. The mutual
charge is already linear in the angle and needs no correction.

Let \(\widetilde F\) be \eqref{loc:smoothres} with \(T_i\) replaced
by \(\widetilde T_i\). At the chosen point \(\widetilde F\le F\)
because \(\widehat T_i\ge T_i\). At every corner, upper bounds
on \(\widehat T_i\) also bound \(\widetilde T_i\) from above.
The same corner test therefore applies to \(\widetilde F\), which
is smooth throughout the box. No count of crossings or tangencies
is needed.

\paragraph{\textbf{Bounding the smooth pieces.}}
We need the Euclidean Schl\"afli identity in the same coordinates
as the interval calculation. Here is a derivation directly from the
polynomials. For each face \(f\), expansion of \eqref{loc:angle}
gives
\[
 L_f=2\sum_{i\subset f}N_i,\qquad \sum_f L_f=4\sum_i N_i.
\]
For example, on face \(012\) the row sum is \(N_0+N_2+N_5\).
The terms involving edges to vertex \(3\) cancel and the remaining
sum is \(L(x_0,x_2,x_5)/2\). Relabelling gives the other rows.
By the angle derivative above and \(E_i=V_i^2+N_i^2\),
\[
  4v\sqrt{x_i}\,\alpha_i'
       = 2V_i\alpha_i' = N_i E_i'/E_i - 2N_i'.
\]
Collecting the contributions \(L_f'/L_f\) face by face gives
\[
 4v\sum_i\sqrt{x_i}\,\alpha_i'
   =\sum_f \frac{L_f'}{L_f}\sum_{i\subset f}N_i-2\sum_i N_i'
   =\tfrac12\sum_f L_f'-2\sum_i N_i'=0.
\]
This holds in a neighbourhood of every point of the box since
\(D,x_i,L_f>0\). Divide by \(4v\) and differentiate once more to
obtain
\[
 2\sum_i\sqrt{x_i}\,\alpha_i''=-\frac{w}{\sqrt{x_j}}\alpha_j'.
\]
Substitution in the smooth extension gives
\begin{align}
 \widetilde F''={}&-g_*v k+
 \sum_i(b_i-2\sqrt{x_i}-\partial_\alpha \widetilde T_i)\,\alpha_i''
 \notag\\
 &-\big(2\partial_s\partial_\alpha \widetilde T_j+1/\sqrt{x_j}\big)
                    w\alpha_j'-w^2\partial_{ss}\widetilde T_j .
 \label{loc:residual-second}
\end{align}

Only the mutual arrow term contributes to the last partial.
Its coefficient has the following derivatives for \(y=\sqrt{(1-2s/3)/3}\).
\[
 \Lambda'=2\mu\left(\frac{1}{3\sqrt s}-\frac1{9y}\right),\qquad
 \Lambda''=-2\mu\left(\frac{1}{6s^{3/2}}+\frac1{81y^3}\right).
\]
In the arrow direction \(-2\Lambda'w\alpha_0'-\Lambda''\alpha_0w^2\)
is grouped with the volume term. The term \(-\Lambda\alpha_0''\)
is included in the angular coefficient for edge 0 in every
direction. The phase bounds and \(A(x)\) are affine and require
no second derivative term.

For each direction \(j\), group the volume and mutual-arrow
terms as above. Each remaining angular term for \(i\) is grouped
with the mixed and reciprocal-square-root terms when \(i=j\).
Bound each group by the positive part of its interval upper
endpoint. Their sum \(M_j\) bounds \(\widetilde F''\) above for
every choice of cells. In \texttt{fixed} and \texttt{loss}, the code sums each
group over directions and divides by eight rounding upwards.
For charged edges this loss is stored separately for each row.
The remaining losses are common to all rows. The total deducted
at a corner is at least \(\sum_j M_j/8\), as required by
Lemma~\ref{loc:error}.

\paragraph{\textbf{Assembly at a corner.}}
The base price is evaluated at the lower angle endpoint, with
the fraction of the angular cell rounded down. Each entry is
between \(-1/2\) and \(1/2\) and consecutive knots are at least
one degree apart. Thus the absolute slope is at most one per
degree. Moving to the lower endpoint costs at most the interval
width, even across knots. Rounding the interpolation fraction
down costs at most one grid unit in the ordinate since adjacent
base prices differ by at most one.
The extra broken lines are bounded at the two interval endpoints,
and length interpolation uses exact grid weights. The cache key
contains all six corner coordinates. A process has one kind,
and equality of the key is checked on every hit.

For an edge incident to a strong face let \(q_1\) count the
incident strong faces having at least one other marked edge and
\(q_2\) those with two. Thus \(0\le q_2\le q_1\le2\).
When this edge is unmarked, the larger of the two costs for
grades 4 and 5 is stored in slot \(q_1(q_1+1)/2+q_2\). Its
grade-6 cost occupies slot \(6+q_1\). For \(II\) only slot zero
is needed. At each corner maximize the sums over the markings
of Section~\ref{loc:fees}. This step is safe because the resulting
corner lower bound is at most the one for each fixed assignment,
including its own interpolation error. Apply Lemma~\ref{loc:multiplier}
to the lower bounds for each mask. Every remaining mask has to pass.

\subsection{Arithmetic and completion of the finite check}\label{loc:arithmetic}

\paragraph{\textbf{Intervals.}}
In \texttt{vibase.h} the unit is \(1/Q\). The kernel uses signed
64-bit endpoints and signed 128-bit intermediates for products
and scaled quotients. Floor division by a positive denominator
is implemented by correcting a truncating quotient when the
remainder is negative. Negating a floor gives the opposite
ceiling. Arithmetic right shift by 42 in C++20 gives floor
division by \(Q\) even for negative operands. For a ceiling,
add \(Q-1\) first. Interval products take extrema of the four
products, squaring uses distance to zero for the lower endpoint,
and division checks positivity of the denominator. The initial
floating point guess for \(\sqrt{pQ}\) is corrected until
\[
                     z^2\le pQ<(z+1)^2 .
\]
The upper endpoint is \(z\) or \(z+1\) by the same integer comparison.

The angular table of the arithmetic kernel encloses
\(\arctan(k/128)\) for \(0\le k\le128\). It first obtains \(\pi\)
from \(16\arctan(1/5)-4\arctan(1/239)\).
On \([0,1/2]\) use the alternating expansion
\(x\sum_{j=0}^{17}(-x^2)^j/(2j+1)\) with the term of index 18
included as an interval between zero and its value. This also
applies to the outward-rounded arguments just above \(1/2\).
For larger arguments in \([0,1]\) use
\(\pi/4-\arctan((1-x)/(1+x))\) or bound the two endpoints
separately. Reduction by quadrant and interchange leaves integers
\(0\le y\le x\), \(x>0\). Set
\[
 k=\left\lfloor\frac{128y}{x}\right\rfloor,\qquad
 t=\frac{128y-kx}{128x+ky}.
\]
Then \(0\le t<1/128\) and the remaining angle is \(\arctan t\).
Evaluate \(t-t^3/3+t^5/5\) at the grid floor of \(t\).
Relative to that grid point the downward multiplications lose
less than 1, 2 and 4 grid units in the square, cube and fifth
power. The final integer divisions lose less than one unit each.
The initial floor costs at most one unit since arctangent is
1-Lipschitz. Including \(Q/(7\cdot128^7)\) for the tail, the
total is below six units, the outward adjustment used.

In the upper half-plane the angle is nonincreasing in the second
argument of \(\operatorname{atan2}\), and its monotonicity in
the first is given by the sign of the second. The ambiguous origin
is enclosed with the appropriate extreme \(0\) or \(\pi\).
For a positive sine lower bound first take distance in degrees
to the nearer endpoint \(0,180\), convert downwards to radians
in \([0,\pi/2]\), and evaluate the alternating sine polynomial
through \(-x^{11}/11!\) outwards. The next term is positive and
the terms decrease.

\paragraph{\textbf{Size controls.}}
The value \(10^5\) is a saturation marker for upper bounds on
low area or direct arrow expense. A marked value is unavailable
to its comparison. For a vertex lower bound, capping down is
always safe. The same marker in the raw charge quotient cannot
control an accepted estimate. The input checks bound absolute
base prices by \(1/2\) and all 27 channel coefficients by the
interval \([0,1/2]\). The \(II\) rows are nonnegative and vanish
at both angular endpoints. These assertions persist under
\(0<\kappa_j\le1\), and each product \(c_j n\) has absolute
value at most \(2^{41}\).
For \(AA,AI\) use \(v\ge.01949\) on feasible points, with even
the coarser floor of \(.01\) giving
\[
   \frac{1/2+27/4}{\lfloor Q/100\rfloor/Q}<726 .
\]
For \(II\), \eqref{loc:ii} applies even if the ordinary quotient
saturates. The product \(\sqrt{s}r_1r_2\) has a computed lower
bound exceeding \(.07\) on the encountered ranges, since the
lower endpoint of \(s\) is at least \(\lfloor QS\rfloor/Q\)
and the radial squares are bounded below by \(S-3/8\) up to
outward rounding. The per-radian bound thus gives a quotient below
12. The sums are bounded below by \(-6\cdot726>-5000\), the initial
value of the maxima. Raising an initial value would in any event
only weaken an upper bound.

Two signed 64-bit factors have a product of magnitude at most
\(2^{126}\), leaving room for the grid correction. In the cone
test the barycentric denominator \(P_b=3\cdot2^{15}\) gives
\(P_bQ<2^{59}\), and the dot products and squared tests use
128-bit intermediates. In particular \(L_u\le 3/2\) and the
sum of the three upper unscaled barycentric numerators is at most
\(9P_bQ/2<2^{61}\).

Each packed cost at a corner is first checked to lie in
\([-4096,4096]\). Translation by \(4096\) permits unsigned
maximization. The six-term sum is at most \(49152Q<2^{63}\)
in integer units, so conversion back is exact. Hashing and a
diagnostic traversal checksum use unsigned modular arithmetic.
Neither checksum equality nor a hash collision certifies a box.
The runs use assertions, range checks on narrowing scaled
quotients, and signed overflow and undefined behaviour traps.
A trap, failed assertion or unsuccessful process invalidates the
run. These runtime checks, in particular on intermediate sums
and derivatives, are part of the computational proof.

\paragraph{\textbf{Accelerated evaluation.}}
The default build has \(\texttt{P03\_FAST}=1\). The reference
build switches off the following shortcuts.
Square roots of the same intervals are shared. The phase and the
individual radial bound each depend only on three intervals,
with \(S\) fixed. Their separate caches check all six endpoint
integers. \texttt{TariffMemo} stores only the base price interpolant,
keyed by the length cell, its interpolation weight, and the lower
angle endpoint. The latter determines the angular cell and its
weight. Each price row has its own validity bit, cleared on a
key change. Phase bounds, slope repairs and error terms are added
after retrieval. For an uncharged edge, a zero value plus one copy
of the common translation suffices for every marking.
At fixed \(s\) the four leg derivatives of \(2N_i\) are
\(s\pm(x-y)\) and \(s\pm(z-w)\). When all are nonnegative the
two extrema use the all-lower and all-upper leg corners. Otherwise fix each of
the four endpoint pairs \(x,y\) in turn and select endpoints for
\(z,w\) by the signs of their coefficients. This gives exactly
the same extrema before adding the quadratic correction.
For integer degree spacing \(d>0\), nested upward rounding in
the base price interpolation uses
\(\lceil\lceil t\rceil/d\rceil=\lceil t/d\rceil\), also for
negative \(t\). Finally the independent maximization of \(II\)
grades is justified in Section~\ref{loc:fees}.

\paragraph{\textbf{Tree accounting.}}
If \texttt{Search::leaf} returns true, it has excluded the box or
certified one of the comparisons above. A false return must supply
a strictly interior split. Failure to do so invalidates the run.
If a computation block visits \(n\) nodes, closes \(l\) leaves
and returns \(u\) pending child paths, it checks
\(n+1=2l+u\). This is the edge count in the binary tree with
the pending paths included as leaves. The paths are generated by
descending first to the lower child and then to the upper child,
stopping at the node budget. Every pending child must in turn
be processed.

For a block at binary path \(p\) with first pending path \(w\), the
other pending paths are precisely \(t1\) for the prefixes \(t0\)
of \(w\) strictly longer than \(p\), in decreasing order of prefix
length. Indeed,
at a lower-child step the upper sibling remains to be visited.
At an upper-child step the lower sibling has been completed.
The worker returns this whole list and the driver checks it before
retaining \(w\) alone. For each root, start with the empty word
on a stack. In lexicographic order of block paths require each to
equal the next popped word and push its pending list in reverse.
The final stack must be empty. This accounts for all blocks
including those that end before their budget.

For the full search in Section~\ref{comp:section},
\texttt{replay.py} reports \texttt{PASS 31/31 roots} with
\(59\,525\,001\) nodes. In the shorter replay the corresponding
message begins with \texttt{PASS verify} and reports
\(29\,762\,516\) leaves. A check of the stored records or of the
tree shapes alone does not certify the leaf inequalities.

The two children at each split cover the surviving part of their
parent. Induction from the certified leaves therefore proves
\eqref{loc:claim} on every root of Table~\ref{loc:roots}, with
the counts in Table~\ref{comp:counts}. This completes the proof of
Proposition~\ref{loc:local} and supplies the local inequalities
used in Section~\ref{tr:section}.

%% file: figures/segment.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.2cm,y=2.2cm,font=\small,line cap=round,line join=round]
  \coordinate (O) at (0,0);
  \coordinate (P1) at (2.55,-.10);
  \coordinate (B2) at (45:1);
  \coordinate (B3) at (-45:1);
  \coordinate (P2) at ($(B2)!-.30!(P1)$);
  \coordinate (P3) at ($(B3)!-.40!(P1)$);
  \fill[axisink!12] (P1) -- (B2) arc[start angle=45,end angle=-45,radius=1] -- cycle;
  \fill[cueink!28] (B2) arc[start angle=45,end angle=-45,radius=1] -- cycle;
  \draw[axisink,line width=.63pt] (O) circle (1);
  \draw[black!60,densely dashed] (B2)--(O)--(B3);
  \draw[black!70] (-45:.28) arc[start angle=-45,end angle=45,radius=.28];
  \node at (.44,0) {\(2u\)};
  \draw[densely dashed,line width=.6pt] (B2)--(B3);
  \draw[cueink,line width=1.15pt] (B2) arc[start angle=45,end angle=-45,radius=1];
  \draw[line width=.83pt] (P1) -- (P2) -- (P3) -- cycle;
  \foreach \x in {P1,B2,B3,P2,P3,O}{\fill (\x) circle (.67pt);}
  \node[right] at (P1) {\(P_1\)};
  \node[above right,inner sep=2pt] at (B2) {\(B_2\)};
  \node[below right,inner sep=2pt] at (B3) {\(B_3\)};
  \node[above] at (P2) {\(P_2\)};
  \node[below] at (P3) {\(P_3\)};
  \node[left,inner sep=3pt] at (O) {\(O\)};
  \node[axisink] at (1.50,-.065) {low};
  \draw[cueink,thin,-{Stealth[length=1.6mm]}]
      (1.70,.74) -- (1.30,.74) -- (.86,.26);
  \node[cueink,right,inner sep=2pt] at (1.70,.74) {segment};
\end{tikzpicture}
\caption{The projection in Lemma~\ref{loc:segment}. The high cap
projects to a disk centred at \(O\). The chord \(B_2B_3\) cuts
off the part of this disk inside \(P_1B_2B_3\). The area subtracted
in the proof is measured on the sphere.}
\label{loc:picture}
\end{figure}